\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Theorem (1+1.66043653) on the Goldbach Conjecture in Logarithmic Intervals}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Theorem (1+1.66043653) on the Goldbach Conjecture in Logarithmic Intervals\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}

\title{Theorem $(1+1.66043653)$ on the Goldbach Conjecture\\in Logarithmic Intervals}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\maketitle

\begin{abstract}
In the terminology of Li and Liu, we obtain Proposition
$(1+1.66043653)$ on the Goldbach conjecture.
For every fixed $A>0$, every sufficiently large even integer $N$
and every interval $I\subset[0,1]$ of length at least $(\log N)^{-A}$,
there are $\gg_A |I|N/(\log N)^2$ primes $p$ with $p/N\in I$
and $N=p+rq$, where $q>N^{.055}$ is prime and either $r=1$ or
$r$ is a prime with $N^{.055}<r\le q^{.66043653}$.

We use the distribution and sieve estimates of our paper on
$1+1.664$. A mixed moment of two Hecke polynomials gives a larger
level of distribution for certain prescribed factors of $N-p$.
We also treat products of four, five and six primes together in
the order-nine identity and extend the upper sieve through the
eighth prime factor of the auxiliary modulus.
\end{abstract}
\tableofcontents

\section{Introduction}\label{intro}

\sectionopening{In this section, we state our result and explain how
the exponent is obtained. The proof is outlined in
Section~\ref{proofoutlines}.}

Put $L=\log N$, and take $N$ even. As in~\cite{Liu}, put
\[
 C_N=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
           \prod_{\substack{\ell\mid N\\ \ell>2}}
                    \frac{\ell-1}{\ell-2},\qquad
 \mathfrak S(N)=2C_N,\qquad H_N=C_NN/L^2 ,
\]
where the products run over primes. Let $D_{b,\alpha}(N,I)$
count the primes $p$ with $p/N\in I$ for which $N-p$ is either
a prime greater than $N^\alpha$ or the product of two primes
$N^\alpha<r<q$ with $r\le q^b$.

\begin{theorem}\label{thm:main}
For every fixed $A>0$,
all sufficiently large even $N$ and every interval $I\subset[0,1]$
with $\delta=|I|\ge L^{-A}$, we have
\begin{equation}\label{eq:main-bound}
 \boxed{D_{.66043653,.055}(N,I)>9.53\cdot10^{-7}\,\delta H_N.}
\end{equation}
\end{theorem}

Thus we improve the exponent $.664$ of~\cite{Liu} to $.66043653$.
In the terminology of Li and Liu~\cite{LL} this gives $1+1.66043653$.
For $I=[0,1]$ we obtain
\[
 N=p+rq,\qquad p,q\ \text{prime},\quad q>N^{.055},\qquad
 r\in\{1\}\cup\{\ell\ \text{prime}: N^{.055}<\ell\le q^{.66043653}\}.
\]
For prime $r$ the last inequality is equivalent to
$r^{166043653}\le (N-p)^{66043653}$.

\subsection{How the exponent is obtained}
\sectionopening{In this subsection, we explain the dependence on $b$
in the comparison of Section~\ref{sec:conclusion}.}

For $.66\le b\le1$ the comparison in Proposition~\ref{prop:reduction}
gives the main term
\[
 S'-K'\bigl(U+\log(1/b)\bigr)
\]
in units of $\delta H_N$. Here $S'$ is a lower bound for the
signed sum, $U$ is an upper bound for the integral of the
positive part on products of at least three primes, and $K'$
is the coefficient of the upper sieve. We obtain
\[
 S'=4.640044374012251335279978,\quad
 U=.29600217730514842097,\quad K'=6.527398810 .
\]
The main term is positive if $b>\exp(U-S'/K')$. At the
exponent of Theorem~\ref{thm:main} it is at least
$953458955\cdot10^{-15}$. At $b=.66$ it is negative.

The calculation in Section~\ref{sec:conclusion} uses the same
amplitudes in the signed sum and in the angular integral.
Appendix~\ref{app:amplitudes} specifies the weight without any
choice of parameters left to optimize. Its entries determine $S'$
linearly, whereas $U$ involves the positive part of a sum.
The constant $K'$ is independent of those entries.

\subsection{The mixed moment}
\sectionopening{In this subsection, we describe the estimate of
Section~\ref{sec:mix166} used in Section~\ref{sec:ordinary}.}

In the estimate for prescribed factors in~\cite[Sections~6 and~12]{Liu},
the length of the polynomial in the difference of the two
frequencies affects the admissible level. We keep this polynomial
in its original form when multiplying it by a power of the short
polynomial. For the remaining fourth moment we use completion.
At selected mass $.245$ the resulting upper threshold for the
level is $.59604166\ldots$, so that the level $.596040$ is
available. The distinction between the selected mass and the
actual middle modulus is used in both estimates.

\medskip
\noindent\textbf{Structure of the paper.}
Sections~\ref{notationprelim} and~\ref{proofoutlines} introduce the
notation and describe the proof. In Part~\ref{part:distribution}
we reduce Theorem~\ref{thm:main} to three estimates and recall
the distribution results of~\cite{Liu}. In Part~\ref{part:spectral}
we prove the mixed moment estimate and determine the resulting
level of distribution. Sections~\ref{sec:models} and~\ref{sec:width}
give related estimates that are independent of the final comparison.

In Part~\ref{part:lower} we estimate the signed sum, first for the
original marked intervals and then for their subdivisions.
Part~\ref{part:upper} treats the upper sieve and the angular integral.
We combine the three estimates in Section~\ref{sec:conclusion}.
Appendix~\ref{app:amplitudes} gives the coefficients common to the
signed sum and the angular integral.

\medskip
\noindent\textbf{Acknowledgments.} OpenAI Codex and Anthropic Claude assisted with
drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}\label{notationprelim}
\sectionopening{In this section, we give the conventions for the
five supports of Section~\ref{sec:weight} and the notation inherited from~\cite{Liu}.}
We write $\log_N t=(\log t)/L$ and $[y]_+=\max(y,0)$.
Put $\beta=100/1149$ and
\[
 (\alpha_1,\ldots,\alpha_5)=(.055,.060,.064,.070,\beta).
\]
The integers $55,60,64,70,87$ refer to these supports in order.
In particular the last integer denotes $\beta$ exactly.
All limiting estimates are uniform in the interval of
Theorem~\ref{thm:main}. We fix the amplitudes and all subdivisions
before letting $N$ tend to infinity.

We use the notation of~\cite{Liu}, referred to below as the base
paper. The dispersion argument and the estimates for the two
cusps are those of~\cite[Sections~8--12]{Liu}. We use the
ordinary and order-nine constructions of~\cite[Sections~14--15]{Liu}
and the realization and angular integral of~\cite[Sections~16--17]{Liu}.
For the two signs in the trace formula and the treatment of
oldforms, see respectively Drappeau~\cite[Lemma~4.5]{Dr}
and Saha~\cite[Remark~3.5]{Saha}. For the prime estimate in
the Siegel--Walfisz condition, see Kedlaya~\cite[Theorem~10.11]{Ked}.

In the analytic estimates $b$ may denote the middle exponent,
$p$ a moment parameter and $S,U$ lengths of polynomials.
Their local meanings will be specified at each application.

\section{Outlines of the proofs}\label{proofoutlines}
\sectionopening{In this section, we outline the reduction of
Section~\ref{sec:weight} and the estimates assembled in Section~\ref{sec:conclusion}.}

\proofstep{The weight}
In Part~\ref{part:distribution} we subtract from the signed
sum the excluded pairs and the positive part on products with
at least three factors. The former give the term $\log(1/b)$.

\proofstep{Dispersion}
Part~\ref{part:spectral} extends the fixed powers in the
exceptional large sieve and proves
Propositions~\ref{prop:mix166} and~\ref{prop:mixlevel166}.
The examples for scalar moments explain the use of the
arithmetic coefficients. The additional width estimates are
not needed for \eqref{eq:main-bound}.

\proofstep{The signed lower bound}
In Part~\ref{part:lower} each ordinary term is estimated
before the amplitudes are applied. The order-nine identity
gives a majorant whose excess is supported on three types
of products. We separate this excess according to the size
of a pair of factors. This permits the use of a different
level for each part.

\proofstep{The upper bound}
In Part~\ref{part:upper} we integrate the changes of level
on disjoint regions at each rank. For the last comparison
we stop at eight and use a polynomial upper bound for the
initial correction. The ninth change of level and the local
additions to the signed estimate give an alternative calculation.
The order nine of the identity on the prime side is unchanged.

\proofstep{Estimates used in the proof}
Table~\ref{tab:proof} records the inputs to
Proposition~\ref{prop:reduction}. References in the middle column
are to the preceding paper. The last column gives the results of
this paper that apply or extend those estimates.
\begin{table}[htbp]
\centering\small
\caption{From the distribution estimates to Theorem~\ref{thm:main}}
\label{tab:proof}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.27\linewidth}p{.29\linewidth}p{.37\linewidth}@{}}
\hline
Estimate & Results in~\cite{Liu} & Application here\\
\hline
Distribution of products and primes &
Propositions 5.1 and 6.1 &
Sections~\ref{sec:params} and~\ref{sec:moment-extension}\\
Spectral norms and completion &
Propositions 9.1, 12.1 and 12.5 &
Propositions~\ref{prop:fixed} and~\ref{prop:mix166}\\
Distribution for marked factors &
Propositions 13.1 and 13.3 &
Proposition~\ref{prop:mixlevel166} and Lemma~\ref{lem:choice}\\
Terms from the order-nine identity &
Section 15 &
Lemmas~\ref{lem:majorant}, \ref{lem:cofactor}, \ref{lem:subdiv}
and Proposition~\ref{prop:balanced}\\
Signed lower bound $S'$ &
Proposition 14.1 &
Lemmas~\ref{lem:appendix} and~\ref{lem:signed}\\
Angular upper bound $U$ &
Propositions 17.3 and 17.4 &
Lemma~\ref{lem:angular}\\
Upper sieve coefficient $K'$ &
Propositions 16.3,\newline 16.9 and 16.10 &
Lemmas~\ref{lem:additional} and~\ref{lem:strips},
Proposition~\ref{prop:upper}\\
\hline
\end{tabular}
\end{table}

The signed sum and the integral use the same amplitudes but are
estimated separately. The proof of Proposition~\ref{prop:upper}
uses only the radial integrals and the distribution of products.
In particular, none of the three estimates requires the positivity
of the final expression in~\eqref{eq:sieve-comparison}.

\paperpart{The signed weight and the distribution estimates}\label{part:distribution}
\section{The weight and the reduction}\label{sec:weight}
\sectionopening{In this section, we extend the reduction of~\cite[Section~4]{Liu}
to the subdivisions used in Appendix~\ref{app:amplitudes}.}

\subsection{The five supports}\label{sub:supports}
\sectionopening{In this subsection, we define the weight used in Section~\ref{sec:conclusion} from the integers of Appendix~\ref{app:amplitudes}.}

On the support $i$ clip each endpoint in Appendix~\ref{app:amplitudes}
from below at $\alpha_i$. For a squarefree integer $m>1$ write
$n_{i,j}(m)$ for the number of its prime factors with exponent
in band $j$. For a list $t$ let $\nu_j(t)$ be the multiplicity
of $j$. Expand the aggregate term of the appendix into singletons.
With $x_{i,t}$ the resulting amplitudes, put
\[
 W(m)=\sum_{i=1}^5 {\bf1}_{P^-(m)>N^{\alpha_i}}
 \sum_t(-1)^{|t|}x_{i,t}\prod_{j=0}^{42}
 \binom{n_{i,j}(m)}{\nu_j(t)} .
\]
Here $P^-$ denotes the least prime factor. Set $W=0$ otherwise.

The empty-list coefficients sum to one. On a list of real
shares interpret the same formula using the least share in
the indicator and put
\[
 \mathcal U=\sum_{k=3}^{18}
 \int_{\substack{.055<t_1<\cdots<t_k\\\sum t_j=1}}
 [W(\mathbf t)]_+\frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\]

\subsection{Reduction to three estimates}\label{sub:reduce}
\sectionopening{In this subsection, we reduce Theorem~\ref{thm:main} to the three estimates proved in Sections~\ref{sec:angular} and~\ref{sec:conclusion}.}

Take the smooth interior cutoff $0\le w\le1$ of
\cite[Section~4]{Liu} with trimming width $L^{-A-6}$.
Its integral is $\delta+O(L^{-A-6})$.

\begin{proposition}\label{prop:reduction}
Suppose $\sum_p w(p/N)W(N-p)\ge(S-o(1))\delta H_N$,
$\mathcal U\le U$, and the upper bound of
\cite[(4.3)]{Liu} holds with coefficient $K$ on the
nonnegative cells of the weight and on the excluded pairs.
Then uniformly for the stated intervals, for fixed $.66\le b\le1$,
\begin{equation}\label{eq:sieve-comparison}
 \frac{D_{b,.055}(N,I)}{\delta H_N}
 \ge S-K\bigl(U+\log(1/b)\bigr)-o(1).
\end{equation}
\end{proposition}
\begin{proof}
On the support of $w$ both $p$ and $N-p$ have exponent $1+o(1)$.
A prime remainder has weight one. On a pair the larger share
is at least $1/2-o(1)$, so only nonpositive singleton corrections
can occur. For $r>q^b$ the smaller share exceeds
$33/83-o(1)>.365$. Both factors are unmarked. Subtract the
excluded pairs with coefficient one and subtract $[W]_+$ on
the remaining products of at least three factors. The result
is bounded above by $D_{b,.055}(N,I)$. By the upper estimate
the total subtraction in units of $\delta H_N$ is at most
\[
 K\left(\int_{b/(1+b)}^{1/2}\frac{dt}{t(1-t)}
                  +\mathcal U\right)+o(1)
 =K\bigl(\log(1/b)+\mathcal U\bigr)+o(1).
\]
The ordering $r<q$ accounts for the endpoint $1/2$. Applying
the lower estimate proves \eqref{eq:sieve-comparison}.
\end{proof}

\section{Distribution estimates and the choice of parameters}\label{sec:params}

\sectionopening{In this section, we specify the estimates used from~\cite{Liu} and the order in which we choose the small parameters.
These choices apply in Sections~\ref{sec:moment-extension} and~\ref{sec:mix166}.}

We use the dispersion reduction and the spectral estimates of
\cite[Sections~8--12]{Liu}, with the separate coefficient, smoothness, roughness,
coprimality and auxiliary character hypotheses there throughout.
Only the uniform test at the end of~\cite[Section~13]{Liu} is enlarged.

For products of primes we use~\cite[Section~5]{Liu}, and for
prescribed factors of the remainder we use~\cite[Section~6]{Liu}.
In the first application the auxiliary modulus consists of sieve
variables. In the second it also contains the marked factors.
In either case we restrict the modulus to be coprime to $N$.
The coefficients of the separate modulus groups must meet the
roughness and multiplicity requirements before the dispersion
estimate is applied.

\subsection{Small conductors and coprimality}\label{sub:small}
\sectionopening{In this subsection, we record the uniformity needed for the applications of Section~\ref{sec:balanced}.}

In applying the product estimate for moduli below $N^{.41}$
in~\cite[Section~5]{Liu}, choose the large-conductor cutoff $(\log N)^{B_0}$
after fixing the support and its derivative bounds. Here $B_0$
is independent of the trimming exponent $A+6$. If the accumulated
logarithmic loss is $(\log N)^C$, take $B_0>C+E+1$ for
the desired saving $E$. The complementary Siegel--Walfisz
bound may depend on this fixed $B_0$. In the rough-variable
estimate normalize the smooth coefficients to modulus at most
one first. Restoring their logarithmic factors, insertion of
$(v,k)=1$ on an interval of length $U$ introduces an error
\[
 O((\log N)^C\tau(k)(U/z+1))
 =O_E(U\tau(k)(\log N)^{-E}),
\]
since only prime divisors above the rough cutoff $z$ can occur
and both $z$ and $U$ dominate every fixed power of $\log N$.

\subsection{The exceptional spectrum}\label{sub:spectrum}
\sectionopening{In this subsection, we give the Bessel bound used in the spectral estimates of Section~\ref{sec:moment-extension}.}

We take $\vartheta=7/32$. By Blomer and Brumley~\cite[Theorem~1]{BB}
over $\mathbb Q$, both $|\Im t_u|$ and the exponent at a finite
place are at most $\vartheta/2=7/64$.

\begin{lemma}[The Bessel kernel]\label{lem:kernel}
Uniformly for $v\ge1$ and $|\nu|\le7/32$ real,
\[
 |J_\nu(v)|+|\partial_\nu J_\nu(v)|\ll v^{-1/2}(1+\log v).
\]
\end{lemma}

\begin{proof}
For real $|\nu|\le7/32$ put $a=\nu-1/2$. The Poisson integral~\cite[(10.9.4)]{DLMF}
represents $J_\nu(v)$ as
\[
 \frac{(v/2)^\nu}{\sqrt\pi\,\Gamma(\nu+1/2)}
 \int_{-1}^1 e^{ivu}(1-u^2)^a\,du .
\]
For $v\ge2$ split at distance $1/v$ from either endpoint.
With $r=1-|u|$, the two end pieces of the integral, including
one possible order derivative, are
$O(v^{-1-a}(1+\log v))$, uniformly since
$-23/32\le a\le-9/32$. On the middle piece integrate by
parts once. The boundary terms obey the same estimate, and the
remaining integral is bounded by a constant times
\[
 v^{-1}\int_{1/v}^1 r^{a-1}(1+|\log r|)\,dr
 \ll v^{-1-a}(1+\log v).
\]
For the undifferentiated integral the logarithm can be omitted.

Consequently $|J_\nu(v)|+|\partial_\nu J_\nu(v)|
\ll v^{-1/2}(1+\log v)$, also for $1\le v\le2$ by compactness.
Taking the difference of the two orders and dividing by
$\sin(\pi\beta)$ for $\nu=2\beta$ thus introduces a bounded factor,
uniformly through $\beta=0$ by continuity. The test functions
are smooth on $(0,\infty)$ with compact support, so the repeated
integrations by parts in the high-parameter tail have no endpoint
terms. Fixed powers of the height $x^{\epsilon'}$ are absorbed
by the strict inequalities before the smaller Poisson truncation
exponent is chosen.
\end{proof}

\paperpart{Dispersion and spectral moments}\label{part:spectral}

\section{Extending the spectral moments below one quarter}\label{sec:moment-extension}

\sectionopening{In this section, we extend the uniform test of~\cite[Section~13]{Liu} to a fixed finite set of powers. We keep the square conditions of that paper.
The thresholds enter Section~\ref{sec:ordinary}.}

Write $s$ for the nominal selected mass, $b$ for the actual middle
mass (called $s$ in \cite[Section~12]{Liu}), and $q,r$ for the first and last
modulus exponents, respectively. Thus the convolution lengths are
$x^n,x^{1-n}$ and the modulus lengths are $x^q,S=x^b,x^r$.

\begin{proposition}[The fixed-power estimate]\label{prop:fixed}
Fix any finite integer $P_0\ge7$. Allow
\[
 .236\le s\le .249998,\qquad 2s<T\le .61795,\qquad 2T<1+s .
\]
Assume the square inequalities for the complement at this level for all unselected variables,
including the residual variables. Suppose that at the ideal exponents
some integer $7\le p\le P_0$ satisfies
\[
 B_p(s)=2s-\tfrac12+2(s-9/64)/p<0,\qquad
 G_p(s,T)=2T+4s-137/64-9/(32p)<0.
\]
Use fixed margins in the strict tests. Then the signed ordinary
distribution conclusion of~\cite[Section~6]{Liu} holds with this option. The same
medium estimate applies to a product range under the corresponding
hypotheses of~\cite[Section~5]{Liu}. The cap $P_0$ is independent of $x$.
\end{proposition}

\begin{proof}
\proofstep{Placement}
Take $0<\epsilon_0<.0004$ subject to the earlier smallness conditions
and take the small threshold $\kappa$ as in the original reduction.
On $\kappa\le n\le1/3+\epsilon_0$ choose $0<\eta<\kappa$
sufficiently small and put $D=T-s$. When $n-\eta\le D$, put
the selected variables in group two and distribute the rest in groups one and
three with respective upper bounds $n-\eta,D-n+\eta$. Otherwise place the
selected factors in group one and distribute the rest between groups one and two
with respective upper bounds $n-\eta-s,T-n+\eta$. These are positive since
$n-\eta>D>s$ and $T>2s>1/3+\epsilon_0$. In each case the
upper bounds sum to $D$. Before insertion of an unselected variable $t$
the complement square says that the unused total is at least $2t$,
so at least one group can accommodate $t$. Include the
small-prime polynomial in group one after contraction.
The other groups remain rough and the middle group is squarefree.
As in~\cite[Section~5]{Liu}, fix the assignment
on each rectangle before using separate coefficients.

Thus nominally $b\le s$, $q\le n-\eta$, $q+b+r\le T$ and
$v=T-b-n-r\ge-\eta$ (in the second placement $r=0$ and
$b\le T-n+\eta<s$). We have $n+T<1$, while $2n+2r+b$ is at
most $2T-s+2\eta$ in the first case and
$2/3+2\epsilon_0+.249998$ in the second. Both are strictly below
one. These are the required support and diagonal gaps in \cite[Section~8]{Liu}.
The second Poisson zero exponent satisfies
\[
 3n+q+4r+5b-3\le4T+b-3+4\eta<0 .
\]
The alternatives without a medium variable in \cite[Sections~5--7]{Liu} use the same
upper bound on $T$ as before.

\proofstep{Short estimate and completion}
We display the calculation at ideal sizes. In the spectral
estimates themselves take the actual group exponents and
convolution lengths, passing to nominal bounds only by the
perturbation argument below. Put $d=1-2n-2r-b$, $f_0=n-q$,
$\vartheta=7/32$. In the notation of~\cite[Section~12]{Liu} let $\xi$ be zero on
the real spectrum and the nonnegative logarithmic loss
$\max(0,\log_x(Y_*/Y))$ on exceptional dyads.

The comparison exponent for the holomorphic and continuous spectra
is $4b-1-d-f_0<0$. The larger short exponent for the remaining
spectrum is
\[
 A-\xi=3b-41/64-d-f_0-\xi.
\]
For the second placement with $b\le .24$ this is at most
$2n+4b-105/64<-.013$. For either placement keep only dyads with
$A-\xi\ge-\rho$, $0<\rho\le10^{-5}$, for completion. Then
\[
 d+f_0+\xi\le3b-41/64+\rho,\qquad
 5b\le1.249990<1.28125-2\rho .
\]
Hence $2(d+f_0)<b$ with a fixed margin. For the first Poisson length
$H=x^{b-d-f_0+o(1)}$ and the differencing length $F\ll x^{f_0}$
this gives $H^2>S$, $F\ll H$, $FH\ll S$.

The single-zero corrections have exponent at most
$3b-1+\vartheta<0$. We use no seventh-power length restriction.

\proofstep{Dependence on the moment}
At fixed primitive conductor $l$ and ambient level $z\asymp S^2$
use the primitive measure of~\cite[Section~12]{Liu}. For the separated polynomial
$V_u=\sum_{m\asymp L}a_m\lambda_u(m)$, $L\ll F$,
$\|a\|_2\ll\sqrt L$, the vector is independent of the form $u$.
Multiplying two such polynomials gives coefficients
$h_k=\sum_{ij=k}\sum_{(e,l)=1}a_{ei}a'_{ej}$.

Cauchy first over $ij=k$ and then over $e$ gives
\[
 \|h\|_2^2\le(\max_k\tau(k))
 \left(\sum_m\tau(m)|a_m|^2\right)
 \left(\sum_m\tau(m)|a'_m|^2\right)
\]
with maximum over the product support range. All indices in
$p-1$ multiplications are bounded by a fixed power of $x$ depending
on $P_0$. Thus the coefficient norm for $V_u^p$ is at most
$x^{o(1)}L^{p/2}$ and the length is $O_p(L^p)$, uniformly by
finiteness.

Put $c=2b/p$, $\lambda=\min(\xi,(c-f_0)_+)$ and
$\tau_u=2|\Im t_u|$. For $\lambda>0$ use the exceptional estimate
of~\cite[Section~9]{Liu} on each product dyad of length $M$ with $X=x^{p\lambda}$.
Indeed $XM\ll_p x^{p(\lambda+f_0)}\le x^{2b}\asymp z$.
At infinity restrict the nonnegative ambient sum to the
orthonormal primitive vectors of fixed conductor $l\mid z$
normalized at level $z$, completing this subset to a basis.

The cusp parameter is $1/z$ and on the exceptional spectrum
$1/\cosh(\pi t_u)\le\sec(7\pi/64)$. Thus the general
coefficient bound of Pascadi~\cite[Theorem~1.2]{Pas} applies in the
squared norm with weight $X^{2|\Im t_u|}$. More generally,
if $XM\le z x^{o(1)}$, clip $X$ to $\max(1,z/M)$ when needed.
For $M>z$ use the ordinary estimate, since then $M/z\le x^{o(1)}$.

The change in the weight is $x^{o(1)}$ since $\tau_u\le7/32$.
For $\lambda=0$ the ordinary squared estimate introduces the factor
$1+O_p(F^p/z)$ up to subpowers. Taking the $2p$-th root yields
\[
 \|x^{\lambda\tau_u/2}V_u\|_{2p}
 \ll x^{o(1)}\sqrt L\,x^{(f_0-c)_+/2}.
\]
The multiplier interpolation in \cite[Section~12]{Liu} uses weights $1-1/p,1/p$
between its second and supremum norms, giving exponent
$1/4-b+(b-9/64)/p$ apart from the unchanged divisor factor.
The other two norms remain fourth norms. In particular the dual
numerators are summed at fixed denominator and Mellin height before
bounding the common scalar. The oldform and duality arguments of
\cite[Sections~10--12]{Liu} have no $p$ dependence here. H\"older with
$2p/(p-1),2p,4,4$ therefore gives the squared relative exponent
\[
 1/2-2b+2(b-9/64)/p+\Delta+d+f_0,\qquad
 \Delta=(f_0-c)_++\vartheta(\xi-\lambda)
 \le(f_0+\xi-c)_+ ,
\]
where $d+f_0$ comes from $S/H$. Adding the comparison exponent
$4b-1-d-f_0$ gives $B_p(b)+\Delta$. Since
$A=2T+2b-105/64-2v-f_0$, this is bounded by
\[
 \max\{B_p(b),G_p(b,T)-2v+\rho\}
 \le\max\{B_p(s),G_p(s,T)+2\eta+\rho\}.
\]
This proves the required saving after taking the same roots as
in \cite[Section~8]{Liu}.

\proofstep{Uniformity}
Fix the finite cap and the nominal moment choices before realization.
Choose $\eta,\rho$ so that $2\eta+\rho$ lies strictly inside the
second gap and the diagonal gap persists. The second entry before
majorizing $v$ is $6b+2n+2r-137/64-9/(32p)+\rho$.
A perturbation of the exponents and $n$ by at most $\delta$ changes the bounds by at most
$10\delta$ here, $16\delta/7$ in the first entry and $13\delta$
in the zero frequency. Keep all changes also inside the support,
quarter, completion and diagonal gaps. Choose the retained height
exponent sufficiently small for the remaining savings uniformly
over the finite powers, then the Poisson truncation exponent much
smaller for the tail integrations of~\cite[Section~12]{Liu}. Take all further losses
small. After contraction choose the support of the small-prime
factor, then the mesh of the exponent intervals. Throughout each
interval the moment is chosen using the nominal sum $s$.

\end{proof}

\subsection{The integer thresholds}\label{sub:thresholds}
\sectionopening{In this subsection, we derive the integer thresholds for Proposition~\ref{prop:fixed} used in Section~\ref{sec:ordinary}.}

With $M_0=10^6$ put
\[
 \mathcal B_p=249998-\lceil109375/(p+1)\rceil,\qquad
 C_p=1070310+\lfloor140625/p\rfloor .
\]
For $.236\le s<\mathcal B_{P_0}/M_0$ take the least permitted
$p$ with $M_0s<\mathcal B_p$ and set
$T=\min(.61795,C_p/M_0-2s)-1/M_0$.
Then $M_0 B_p(s)<-4$ and $M_0G_p(s,T)\le-7$ by substitution.
Also $2T<1+s$ and $2s<T$, as seen from
\[
\begin{array}{c|rrr}
 P_0&\mathcal B_{P_0}&C_{P_0}&\text{strict lower bound for }M_0T\\\hline
 40&247330&1073825&579164\\
 128&249150&1071408&573107\\
 109374&249997&1070311&570316
\end{array}
\]
Indeed $C_p$ decreases weakly and the endpoint is open.
At $109374$ the ceiling first reaches one. Larger powers cannot
improve this directed rule. For $j=\lfloor M_0s\rfloor$ the
inequality is equivalent to
$(249997-j)(p+1)\ge109375$, so the least power is
$\max(7,\lfloor109374/(249997-j)\rfloor)$.
For a box lower bound test its right endpoint within the open
interval. For an upper bound intersect with the closed interval and
use $j=\lceil M_0s_{\rm left}\rceil-1$ at the clipped left
endpoint, allowing the limit from below. The function
$(1+s)/2$ is increasing, so its endpoints are reversed.

This extends the choice $7\le p\le40$ in~\cite[Section~13]{Liu}.

\begin{lemma}[Averaging over pairs]\label{lem:pairaverage}
Let $k\ge1$, $S,H,g>0$, and let $\mathcal P$ be a set of
at most $C(S/g)^2$ ordered pairs. Suppose that $B_\pi\ge0$ and
\[
 \sum_{\pi\in\mathcal P} B_\pi
 \ll x^{o(1)}(S/g)^2gH^2x^{\lambda-\xi}.
\]
Then
\[
 \sum_{\pi\in\mathcal P}\sqrt{Fg}\,(gSH)^{(1-1/k)/2}B_\pi^{1/(2k)}
 \ll x^{o(1)}(S/g)^2g\sqrt{FSH}
       \left(\frac HS x^{\lambda-\xi}\right)^{1/(2k)}
\]
for $F>0$, uniformly for $k$ in a fixed finite set.
\end{lemma}
\begin{proof}
Put $r=1/(2k)$. By H\"older's inequality,
\[
 \sum_\pi B_\pi^r\le|\mathcal P|^{1-r}
              \left(\sum_\pi B_\pi\right)^r
 \ll x^{o(1)}(S/g)^2(gH^2x^{\lambda-\xi})^r .
\]
Multiply by $\sqrt{Fg}(gSH)^{1/2-r}$ and use
$gH^2/(gSH)=H/S$.
\end{proof}

\section{A mixed moment of the signed difference}\label{sec:mix166}

\sectionopening{In this section, we estimate the product of the original difference polynomial and a power of the short polynomial. We use completion to estimate its remaining fourth norm.
This gives the second estimate used in Section~\ref{sec:ordinary}.}

In the proof of~\cite[(12.15)]{Liu} the difference polynomial and
the short polynomial in the differencing variable are estimated
separately. We use two representations of the same difference
polynomial. Its original coefficients give an averaged square
estimate for its product with a power of the short polynomial.
Completion and additive duality give the fourth norm needed for
the remaining factor.

\subsection{Estimates on a single dyad}\label{sub:dyad}
\sectionopening{In this subsection, we estimate a single dyadic sum before summing over the moduli as in Section~\ref{sub:level}.}

Retain the hypotheses of Section~\ref{sec:moment-extension}
on the placement and all the coefficient hypotheses of~\cite[Section~12]{Liu}.
Write $b$ for the actual middle exponent. For
$.24\le b\le .249998$ put
\[
 D_b=\tfrac12-2b,\quad a_b=b-9/64,\quad
 d_*=1-2n-2r-b,\quad f_0=n-q,\quad t=d_*+f_0,\quad u=t+\xi .
\]
Here $\xi=0$ for real parameters and
$\xi=\max(0,\log_x(F_*HS/Y))$ on exceptional dyads.
We have $H/S=x^{-t+o(1)}$, $F_*=x^{f_0}$ and
$\vartheta=7/32=D_b+2a_b$. Write
$F\asymp F_*x^{-\lambda}$ with $\lambda\ge0$.
\cite[(12.10)]{Liu} gives the squared exponent $a_b-D_b-u$.

Thus for completion it suffices to consider
$u\le a_b-D_b+10^{-5}$, where $H^2>S$, $F\ll H$ and
$FH\ll S$ as before.

\begin{proposition}\label{prop:mix166}
For each fixed positive integer $k$ in this range of dyads,
the contribution of the retained Maass spectrum to the squared
normalization of~\cite[(12.3)]{Liu} has exponent at most
\begin{equation}\label{eq:mix166}
 -D_b+\frac{a_b-u+(k(u-d_*)-u)_+}{k}
\end{equation}
up to arbitrarily small losses. The estimate is uniform over
any fixed finite set of $k$.
\end{proposition}

\begin{proof}
Fix the ordered pair $s_i=gu_i$, $g=(s_1,s_2)$,
the primitive conductor $l$ at level $z=s_1s_2$, and the
raw dilates as in~\cite[Section~12]{Liu}. Use $K=h_1u_1-h_2u_2$ for the
nonzero difference, with sign fixed. We keep $h_1h_2\ne0$.
For the difference dilate $d_0\mid z/l$ write
\[
 b_1=(d_0,g),\quad b_2=(d_0/b_1,f),\quad
 g_0=g/b_1,\quad d=d_0/(b_1b_2).
\]
Apply the two inverse Hecke identities preceding \cite[(12.12)]{Liu}
directly to the original coefficients. In the notation there
\[
 f=b_2e_2r_0m,\qquad |K|=de_1e_2j_0,\qquad
 e_2\asymp E,\qquad m\asymp L=F/(b_2 E r_0).
\]
All divisor data except $e_2$ are fixed, with $E$ a fixed dyad.

The smooth dependence on $m/L$ comes from the weight functions in
$f/F$ and $fg|K|/Y$. Expand it first, retaining smoothness
in the scaled difference. The condition $(d,e_2r_0m)=1$
separates, and the other conditions on $e_2$ do not involve $m$.
After summing the absolute Fourier coefficients we obtain for each mode
two polynomials on primitive forms $\phi$,
\[
 V_\phi=\sum_{m\asymp L}v_m\lambda_\phi(m),\qquad
 W_\phi=\sum_{j_0\asymp J}w_{j_0}\lambda_\phi(j_0).
\]
The coefficients $v_m$ are bounded and independent of $j_0,e_2$.

Each $w_{j_0}$ is a sum of bounded weights over $e_2$ and
the original pairs $h_1,h_2$ with the prescribed $K$.
The bounded weights include $\mu(e_1e_2)\mu(r_0)$ from
inversion and the associated coprimality conditions.
Both vectors are independent of $\phi$. The length
$J=Y/(Fgde_1E)$ satisfies both bounds
\begin{equation}\label{eq:mixlength166}
 J\ll\frac{HS}{gdE},\qquad
 J\ll\frac{HS}{gdE}x^{\lambda-\xi},
\end{equation}
since $Y\ll FHS$ and $Y\ll F_*HSx^{-\xi}$.

\emph{Fourth norm.}
In the primitive measure of~\cite[Section~12]{Liu} we have
\begin{equation}\label{eq:mix4166}
 \|W\|_4^2\ll x^{o(1)} E g S H/d .
\end{equation}
Indeed, insert the single zeros in the $h_i$ sum.
At each fixed mode the remaining dependence on these indices
outside the two smooth functions of $h_i/H$ is through $K$.
Poisson summation~\cite[(1.8.14)]{DLMF} in $h_2$ gives the completed
expression of~\cite[(12.14)]{Liu}, with the same factor $1/\sigma$,
$\sigma=u_1/H$. The dual numerators are combined at fixed
denominator and Mellin height before estimating the common scalar
as in that proof. Squaring \cite[(12.14)]{Liu} and dividing by $ESH/d$
gives terms bounded up to subpowers by
$1$, $g(H/S)^2$ and $Eg^2H/S^2$. These are $O(g)$ since
$E\ll F$, $FH\ll S$ and $g\ll S$.

For $h_2=0$ the condition $d\mid h_1u_1$ permits
$O(H\min(1,S/(gd)))$ nonzero values of $h_1$.
Each admits at most divisor multiplicity for $e_2\mid K$.
At fixed $j_0,e_2$ there is at most one such $h_1$.
Cauchy over $e_2$ bounds the squared coefficient norm by
$x^{o(1)}EH\min(1,S/(gd))$. For the squared fourth norm,
\cite[(12.5)]{Liu} introduces the additional factor $1+J/S$ up to subpowers.

Use $S/(gd)$ for the minimum on the first term and $1$ on
the second with the first bound of \eqref{eq:mixlength166}.
This proves the required estimate for this correction.
Exchanging the indices gives the other correction.
Simultaneous zeros are excluded by $K\ne0$.
This proves \eqref{eq:mix4166} for the original polynomial.

\emph{Averaged coefficient norm.}
At fixed $g$, with the supremum over admissible divisor,
dilate and separation choices for each ordered pair, we claim
\begin{equation}\label{eq:mix2166}
 \sum_{s_1,s_2:\,(s_1,s_2)=g}\sup\frac dE\|w\|_{\ell^2}^2
 \ll x^{o(1)}(S/g)^2 g H^2 x^{\lambda-\xi}.
\end{equation}
At fixed $j_0,e_2$ the difference equation has multiplicity
$O(1+Hg/S)$ by $(u_1,u_2)=1$. Cauchy at each $j_0$ thus
contributes $O(E(1+Hg/S))$. After summing over $j_0$, each pair
$h_1,h_2$ admits only divisor multiplicity for $e_2\mid K$.
It remains to count the tuples with weight $d$ subject to
$d\mid K$ and $0<|K|\ll R=HSx^{\lambda-\xi}/g$.

Since $d_0\mid g^2u_1u_2$, we have $d\mid gu_1u_2$.
Write $d=d_gd_1d_2$ with $d_g\mid g$ and $d_i\mid u_i$,
using pairwise coprimality from squarefreeness.
Then $d_1\mid h_2$ and $d_2\mid h_1$.
Majorize the supremum by summing over these divisors.
At fixed $d_g,d_1,d_2$ there are $O(HS/(g d_1d_2))$
choices of the nonzero integer $h_1u_1/(d_1d_2)$ and
$O(R/d)$ choices of the nonzero $K/d$. These determine
both nonzero products $h_i u_i$, with divisor multiplicity.

After weighting by $d$, sum harmonically over $d_1,d_2$
and over the divisors $d_g$ of $g$. This gives
$\ll x^{o(1)} HSR/g$ before the remaining factor
$1+Hg/S\ll g$, proving \eqref{eq:mix2166}.

\emph{H\"older with a product polynomial.}
Use the same $W$ throughout this application of H\"older.
The averaged coefficient bound and the product polynomial use
its original smooth weights on the nonzero differences. Completion
is an identity used only to bound the fourth norm of this same
polynomial, including the zero corrections.
The Hecke coefficient inequality of Section~\ref{sec:moment-extension}
gives $WV^k$ a coefficient norm
$\ll x^{o(1)}\|w\|_{\ell^2} L^{k/2}$ and length
\[
 O_k(JL^k)\ll x^{2b-u+kf_0-(k-1)\lambda+o(1)} .
\]
Set $\mu=\min(k\xi,(u-kf_0)_+)$ and
$\tau_\phi=2|\Im t_\phi|$.

The ordinary and exceptional estimates of~\cite[Section~9]{Liu} yield
\[
 \|x^{\mu\tau_\phi/2}WV^k\|_2^2
 \ll x^{o(1)}\|w\|_{\ell^2}^2 L^k x^{(kf_0-u)_+}.
\]
Indeed when $\mu>0$, $x^\mu JL^k\ll z x^{o(1)}$.
No dual gamma factors occur in this application.

Write $A$ for the fixed multiplier in \cite[(12.12)]{Liu} and
$P_\phi$ for the Poisson polynomial of length at most $P$.
Put $q=4k/(2k-1)$. In the primitive spectral measure $d\nu$,
\[
\begin{aligned}
 \int |A P_\phi W V|\,d\nu
 &=\int |A|\,|P_\phi|\,|W|^{1-1/k}|WV^k|^{1/k}\,d\nu\\
 &\le \|A\|_q\,\|P_\phi\|_4\,\|W\|_4^{1-1/k}
       \|WV^k\|_2^{1/k}.
\end{aligned}
\]
Indeed $1/q+1/4+(k-1)/(4k)+1/(2k)=1$. When $k=1$
omit the third factor. In the weighted estimate insert
$x^{\mu\tau_\phi/2}$ in the last norm and compensate by
$x^{-\mu\tau_\phi/(2k)}$ in the integrand before applying
H\"older's inequality. The first norm uses
\cite[(12.12)]{Liu} at $p=2k$, valid by interpolation for $p\ge1$.
The Poisson dilate is absorbed into the fourth norm as in
\cite[(12.15)]{Liu}. Besides $(S/P)^{\vartheta/2}$ the remaining
transform contributes $x^{\vartheta(k\xi-\mu)/(2k)}$.

Let $B=(d/E)\|w\|_{\ell^2}^2$. Apart from the displayed
length and exceptional powers the two norms containing $W$
contribute at most
\[
 x^{o(1)}\sqrt{EL/d}\,(gSH)^{(1-1/k)/2}B^{1/(2k)}.
\]
The raw dilate and multiplier factor changes the square root to
$\sqrt{d_0EL/d}\,g_0^{7/64}
 =\sqrt{F b_1/r_0}\,g_0^{7/64}\le\sqrt{Fg}$.
For fixed $g$, the number of pairs $s_i=gu_i\asymp S$ is
$O((S/g)^2)$. Apply Lemma~\ref{lem:pairaverage} with $B_\pi$
the supremum in~\eqref{eq:mix2166}. The sum is bounded by
\[
 x^{o(1)}(S/g)^2 g\sqrt{FSH}
 \left(\frac HS x^{\lambda-\xi}\right)^{1/(2k)} .
\]
The sum over $g$ is harmonic. The conductor, dilate and divisor
choices contribute $x^{o(1)}$ per pair as in~\cite[(12.15)]{Liu}.

Relative to that calculation at $p=2k$, the final factor
adds $(\lambda-u)/k$ to the squared exponent. Keeping $F$
in~\cite[(12.3)]{Liu} subtracts $\lambda$. Discarding
$-(1-1/k)\lambda\le0$ and using the preceding two estimates gives
\[
 -D_b+\frac{a_b-u+(kf_0-u)_+
        +\vartheta(k\xi-\mu)}{k}.
\]
Put $v=kf_0-u$ and $z=k\xi\ge0$. Then
$\mu=\min(z,(-v)_+)$, whence
\[
 v_++\vartheta(z-\mu)
 \le v_++(z-(-v)_+)_+=(v+z)_+ .
\]
The equality follows separately for $v\ge0$ and $v<0$.
Since $v+z=k(u-d_*)-u$, this proves~\eqref{eq:mix166}.
\end{proof}

\subsection{A uniform level for the signed sums}\label{sub:level}
\sectionopening{In this subsection, we deduce the level used in Section~\ref{sub:mixed} from Proposition~\ref{prop:mix166}.}

For $k\ge2$ and a fixed integer $p\ge7$ put
\begin{align}
 R_k(b)&=a_b+2D_b-kD_b-(a_b+2D_b)/k,\notag\\
 R(b)&=\max_{k\ge2}R_k(b),\qquad
 R^{(p)}(b)=\max_{k\ge2}
     \min\{R_k(b),a_b-kD_b-9/(32p)\}.\label{eq:mixcap166}
\end{align}
For $b<1/4$ both maxima can be restricted to
$2\le k\le\lceil\sqrt{a_b/D_b+2}\rceil$. Indeed,
\[
 R_{k+1}(b)-R_k(b)=\frac{a_b+2D_b}{k(k+1)}-D_b,
\]
whereas the other entry decreases by $D_b$ at each step.

\begin{proposition}\label{prop:mixlevel166}
With the same square inequalities for the complement and placement as in
Section~\ref{sec:moment-extension}, allow nominal selected mass
$.24\le s\le .249997$ and level
\[
 2s<T\le .61795,\qquad 2T<1+s-R(s).
\]
If $B_p(s)<0$ for a fixed $p\ge7$ one may replace $R(s)$
by $R^{(p)}(s)$. All strict inequalities require fixed margins.
\end{proposition}

\begin{proof}
First work at the actual middle mass $b$ with
$d_*>R(b)$ or, in the second case, $d_*>R^{(p)}(b)$ and
$B_p(b)<0$. Use the short bound if $u>a_b-D_b$.
Otherwise choose the least $k\ge2$ with $a_b-u<kD_b$.
Then $u\le a_b-(k-1)D_b$. The first affine entry of
\eqref{eq:mix166} is negative by choice of $k$. Its second entry
\[
 -D_b+(a_b-2u)/k+u-d_*
\]
has slope $1-2/k\ge0$ in $u$. At $u=a_b-(k-1)D_b$
it equals
\[
 -D_b+\frac{a_b}{k}
 +(1-2/k)\bigl(a_b-(k-1)D_b\bigr)-d_*=R_k(b)-d_* .
\]

For the alternative, Section~\ref{sec:moment-extension}
also gives
\[
 -D_b+2a_b/p+(u-d_*-2b/p)_+ .
\]
The first entry is $B_p(b)<0$ and the second is at most
$a_b-kD_b-9/(32p)-d_*$. We may choose the better estimate
on each dyad. This gives strict saving in either case.
The chosen $k$ never exceeds $30000$ since $D_b\ge .000004$
and $a_b<.11$. On the compact range with fixed margins,
the minimum of these finitely many continuous bounds
has a uniform strict gap, including at $u=a_b-D_b$.

For larger $u$ outside the completion range the short
estimate already saves a fixed power.

In both placements $b\le s$ and $d_*\ge1+b-2T-2\eta$
at nominal exponents. The functions $R_k(b)-b$ and
$a_b-kD_b-9/(32p)-b$ have positive slopes
$2k-4+3/k$ and $2k$ respectively. Thus the stated level
test implies the needed local test for $b\ge .24$,
taking $\eta$ small. Both maxima in \eqref{eq:mixcap166}
are positive here, as seen at $k=2$ with $p\ge7$.
This also supplies $2T<1+s$. For $b<.24$ in the second
placement use the short estimate of
Section~\ref{sec:moment-extension}. At a nominal boundary
$b=.24$ the proof at that exponent tolerates small perturbations by
the strict inequalities. As before, take the finite powers
and strict margins first, then the support, height and
truncation allowances in the order of~\cite[Section~12]{Liu}.

The diagonal, zero frequency, continuous and holomorphic
estimates and the charts without medium factors are unchanged.
\end{proof}

For instance, at $s=.242$ take $p=13$. The open upper
threshold on $T$ is $.60365625$ with $R^{(p)}$, compared
with $.60054166\ldots$ with $R$. At $s=.245$ the analogous
thresholds with $p=21$ are $.59604166\ldots$ and $.595859375$.

\section{Restrictions on the moment estimates}\label{sec:models}

\sectionopening{In this section, we give two examples showing the limitations of the separate norm bounds. We then record an estimate on a restricted set of differences.
We use the notation of Section~\ref{sec:mix166}.}

\subsection{What mixed length bounds alone can give}\label{sub:formal}
\sectionopening{In this subsection, we examine which exponents in Section~\ref{sec:mix166} follow from length bounds alone.}

We isolate a scalar restriction on this argument for regular
parameters. Take $\xi=0$, $.24\le b<.25$,
$0\le f_0=u-d_*\le u\le a_b-D_b$.
Normalize the Poisson polynomial by $\sqrt P$, the
difference by $\sqrt{SH}$ and the short polynomial by $\sqrt L$.

\begin{lemma}[Mixed lengths]\label{lem:mixedmodel}
On a probability space consider abstract functions
$A,\mathcal P,W,V$ with
\[
 \|A\|_\infty^2\le X^\vartheta,\qquad
 \|A\|_2^2\le X^{D_b},\qquad X>1,
\]
and for all nonnegative integers $i,\ell,j,r$ with $r\le\ell$
\[
 \int|\mathcal P^i W^\ell V^j|^2\le
 X^{-ru+((i+\ell-2)b+r(b-2u)+\ell u+jf_0)_+}.
\]
These are formal length factors with $r$ copies of $W$ at
original length exponent $2b-u$ and $\ell-r$ at dual length
exponent $b+u$. Even granting this entire family, the bound
\[
 X^{-2D_b}\left|\int A\mathcal P W V\right|^2
 \le X^{-D_b+\delta_*},
\quad
 \delta_*=\min\left\{
 \inf_{p\ge1}\frac{2a_b+(pf_0-2b)_+}{p},
 \inf_{k\ge1}\frac{a_b-u+(kf_0-u)_+}{k}\right\}
\]
is sharp in this model. The infima run over integers.
\end{lemma}

\begin{proof}
The upper bound follows from the pure $V$ moment with
H\"older exponents $2p/(p-1),4,4,2p$ and from
the mixed H\"older argument above. For equality take an atom
of mass $X^{-2a_b}$ on which the squared values are
$X^\vartheta,X^{a_b},X^{a_b},X^{\delta_*}$ respectively,
and take all four functions zero elsewhere.
The multiplier bounds follow from $\vartheta-2a_b=D_b$.

We have $\delta_*\le f_0$ by taking $p\to\infty$.
For $i+\ell\ge2$ the exponent on the right of the moment
constraint is at least $(i+\ell-2)b+jf_0$ since
$b\ge2u$ and $\ell\ge r$. For $i+\ell=0$ use the pure
moment with $p=j$ when $j>0$.
For $i+\ell=1$ and $j>0$ use $p=2j$ if $r=0$
and $k=j$ if $r=1$. The remaining cases use $u\le a_b$.
This verifies the constraints and direct substitution gives
equality. The example imposes no arithmetic relations on
the four functions.
\end{proof}

\subsection{Separate moments}\label{sub:separate}
\sectionopening{In this subsection, we compare the separate moments of Section~\ref{sec:moment-extension} with the mixed bound of Section~\ref{sub:formal}.}

In the placement of~\cite[Section~13]{Liu}, take the limiting exponents
$q=n$, $r=T-s-n$ and set $h=2T-1$. Consider abstract scalar
functions $A,P,D$ on a probability space with
\[
 \|A\|_2\le1,\quad \|A\|_\infty\le X^{7/64},\qquad
 \int |P|^{2j}\le X^{(js-2s)_+},\quad
 \int |D|^{2j}\le X^{(j(s+h)-2s)_+}
\]
for every integer $j\ge1$ and $X>1$. These are the sizes in
the separate moment estimates for the multiplier and the two
normalized polynomials at lengths $X^s,X^{s+h}$.

\begin{lemma}[Separate lengths]\label{lem:separate}
For $0\le h\le7/64$ and $s\ge7/64$, the loss
$|\int APD|^2\le X^h$ from H\"older with exponents $2,4,4$
is sharp in this model.
\end{lemma}

\begin{proof}
Put $w=7/32$ and on a single atom of
mass $X^{-w}$ give the three functions the values
\[
 A=X^{w/2},\qquad P=X^{w/4},\qquad D=X^{w/4+h/2}
\]
and zero elsewhere. For $D$ at $j=1$ use $h\le w/2$.
For $j\ge2$ use $(j-2)w/2\le(j-2)s$.
The calculation for $P$ is the same with $h=0$. The square of the integral is $X^h$.
\end{proof}

On the limiting line
$T=(3-3s)/4$ this applies for $25/96\le s\le .291666$,
where $2T+3s-2+h=0$. Thus separate scalar moments alone
cannot give a strict power saving there. These artificial functions
satisfy no prescribed Hecke relations. An improvement from correlations
of the arithmetic coefficients remains possible.

\subsection{A restriction by repeated prime factors}\label{sub:repeat}
\sectionopening{In this subsection, we restrict the difference in Proposition~\ref{prop:mix166} according to its prime factorization.}

For the use of the radical in the $abc$ problem, see~\cite{Family}.
We prove the following elementary estimate directly. Neither this
estimate nor any result on $abc$ enters Theorem~\ref{thm:main}.

Write $Q(n)=|n|/\operatorname{rad}(|n|)$ for $n\ne0$.
In Proposition~\ref{prop:mix166} put $A'=h_1u_1$,
$B'=h_2u_2$ and $K=A'-B'$, all nonzero.

\begin{lemma}[Repeated factors]\label{lem:repeated}
For fixed $\sigma>0$ restrict the original difference polynomial
to $\max(Q(A'),Q(B'),Q(K))\ge x^\sigma$.
When $d_*>0$, its contribution to the squared normalization in
that proposition has exponent at most
\[
 a_b-D_b-u-\sigma+o(1).
\]
\end{lemma}

\begin{proof}
Indeed for squarefree $m$ of polynomial size and $Y\ge1$,
\[
 \#\{0<|n|\le Y: Q(mn)\ge x^\sigma\}
 \ll Yx^{-\sigma+o(1)} .
\]
To see this fix $0<\eta<1$ and put $t=1-\eta$.
The multiplicative function $Q(mn)^t$ of positive $n$
has values $p^{jt}$ at $p^j$ for $p\mid m$ and
$p^{(j-1)t}$ otherwise, for $j\ge1$.
Its convolution with the M\"obius function is nonnegative.
Summing the divisor expansion gives an upper bound for the mean
of
\[
 \prod_{p\nmid m}(1+O_\eta(p^{-1-\eta}))
 \prod_{p\mid m}(1-p^{-\eta})^{-1}=x^{o(1)},
\]
since $\omega(m)=o(\log x)$ uniformly. Apply Markov's
inequality and take $\eta$ arbitrarily small.

In the proof of \eqref{eq:mix2166}, $d=d_gd_1d_2$ is squarefree.
Use the count on $A'/(d_1d_2)$ with $m=d_1d_2$ or on $K/d$
with $m=d$. For $B'$ exchange the two original products.
Each restriction therefore saves $x^{-\sigma+o(1)}$ in
\eqref{eq:mix2166}, with the same divisor multiplicities and
harmonic sums. Use $k=1$ in the mixed proof, so no fourth
moment of the restricted polynomial is needed. The positive
part in \eqref{eq:mix166} vanishes, proving the assertion.
\end{proof}

For instance $b=.245$ and $u=.07$ give a strict saving when
$\sigma>.024375$.

The remaining range includes squarefree differences.
For the three marks $0,1,\infty$ on $p/N$ with $(p,N)=1$,
if $N-p$ is squarefree then
$\operatorname{rad}(p(N-p)N)=p(N-p)\operatorname{rad}(N)$.
This identity has the same form regardless of the number of
prime factors of the remainder. For any fixed number of distinct
interior primes, their zero contacts alone contribute the sum
of their logarithms, within $O(\log\log N)$ of the sum of
the heights. Thus the three-mark height threshold cannot by
itself provide the missing signed saving.

\section{Further width estimates for the upper sieve}\label{sec:width}

\sectionopening{In this section, we give three additional admissible levels. We use the original ceiling $.61795$ in the proof of Theorem~\ref{thm:main}.
The estimates refine Section~\ref{sec:capdirect}.}

The last level chosen for each retained term determines its placement.
In the next three subsections $x$ is the first variable, and $X$ the
asymptotic parameter.

\subsection{A width estimate from the first modulus group}\label{sub:first}
\sectionopening{In this subsection, we vary the first modulus in the construction of Section~\ref{sec:capdirect}.}

\begin{proposition}[The first modulus group]\label{prop:width}
We enlarge the ceiling for the complete products to $\Theta=.620475$.
Retain the original levels for subsets and widths, with their
respective upper bounds. For $w=t_j$ one may also take
\begin{equation}
 T=\min\{.620475-.545w,1-E_j\}.
 \label{eq:first-group-width}
\end{equation}
Impose the square inequalities for the initial segments as
in~\cite[(5.4) and the discussion following (16.2)]{Liu},
with the same convention at rank three.

\end{proposition}

\begin{proof}
It suffices to justify a level attaining the maximum. In particular
it dominates the first subset level. The proof applies at every
fixed rank $j\ge3$ with the indicated definition of $E_j$.

The larger ceiling is still strictly below $.64$ in the complete
product reduction. At the first two ranks the small modulus argument
is unchanged.

Fix a retained term and a medium range with
$\kappa\le n\le 1/3+\epsilon_0$. Use ideal exponents for the placement,
writing $A=n-\eta$, $v=2T-1$, and $x=t_1$, $y=t_2$, $z=t_3$.
Here $\eta$ is a width parameter much smaller than $\kappa$
and the subsequent contraction gap. The decomposition is independent of $n$.
If $v\le x$, place $x$ in the middle group and use the full
squares to distribute the other variables between the outer groups with bounds $A,T-x-A$.

The second bound is positive since $T-x\ge (1-x)/2-e$.
Otherwise put $x$ in the middle, using upper bounds $A,T-v-A$
for the outer groups. Insert variables $2$ through $j-1$ in those
two groups. The tests in $E_j$ give the necessary squares
against their total bound $1-T$. If the third variable occurs before $j$, the retained cube implies $y+2z\le1-T$
if $x+z\ge v$. If $x+z<v$, then $y+2z\le x+2z<3v/2<1-T$
since $v\le.24095$.

Starting with variable $j$ try the first group, then the third,
then the middle with upper bound $v$, in that order. If all three
fail, add the variable to the middle and fix its new exponent $s$.
For this insertion of size $t$, the previous outer exponents $q,r$
satisfy $q+t>A$ and $q+r+s+t\le T$ by the full square.
Hence $r<T-s-A$. Complete the factorization with upper bounds $A,T-s-A$ by the
remaining full squares. If no failure occurs use the final
middle exponent $s\le v$. In both cases
\[
 q\le A,\qquad q+r+s\le T,\qquad 2n+2r+s\le1+2\eta .
\]
Indeed on failure $2n+2r+s\le2T-s+2\eta$, and without
failure $r\le T-v-A$. The same inequalities hold in the
initial case $v\le x$ with $s=x$. Crucially, whenever $s>x$
at least one variable of size at most $w$ was refused by the first
group before entering the middle. Thus even without a failure
of all three groups we have
\begin{equation}
 n-q\le w+\eta,\qquad s\le v+w\le.24095-.09w
 \qquad(s>x).
 \label{eq:first-group-margin}
\end{equation}

Contract the ideal sieve exponents by $c<1$ with $1-c<10^{-10}$.
Choose $\eta$ sufficiently small compared with $1-c$ and
$\kappa$, then take all support and mesh errors sufficiently
small as in the realization of the original widths. The contracted
diagonal is bounded before these errors by
$2n(1-c)+c(1+2\eta)<1$. The first group has room for the
small-prime divisor, and $n+T<1$ with a fixed margin. Hence
\cite[(8.1)]{Liu} applies. Now write $b$ for the actual
middle exponent and $q,r$ for the actual outer exponents.

We may ensure $b\le s+10^{-8}$, and for $s>x$ we have
$f_0=n-q\le w+10^{-8}$. The second Poisson zero exponent
$3n+q+4r+5b-3$ is at most $4T+b-3+10^{-6}<0$ since
$n+r\le T-s+\eta$ before contraction. The coefficient
and roughness requirements are the same as in the original
placement, as all assignments are made on rectangles before
separating coefficients.

For clarity we use the estimate \cite[(12.17)]{Liu} itself,
prior to the deduction of~\cite[(12.2)]{Liu}.
Its two exponents in the actual variables are
\[
 3b-.640625-d_*-f_0-\xi,\qquad
 B_p(b)+(f_0-c_p)_+
       +\vartheta\big(\xi-(c_p-f_0)_+\big)_+,
 \qquad c_p=2b/p ,
\]
where $d_*=1-2n-2r-b>0$ and $\vartheta=7/32$.
Here the estimate for the second exponent is needed only if
\[
 d_*+f_0+\xi\le3b-.640615 .
\]
These formulas hold with the enlarged ceiling. Indeed the
normalization \cite[(12.3)]{Liu} uses $4b-1-d_*-f_0<0$,
the completion requires $5b<1.28123$, and the single-zero
bound requires $3b-1+\vartheta<0$, all with fixed margins.

The ceiling in the earlier sufficient criterion is used in
passing from these estimates to a uniform test in $T$.
Any fixed $7\le p\le2048$ is available here by iterating
the coefficient product inequality after \cite[(12.5)]{Liu}
to length $O_p(F^p)$ with norm $X^{o(1)}L^{p/2}$
for the polynomial of length $L$ in the proof of
\cite[(12.12)]{Liu}. The exceptional weight uses
$Z_0=X^{p\lambda_0}$ with $Z_0 F^p\le X^{2b}$ up to subpowers
when $\lambda_0>0$, exactly as there. The number of
iterations is bounded independently of the main parameter,
so height losses can be taken uniformly small.

If $b\le.236$, take $p=7$. The condition $d_*+f_0+\xi\le3b-.640615$ implies
$7(f_0+\xi)-2b\le19(.236)-7(.640615)<0$,
so the second exponent is at most $B_7(.236)=-.00075$.
This includes $s=x$, where we used no upper bound on $f_0$
from factorization. If $b>.236$, then $s>x$ and $w\le.055001$
by \eqref{eq:first-group-margin}. Take
\[
 p=\min(2048,\lfloor .4719/w\rfloor).
\]
Then $p\ge8$ and $pf_0\le.4719+2048\cdot10^{-8}<2b$.

The second exponent is at most the larger of $B_p(b)$ and
\[
 (2+3\vartheta)b-\tfrac12-.640615\vartheta
         +\frac{1.5625b-.28125}{p}.
\]
The latter dominates $B_p(b)$ since
$3b-.640615-2b/p>0$ for $b>.236$ and $p\ge8$.
Using $u=.24095001$, we have $b\le u-.09w$ and
$1/p\le1/2048+w/.416899$. Consequently the last display is
at most
\[
 (2+3\vartheta)u-\tfrac12-.640615\vartheta
 +\frac{1.5625u-.28125}{2048}
 +w\left(\frac{1.5625u-.28125}{.416899}-.09(2+3\vartheta)\right)
 <-.00005 .
\]
This proves the required medium estimate uniformly in $n$.
The remaining charts with two long unrestricted variables use the
unchanged argument at $T'=.64$. Hence this option applies to
all the complete products, including the excluded pairs.
\end{proof}

\subsection{Using the second exceptional range}\label{sub:second}
\sectionopening{In this subsection, we refine Proposition~\ref{prop:width} for small $w$ by estimating the second exceptional range.}

\begin{proposition}\label{prop:exceptional}
For $0<w\le .004$ we may further allow
\[
 T=\min\{.620645-.58w,1-E_j\}.
\]
\end{proposition}

\begin{proof}
The largest permitted ceiling is now $.620645$. The previous factorization
proof still applies, since $v\le .24129$, so $3v/2<1-T$.
For $s>x$ it gives $b\le .24129001-.16w$ and $f_0\le w+10^{-8}$.
For $b\le.236$ use the previous argument. For $b>.236$ take $p=12$.

We now invoke the full range of the exceptional spectral large sieve
in Pascadi~\cite[Theorem~1.2, (1.4)--(1.5)]{Pas}. At infinity the cusp parameter
is $1/z$. With $M$ the dyadic length of a general coefficient
vector, the allowed weight $Z_0^{2|\Im t_u|}$ extends to
$Z_0\ll\max(1,z/M,z^2/M^3)$. In the primitive measure, restrict
the nonnegative ambient sum to the required orthonormal primitive
subset, exactly as in the basic moment argument. Since
$M\ll F^{12}\ll X^{12 f_0}$ up to subpowers and
$12 f_0<2b$, the unweighted length factor is bounded.

Choose
\[
 \lambda=\min(\xi,b/3-3f_0).
\]
It is nonnegative and $Z_0=X^{12\lambda}$ satisfies
$Z_0 M^3\le X^{4b+o(1)}=z^2 X^{o(1)}$.
Any subpower excess is absorbed by the bound $2|\Im t_u|\le7/32$.
Shorter dyads also meet this test. Thus in the completed estimate
the only remaining exceptional contribution in the squared exponent is
$\vartheta(\xi-\lambda)$.
On the dyads requiring completion retain $\xi\le3b-.640615-f_0$. The exponent is at most
\[
 \max\{B_{12}(b),\ B_{12}(b)+\vartheta
 (3b-.640615-b/3+2f_0)\}.
\]
Both affine entries increase with $b$. Substitute the above upper
bounds on $b$ and $f_0$ and test $w=0,.004$. Both entries are
below $-2\cdot10^{-5}$ by substitution. This proves the additional estimate, which
exceeds the preceding affine level before imposing $1-E_j$
for $w<.000170/.035$. No integrated saving from either new
width is included in our numerical result.
\end{proof}

\subsection{Interpolation with two exceptional weights}\label{sub:interp}
\sectionopening{In this subsection, we interpolate the exceptional estimates of Section~\ref{sub:second}.}

\begin{proposition}\label{prop:interpolation}
One further improvement, on $0<w\le .004$, is the level
\[
 T=\min\{.6206505-.5775w,1-E_j\}.
\]
\end{proposition}

\begin{proof}
The preceding placement uses $v\le .241301$ and gives
$b\le .24130101-.155w$ if $b>.236$. In this paragraph write
$a=.0862+1.6w$, so $1/12\le a\le1/10$. For $j=10,12$
use the full weight $\lambda_j=4b/j-3f_0>0$ without truncation.
The preceding large sieve argument gives
$\|X^{\lambda_j\tau_u/2} V_u\|_{2j}\ll X^{o(1)}\sqrt L$.
The measure is the same at both endpoints. Take $t\in[0,1]$
with $a=t/10+(1-t)/12$. H\"older applied to the weighted
polynomials gives
\[
 \|X^{\lambda\tau_u/2}V_u\|_{2/a}\ll X^{o(1)}\sqrt L,
 \qquad \lambda=t\lambda_{10}+(1-t)\lambda_{12}=4ba-3f_0 .
\]
Indeed the two exponents on their powers in the integral are
$t/(10a)$ and $(1-t)/(12a)$, summing to one.

At $\lambda>\xi$ discard the surplus pointwise.
Interpolate the multiplier at $2/(1-a)$ and keep the other
fourth norms. The completed exponent is bounded by the maximum of
\[
 B=2b-\tfrac12+2(b-9/64)a,\qquad
 E=B+\tfrac7{32}(3b-.640615-4ba+2f_0).
\]
Here $\xi\le3b-.640615-f_0$ as before. Substitute the upper
bounds for $b,f_0$ in both expressions. The two quadratics in $w$
are concave and have negative derivative at zero. Their values
there are respectively $-.000041435876$ and $-.00002230361775$.

This provides a uniform margin. It uses an extra exceptional weight
at both endpoints of the interpolation. Interpolation of unweighted
integer powers alone gives no such conclusion.
\end{proof}

\paperpart{The signed lower bound}\label{part:lower}

\section{The ordinary terms in the signed lower bound}\label{sec:ordinary}

\sectionopening{In this section, we first estimate the terms with the original marks. We apply the mixed estimate to whole signed terms and describe two further additions used in intermediate comparisons.
The final choice is made in Section~\ref{sec:conclusion}.}

\subsection{Choice of the lower bound for each term}\label{sub:choice}
\sectionopening{In this subsection, we combine the estimates in Sections~\ref{sec:moment-extension} and~\ref{sec:mix166} for each list of marked factors.}

For a fixed list $t$ of one, two or three marks, let
$C^{(0)}_{i,t}$ be the signed lower estimate of~\cite[Section~14]{Liu}
and $C^{(1)}_{i,t}$ its analogue with $p\le109374$ in
Proposition~\ref{prop:fixed}. Keep the square inequalities,
the initial estimate and the upper limit $.61795$ in both cases.
For $32$ triples we refine the first integral in $C^{(0)}_{i,t}$
using widths $(200,200)$ instead of $(360,300)$ in millionths.

All subsequent integrals in this estimate use the original levels.

\begin{lemma}[Choice of the signed estimate]\label{lem:choice}
Let $\mathcal C_{i,t}$ consist of the preceding lower bounds
and, when applicable, the bound of Proposition~\ref{prop:mixlevel166}
integrated as below. In the normalization of~\cite[Section~14]{Liu}
the contribution of these lists is bounded below by
\[
 \sum_{i,t}x_{i,t}\max_{C\in\mathcal C_{i,t}} C-o(1).
\]
\end{lemma}
\begin{proof}
For each $(i,t)$ the estimates concern the same signed sum.
Take the maximum after completing the integration for that sum.
Now $x_{i,t}\ge0$, and the family of estimates is finite.
\end{proof}

In the extended estimate take $J=11$ in the delay integral
of~\cite[Section~14]{Liu}. Include every initial subset whose
range of sums meets the enlarged interval. The widths in units of $10^{-6}$ are
\[
\begin{array}{c|r|c|c}
 \text{rank}&\text{initial}&\text{first integral}&\text{second integral}\\ \hline
 1&1 &(6,45)&(75,180,190)\\
 2&12&(65,80)&(300,440,500)\\
 3&60&(360,300)&\text{---}
\end{array}
\]
In the first integral we proceed downwards from the support cutoff while the
upper endpoint is at least $.016$. The second uses $.021$ for
the first additional variable and $.013$ for the second. All included
variables are above $.011$. For seven occurrences of band zero at
$\alpha=.055$ use only the initial negative estimate, since the
upper endpoint sum is $.49$.

\subsection{The third and fourth radial integrals}\label{sub:third}
\sectionopening{In this subsection, we estimate the first two radial integrals needed for the upper bound in Section~\ref{sec:capdirect}.}

For the original upper sieve we recompute the third and
fourth integrals of~\cite[Section~16]{Liu}. Keep the same scale $768$ for
angular coordinates and $262144$ for the delay tables. Use
angular steps $1/192,1/96,1/48,1/48$ and delay widths
$1/128,1/64,1/32,1/16$ in the successive delay intervals
$[2,4],[4,6],[6,8],[8,12]$ for the third integral.
For rank four take delay width $1/32$ and angular steps
$1/96,1/48,1/24$ changing at $5/2$ and $5$.

The original upper and lower interpolations apply on each cell.
The cells still have integral midpoints on the stated angular scale.
There are $70498224$ and $1217413120$ cells respectively.
With the original tail contribution kept separately the core bounds are
\[
 I_{3,\mathrm{core}}\le .1292295120,\qquad
 G_{4,\mathrm{core}}\ge .0359226133.
\]
All previously included disjoint pieces are unchanged.
In units of $10^{16}$ each vertex weight is less than
$1/20000$ by the relative angular widths at most $1/48$ and
delay basis weights at most $1/16$, including outward rounding.
There are at most sixteen vertices. The plane values used here
are bounded by $1000$ in units of $10^{10}$, so even the sum
of the absolute contributions fits in 128 bits.
The old upper contribution before contraction may therefore be reduced to
\[
 \begin{aligned}
 &6.536895114922273920-(.1293413180-.1292295120)\\
 &\qquad -(.0359226133-.0352221540)=6.536082849622273920.
 \end{aligned}
\]
Dividing by $1-10^{-10}$ and rounding up gives $K=6.536082851$.

\subsection{Integer bounds for the mixed moment}\label{sub:mixed}
\sectionopening{In this subsection, we give the rounding rule for Proposition~\ref{prop:mixlevel166} and specify the lists used in Section~\ref{sub:choice}.}

For $s$ in $(.241,.249997)$ let $m=\lceil10^6s\rceil$.
Apply Proposition~\ref{prop:mixlevel166} at the right endpoint
$m/10^6$, taking
\[
 p=\max\left(7,\left\lfloor109374/(249998-m)\right\rfloor\right).
\]
Write $a=m-140625$ and $r=500000-2m$ in integer units. Put
\[
 J_m=\max_{2\le k\le140}\min\left\{
 \left\lceil\frac{(k-1)a-(k^2-2k+2)r}{k}\right\rceil,
 a-kr-\left\lfloor\frac{281250}{p}\right\rfloor\right\}.
\]
Offer the additional level
$(\lfloor(10^6+m-J_m)/2\rfloor-1)/10^6$
with the complement inequalities. The range of $k$ suffices by
\eqref{eq:mixcap166}. We have $rp-2a\ge4p$ and the diagonal
and mixed inequalities have a margin of at least $2\cdot10^{-6}$ in the
doubled level. In fact the two functions defining the minimum
in \eqref{eq:mixcap166} have slope greater than one, and
the fixed $p$ works on the whole cell.

Include $m=241000$ for an upper bound at the left endpoint.
Comparing successive integers $241000\le m<249997$ gives
$T_{m+1}\le T_m$ for the rounded levels. Thus
for a ceiling one may use the floor of the scaled left endpoint
clipped from below at $241000$ and omit the final subtraction.
The directed levels are
\[
\begin{array}{c|rrrrrr}
m&241000&242000&245000&248000&249000&249997\\ \hline
10^6 T&604405&603655&596040&587849&583334&571115
\end{array}
\]
The first and last entries use the corresponding one-sided convention.
Apply Lemma~\ref{lem:choice} with these levels on the same partition.

\proofstep{The lists of marks}
In the notation of Appendix~\ref{app:amplitudes}, the $32$ triples
for which the first integral is refined are
\[
\begin{array}{c|l}
 i& t\\ \hline
1&039,049,089,099,118,128,129,138,139,148,178,179,188,189,199\\
2&029,048,089,128,129,138,148,178,179,188,189\\
3&088,128,129,138,178,179
\end{array}
\]
For the mixed estimate consider the original lists of length at most
three, with upper endpoint sum below $.499879$. For a singleton
use indices $14,15$. For a pair or triple require a nonempty
sublist $J$ with
\[
 \sum_{j\in J} a_{i,j}<.249997,\qquad
 \sum_{j\in J} a_{i,j+1}>.241,\qquad
 a_{i,j}=\max(\alpha_i,a_j).
\]
Here the endpoints are those of~\cite[Section~4]{Liu} and
repetitions are counted. Apply the rule only to terms in
Appendix~\ref{app:amplitudes} belonging to the original bands.

For the estimate without the mixed moment the corresponding lower
endpoint is $.247330$ and the singleton index is $15$.

\subsection{Two local additions to the lower bound}\label{sub:local}
\sectionopening{In this subsection, we derive the two additional terms used in Section~\ref{sub:comparison} and omitted from Lemma~\ref{lem:signed}.}

\proofstep{The empty mark at $.070$}
The estimate of~\cite[Section~14]{Liu} uses only the constant lower estimate at $.570$.
Expand six times by the first-prime identity, retaining the
constant continuation except at the sixth variable on
$.070>y_1>\dots>y_6>.059$. There increase the level to $.588$.
Indeed the old residual through rank six is at least $.150$,
larger than twice every new share, and all inherited square
and odd cube tests hold. At the new level take the first three
shares of mass $.177<s<.210$. The four original constraints of
the signed estimate of~\cite[Section~14]{Liu} have right sides at least $.5885$,
$.6103125$, $.6303125$, $.800625$. The square inequalities for the complement
are at most $.490$. The placement has a fixed margin.

Writing $m=\sum_i y_i$, both $(.570-m)/y_6$ and
$(.588-m)/y_6$ lie in $(2,4)$. Here
$B_-(v)=\log(v-1)/v$ has derivative at least
$(4/3-1.1)/16>.014$ since $\log 3<1.1$.
The sixth term has positive sign. Its integral
against the ordered harmonic measure exceeds
\[
 \frac{4(.014)(.018)}{(.070)^2}\frac{(22/129)^6}{720}
 > 7\cdot10^{-9},
\]
since $\log(70/59)\ge22/129$. The partition in
Section~\ref{sec:angular} is unchanged.

\proofstep{Four marks with zero previous lower bound}
Write $\alpha$ for the rough cutoff and $m$ for the sum
of the four marked shares. Consider boxes on which the
original residual is less than $2\alpha$ everywhere, verified
by an upper enclosure including also the extended powers.
Both the original lower bound and its first increment vanish
on these boxes. Suppose the extended choice gives a uniform
residual $L>\alpha$ there. Apply Buchstab's identity as in~\cite[Section~14.1]{Liu} starting
at $y=\alpha/2$ to the four-mark sequence. In each group
$[\ell,h)$ of the complete partition of $[y,\alpha)$
use an independent five-mark level with residual at least
$R$ after subtraction of $m$ and the new share. The new
lower bound on the box is at least
\[
 \left[V_-(L,y)-\sum_{[\ell,h)}
             V_+(R,\ell)\log(h/\ell)\right]_+ .
\]
Indeed the removed terms have a least eligible prime of share
$v\in[y,\alpha)$, and are sifted at $v$. The function
$V_+(R,v)=4B_+(R/v)/v$ decreases weakly in both arguments,
since $B_+$ decreases and $sB_+(s)$ increases.

The new placement is independent of the four-mark level.
All five-mark choices use their own square tests or initial bound.
For $R\le 2v$ one can shorten the upper cutoff to $R/2$
without changing the upper bound $4/R$.

Use initial step $.0004$ and 64 equal intervals with endpoints
rounded down on the grid of denominator $9192000000$.
Discard the entire box if one subinterval has $R<.002$. Bound the
logarithms above by trapezoids, and the initial harmonic masses
below by midpoints, dividing by the factorials of repeated cells
as in~\cite[Section~14]{Liu}. The initial density is below $49$
and each integrand after subdivision is at most $2000$.

The $10^{15}$-scaled product before division is bounded by
$2000\cdot10^{15}(.295\cdot9192000000)^2<2\cdot10^{37}$.
The resulting increments at $\alpha=.055$, in units of $10^{-15}$,
are given below
before multiplying by the actual amplitude.
\[
 \begin{array}{c|rrr}
 \text{marks}&(0,4,4,4)&(0,4,4,5)&(0,4,4,6)\\ \hline
 \text{increment}&12931338&872331122&1126415468
 \end{array}
\]
They are disjoint from the earlier integral even when the old
and new meshes differ, by the vanishing of the previous integrand.

\section{A simultaneous cancellation in the order-nine identity}\label{sec:joint-order-nine}

\sectionopening{In this section, we extend the range of the marks by applying the identity of Heath-Brown~\cite{HBidentity} to the prime variable. The terms removed from this identity give a nonnegative excess.
Section~\ref{sec:hb9long} treats the case of one long variable.}

Extend the marks of~\cite[Section~4]{Liu} to band $21$, namely
$[.333,.36)$. We use a negative singleton $(21)$ and positive
pairs $(j,21)$ for some $0\le j\le3$. The old formula for $W$
continues to apply, with the product now through index $21$.
The larger member of a pair of prime factors has exponent at
least $1/2-o(1)$. When $b\ge .66$, the smaller member on a bad
pair has exponent at least $.66/1.66-o(1)>.36$.

Thus the initial comparison still holds for $b\ge .66$,
with the angular integral computed using the enlarged weight.

We use the notation of~\cite[Section~15]{Liu} locally. Here $m$ is the
variable on the prime side, $s$ the exponent of the large mark
in $N-m$, $\alpha$ the lower cutoff on the quotient, and $u$
the exponent of the second mark if present. As there we work
on the smooth interior support, where $\log_N m=1+o(1)$.
The difficulty in crossing $1/3$ is that five or six ordinary
variables may now survive the medium tests. Deleting just the terms
with five separate large primes in five separate variables has the
wrong sign. We also delete terms in which two of them share a variable.

\subsection{Medium ranges and exceptional boxes}\label{sub:medium}
\sectionopening{In this subsection, we isolate the products for which the argument of Section~\ref{sub:remaining} requires a separate estimate.}

Use $540$ strips $[l,h)$ of width $.00005$ starting at $.333$.
Set
\[
\begin{aligned}
 T&=1-4h/3-.001,& d&=\max(.1113,h/3+.00016),\\
 a_0&=.000001,& a_1&=d+.0001,\\
 a_2&=h+.00005,& a_3&=1-T-.00004,\\
 A_*&=h+.00015,& E_*&=1-T-.0001 .
\end{aligned}
\]
Retain the definitions of $m_*,n_*,b_*,r_*$ of~\cite[Section~15]{Liu}
with these parameters. The same four placements give the
medium ranges $[a_0,a_1]\cup[a_2,a_3]$. Substitute
$h=.333+.00005j$, $1\le j\le540$, in those inequalities.

In particular, with $\omega=18a_0$,
\[
\begin{gathered}
 1/9<d,\quad d+a_0<a_1,\quad
 3d>A_*+.00006,\quad A_*+.00006<a_3,\\
 3/7+\omega<a_3,\quad 2(a_2-d)<a_3,\quad 2a_3+d>1+\omega,\\
 5a_2/2+\omega<1,\quad 3(1-a_3+a_2/2)/5+\omega<a_3 .
\end{gathered}
\]
All classifications use the same fixed support margins and
dyadic $o(1)$ convention as \cite{Liu}.

Expand the rough von Mangoldt function by the order-nine
identity, with $Z=(2N)^{1/9}$. Call a variable small if its
dyadic exponent is below $.0001$. Consider the boxes
with four, five or six non-small variables, all ordinary, of
exponents in $[d-.00001,A_*+.00006]$. All removals will
take place inside these boxes.

\subsection{The modified majorant}\label{sub:major}
\sectionopening{In this subsection, we construct a majorant on the exceptional boxes of Section~\ref{sub:medium}.}

For a list of prime exponents take smooth individual cutoffs
in $[0,1]$ equal to one on $[d+.00002,h+.00010]$ and
zero outside $(d,A_*)$. On pair sums use a smooth small
cutoff equal to one up to $h+.00010$ and zero from $A_*$
onward. Use a smooth large cutoff equal to one from
$E_*+.00003$ onward and zero up to $E_*$. Both have
values in $[0,1]$ and their supports are disjoint.

Define $C_k$ by multiplying the individual cutoffs by the
following functions.
\begin{itemize}
\item At $k=4$, take the product over pairs of the sum
of the two pair cutoffs.
\item At $k=5$, choose a distinguished prime and take
large cutoffs on pairs containing it, small cutoffs on the
other pairs. Sum over all choices. At most one term is nonzero.
\item At $k=6$, take the small cutoff on every pair.
\end{itemize}

On squarefree $m$ with exactly $k\in\{4,5,6\}$ prime factors
above $N^d$ and cofactor $w<N^{.00005}$, remove the fraction
$C_k\psi(\log_N w)$ of the following assignments in the
identity. Here $\psi$ is the smooth function of~\cite[Section~15]{Liu},
one up to $.00004$ and zero from $.00005$ on. Partition the
$k$ primes into unordered blocks and inject the blocks into
distinct ordinary variables. Every factor of $w$ remains free
to occupy any variable, including a M\"obius variable. The allowed
partitions are
\begin{itemize}
\item four singleton blocks at $k=4$,
\item all singletons or one pair of nondistinguished primes
and three singletons at $k=5$, using the corresponding term
of $C_5$ for each distinguished prime,
\item all singletons, one pair and four singletons, or two
disjoint pairs and two singletons at $k=6$.
\end{itemize}
For a given assignment the occupied variables determine the
partition. When $k=5$ and a pair occurs, sum only over
distinguished indices outside that pair. On nonzero removals
each occupied variable has exponent from $d$ to $A_*+.00005$,
and all others are small. This proves the assertion about
exceptional boxes.

\begin{lemma}[The excess on squarefree integers]\label{lem:majorant}
With the cutoffs and the removal just described, the remaining
majorant on squarefree integers, after division by $\log m$, is
\[
\begin{aligned}
 {\cal M}(m)&=\mathbf1_{m\ {\rm prime}}+{\cal E}(m),
     \qquad(c_4,c_5,c_6)=(6,12,30),\\
 {\cal E}(m)&=\sum_{k=4}^6 c_k
   \sum_{\substack{m=p_1\cdots p_k\\p_1<\cdots<p_k}}
     C_k(\log_N p_1,\ldots,\log_N p_k).
\end{aligned}
\]
\end{lemma}

\begin{proof}
Fix a partition into $v$ blocks. For the term with $j$
ordinary variables the $(j)_v$ injections yield the total
\[
 (j)_v\left(\frac{\log(m/w)}{j}\mathbf1_{w=1}
                  +\Lambda(w)\right)
\]
before the common removal and identity coefficients.
Indeed $w<Z$, so summing its distributions uses
$\mu^{*j}*1^{*j}$ and its logarithmically weighted variant
as in~\cite[Section~15]{Liu}. Each block occurs in the logarithmic variable
in a fraction $1/j$ of injections. Summing with coefficients
$(-1)^{j-1}\binom9j$ gives
$(-1)^{v-1}(v-1)!\log m\,\mathbf1_{w=1}$ by the ninth
difference of $(j)_v/j$ and $(j)_v$. Thus the three
coefficients removed on pure prime products are
\[
   -6,\qquad 24-6\cdot6=-12,\qquad
   -120+15\cdot24-45\cdot6=-30.
\]
The counts $15,45$ are $\binom62$ and
$\binom62\binom42/2$.

We keep the same roughness projector and squarefree
convention as in~\cite[Section~15]{Liu}. All added products are rough
by their individual cutoffs. The repeated-factor error is
negligible by the shifted divisor moments used there.
\end{proof}

\subsection{Distribution of the remaining terms}\label{sub:remaining}
\sectionopening{In this subsection, we prove the distribution estimate for the terms retained in Section~\ref{sub:major}.}

Outside the exceptional boxes test for a variable, pair or triple
in a medium range. For products use the auxiliary estimate
and divisor truncation of~\cite[Section~15]{Liu}. If there is no such
medium, the small exponents total at most $\omega+o(1)$
and the other variables are ordinary, since $a_1>1/9$.
Call the factors with exponents in $(a_1,a_2)$ short and those
above $a_3$ long. If all are short, two or fewer cannot account
for the total exponent. Four to six give one of the exceptional
boxes, and seven or more give
an intermediate product since the three least have sum between $3d$
and $3/7+o(1)$. The case of three smooth short factors is treated
below.

Two long variables preclude a short factor since $2a_3+d>1$. They give
two-variable Poisson estimate of~\cite[Section~6]{Liu}, since
$3T/2+\omega<1$. The Kloosterman sum in this estimate is
bounded by the Weil bound~\cite[Corollary~11.12]{IK}.
With one long variable and four or more short factors the sum of the exponents of any
three short factors is between $3d$ and $1-a_3-d+o(1)<a_3$.

With three short factors every pair of short factors must therefore be
below $a_2$, using the same upper bound for a pair.
The fourth-moment bound of~\cite[Section~7]{Liu} with the grouping
of~\cite[Section~15]{Liu} suffices since
\[
  \max\{1/4+T+9a_2/16,\ 1/4+3T/4+a_2\}+\omega<1 .
\]
With at most one short factor elementary progression summation
works since $1-a_2-\omega>T$.

\proofstep{Three smooth variables}
This covers three short factors with no long variable, as well as
two short factors with one long variable. As in~\cite[Section~15]{Liu} fix the
small factors and expand the three roughness projectors.
Their inserted divisors and the small factors have product
$d_*$. Nonunit multipliers kill both terms. The three
smooth lengths after division have product
$X\ge N^{1-\omega-o(1)}$. Group the large mark as $q$
and all other modulus factors as $r$, with dyadic sizes
$Q,R$. For $QR>N^{.501}$ use Maynard~\cite[Proposition~5.4]{May}
in the form stated in \cite[Section~15]{Liu}, with fourth coefficient
supported at $2$ and the same doubled residue. The two
tests hold strictly since
\[
 \min(2-2\omega-3T-h,\ 2-2\omega-4T+l)>.00008.
\]
The derivative bounds and Fourier separation are unchanged.

For $QR\le N^{.501}$ we give a lifting argument so that
only the above-square-root range of the proposition is
needed. Put $Y=N^{.506}/(QR)\ge N^{.005}$. For each $q,r$
average over primes $P\in[Y,2Y]$ coprime to $qr$,
discarding at most a bounded number of primes.
For each product of the three smooth variables coprime
to $P$, the original discrepancy is the sum of the
discrepancies for the $P-1$ unit lifts of the residue
modulo $qrP$. This holds for the means as well since
$\varphi(qrP)=(P-1)\varphi(qr)$. The missed products
divisible by $P$ occur at most $O(1)$ times per product
before averaging. Their averaged absolute contribution is at most
$O((\log N)/Y)$ times the sum of absolute weights against
the original progression indicator plus its coprime mean.

For fixed $d_*$ the latter sum over $q,r$ is
$O(XN^{o(1)})$ by the ternary divisor bound and counting
integers in the progression, since $qr\ll X$.
For the lifted terms bound the sum over lifts by $2Y$
times the supremum over unit residues. The averaging
denominator absorbs $Y$ up to a logarithm.
Each $rP$ permits only $O(1)$ choices of $P$, so apply
the same proposition to $q,rP$ on a bounded number of
dyads. Their total exponent $.506+o(1)$ is below $T$.

The dummy coefficient at $2$ still uses a unit residue
since $P$ is odd. In both ranges the factors entering
$d_*$ contribute only harmonic sums exactly as in~\cite[Section~15]{Liu}.

\proofstep{Exceptional boxes}
In every non-small variable split off its zero, one or two primes
above $N^d$ from its residual product. Three cannot occur
since $3d>A_*+.00006$. Use both orders with factor $1/2$
for two primes. Once this distribution is fixed, the
removal factor is a smooth function of the prime and
residual logarithms, including the small variables. Separate
it as in the refinement of the exceptional variables in
\cite[Section~15]{Liu}. If an original small variable or a residual product
has exponent at least $a_0$, use exactly the medium
construction there. For a residual product this means
stopping its prime factors in decreasing order when the
partial product reaches $N^{a_0}$, giving an intermediate product of
exponent at most $d+a_0<a_1$, with the same separation at
the stopping prime. A non-small variable containing no prime
above $N^d$ is automatically covered.

Otherwise the residuals and small variables together have
exponent at most $\omega+o(1)$, so $\psi=1$.
All large prime exponents are at most $A_*+.00006+o(1)<a_3$.
Test the primes and their pairs and triples for an intermediate product.
The same Siegel--Walfisz test applies by fixing all but
one prime. In the absence of such a product all exponents
lie in $(a_1,a_2)$, and there are four to six by the
least-three test. Four force singleton blocks and $C_4=1$.

For five or six let $t$ be the least exponent. The least
pair sums to at most $.4+o(1)<a_3$, hence below $a_2$,
so $t<a_2/2$. Call $t$ and every exponent below $a_2-t$
small. Every small pair is below $a_2$ since
$2(a_2-d)<a_3$. All other exponents exceed $a_3-t$.
Two such exponents together with three remaining ones
would sum to more than $2a_3+t>1$. With five exponents
they cannot all be small since averaging the ten pairs
would give total less than $5a_2/2$. With six exponents
one such variable is impossible since the least three would
sum to at most $3(1-a_3+a_2/2)/5+o(1)<a_3$ and at least
$3d>a_2$. Thus at five there is exactly one distinguished
prime and all its pairs are large. At six all pairs are
small. In both cases $C_k=1$ and the variable partition is
among those deleted, since no large pair fits in an exceptional
variable and there are at least four occupied variables.

The remaining coefficient vanishes. The gaps to the
cutoff transitions give these assertions throughout the
localized boxes. This completes the distribution argument.

\subsection{Bounding the excess}\label{sub:excess}
\sectionopening{In this subsection, we bound the contributions of the three sums in Lemma~\ref{lem:majorant}.}

By the prime number theorem as in~\cite[Section~15]{Liu} the limiting
relative excess density $\kappa$ is the sum over $k=4,5,6$ of
\[
 c_k\int_{\substack{t_1<\cdots<t_k\\\sum t_i=1}}
 C_k({\bf t})\frac{dt_1\cdots dt_{k-1}}{t_1\cdots t_k}.
\]
Indeed all exponents exceed $.11$ on the support and the
cutoffs are smooth. Put $R=1-2E_*$ and $U=(3A_*-1)_+$.
Sum the following four bounds to obtain $\bar\kappa$.

For four primes with all pair sums above $E_*$ use the
cube bound of~\cite[Section~15]{Liu} without a corner deduction,
\[
  32R^3\left(1+\frac{2R^2+R^4/15}{p_0}\right),
  \qquad
  p_0=256\min_{v=(3E_*-1)/2,\ 1-3E_*/2}
                 v((1-v)/3)^3 .
\]
For four ordered exponents $x\le y\le z\le w$ with
$x+y<A_*$ we have $x+z>E_*$. Otherwise $x+z<A_*$
implies $y+w>1-A_*$ and $y>1-2A_*$, contradicting
$x+y<A_*$ since $x>d>3A_*-1$. Set $v=x+y,\ g=y-x$.
Then $1-2A_*<v<A_*$ and $0\le g<R$.
From $x+z>E_*$, $w<A_*$ and $z\le w$, the width in $z$
is at most $\min(R-g,v+2A_*-1)/2$.

The Jacobian for $(x,y)$ is $1/2$. Integration gives
the volume bound
\[
  \frac14\left(\frac{R^2U}2-\frac{R^3-(R-U)_+^3}6\right).
\]
Multiply by $6$ and divide by the product bound
$xyzw\ge ((1-2A_*)^2-R^2)A_*(1-2A_*)/4$,
using $z+w\ge1-A_*$ and $w\le A_*$.

At five the distinguished exponent $y$ is largest since
$y+x_1>E_*$ and $x_4+x_1<A_*$ for the ordered others.
Put $g_i=x_{i+1}-x_i$ for $1\le i\le3$. Then
\[
 y\ge1-2A_*,\qquad
 g_1+2g_2+g_3=(x_3+x_4)-(x_1+x_2)<2A_*-1+y .
\]
The Jacobian for $y$ and the gaps is $1/4$.
Integration gives volume at most $U^4/(4\cdot2\cdot24)$.
Multiply by $12$ and divide by the product bound
\[
 x_1x_2x_3x_4 y\ge
 d(1-2A_*-d)\frac{1-2A_*}2\frac{A_*}2(1-2A_*).
\]
Indeed $x_1+x_2\ge1-2A_*$, $x_3+x_4\ge(1-A_*)/2$
and $x_3\ge(1-2A_*)/2$. For each pair use the smallest
allowed first coordinate at fixed sum.

At six the successive gaps satisfy
$g_1+2g_2+3g_3+4g_4+2g_5<3A_*-1$ by $x_5+x_6<A_*$.
Their Jacobian is $1/6$, giving the contribution at most
$30U^5/(6\cdot120\cdot48\,d^6)$.

\subsection{Bounds for singletons and pairs}\label{sub:signed}
\sectionopening{In this subsection, we apply the volume estimates of Section~\ref{sub:excess} to one and two marked factors.}

Write $D_0=.499999$. For the singleton use an upper
continuation at $T$ and recover the excess by a lower
continuation at $D_0$, taking zero when $D_0-s\le2\alpha$.
For the pair use the opposite signs, on rectangles with
\[
 s+2u<T,\qquad T-s-u>2\alpha,\qquad D_0-s-u>\alpha.
\]
Use zero on discarded rectangles. In the principal term
only the large mark occupies its designated group, with the
other mark first in the complement. The displayed squares
and then the even cubes give the required factorization. In the
three smooth variable argument the second mark is part of $r$.

At $D_0$ use only the small-modulus estimate of~\cite[Section~15]{Liu},
separating one prime from the others in each excess term.
Their fixed positive exponents and bounded multiplicities
suffice for that character argument. No placement of both
marks in a prescribed group is needed there.

In detail let $S_*$ be the sifted indicator of the quotient
and let $L_D,U_D$ denote lower and upper polynomials at
total level $D$. The singleton and pair use respectively
\[
  \mathbf1_{m\ {\rm prime}}S_*\le {\cal M} U_T-{\cal E} L_{D_0},
  \qquad
  \mathbf1_{m\ {\rm prime}}S_*\ge {\cal M} L_T-{\cal E} U_{D_0}.
\]
These follow from $\mathcal M=\mathbf1_{m\ {\rm prime}}+\mathcal E$
and nonnegativity. Apply the same mean and density arguments
as in~\cite[Section~15]{Liu}. With $V_\pm$ as there, the absolute
singleton contribution and the pair contribution are bounded respectively above and below by
\[
\begin{aligned}
 &(1+\bar\kappa)V_+(T-s,\alpha)
          -\bar\kappa V_-(D_0-s,\alpha),\\
 &\left[(1+\bar\kappa)V_-(T-s-u,\alpha)
          -\bar\kappa V_+(D_0-s-u,\alpha)\right]_+ .
\end{aligned}
\]
Taking the positive part in the second line uses the larger
of two lower estimates on a rectangle. The directions of the
$\bar\kappa$ substitutions follow from $F\ge1\ge f$.

Integrate the first line against $ds/s$ on each strip with
$s$ replaced by $h$ inside $V_\pm$. The upper function
decreases and the lower increases in the residual level.
For $r=T-h$ use
\[
   V_+(r,\alpha)=\frac4r
     \left(1+\int_0^{(r/\alpha-3)_+}
                  \frac{\log(1+y)}{2+y}\,dy\right).
\]
The delay equations give this up to $r/\alpha=5$.
The upper integration endpoint is $\le1.05$.
Use sixteen equal midpoint rectangles for an upper bound
since the integrand $g$ satisfies
\[
 (2+y)^3 g''(y)=
 -((2+y)/(1+y))^2-2(2+y)/(1+y)+2\log(1+y)<0 .
\]
Round each midpoint value up at scale $10^{20}$.

Use $V_-(r,\alpha)=4\log(r/\alpha-1)/r$
for $2\alpha<r\le4\alpha$ and zero below.
Use the first twelve terms of the logarithm series in
$z=(x-1)/(x+1)$ for $x\ge1$, adding $2z^{25}/(25(1-z^2))$
for upper bounds. Round each strip contribution up at scale $10^{15}$.

For pairs integrate against $(ds/s)(du/u)$ with the same
strip mesh also on $u$, inserting $100/1149$. Test and
evaluate at both right endpoints, and round $D_0$ down on
the grid of denominator $60000\cdot1149$.
On retained cells the lower argument is below $4\alpha$
and the upper argument below $3\alpha$, so the latter
uses just $4/r$. Round each lower logarithm down at scale
$10^{18}$, including $z$, its successive odd powers and
the divided terms. Round $V_-$ down and $V_+$ and
$\bar\kappa$ up at this scale. Subtract the product of
the rounded excess and the rounded difference by
discarding its fractional unit and adding one extra unit.

Use zero if this leaves a negative value. After multiplying
by the lower logarithmic cell masses and summing, round
each term down at scale $10^{15}$.

The resulting positive singleton contributions in increasing order
of $\alpha$ in units of $10^{-15}$ are
\[
\begin{gathered}
 1758633688233770,\quad1718644350731553,\quad1708442283491233,\\
 1713589165176374,\quad1727468998044850 .
\end{gathered}
\]
Their signs in the signed sum are negative. The positive
pair contributions in the same units are
\[
\begin{array}{c|rrrr}
 \alpha\backslash j&0&1&2&3\\\hline
 .055&132342297479661&59950225995473&11699676058681&18449450538\\
 .060&43030056794643&25599123077250&1460732568310&0\\
 .064&11835911726242&9285526941871&13145820965&0\\
 .070&0&456931533280&0&0
\end{array}
\]
The fifth support receives no pair contribution.

\subsection{Higher levels and subdivision of the new band}\label{sub:bands}
\sectionopening{In this subsection, we subdivide the interval of Section~\ref{sub:medium} to increase the admissible levels.}

For the refined calculation split $[.333,.36)$ into six
bands of width $.0045$ and add $[.36,.365)$ as a seventh.
All use the same strip width $.00005$. Only negative
singletons and positive pairs with one mark in the first
four old bands are used on these seven bands.
The comparison for $b\ge .66$ still holds.
On the seventh take
\[
 T=\min(.8885-h,1-4h/3-.0002),\qquad
 d=\max(.1113,h/3+.00008).
\]
The preceding argument and its tests hold directly.

On the first six take
\[
 T=\min(.8885-h,\max(1-4h/3-.0002,.5293)),\qquad d=.1113 .
\]
All parameters depending on $T$ and $d$ are recomputed.
For these six bands replace the conditions
$3d>A_*+.00006$ and $2(a_2-d)<a_3$ and the one-long
three-factor exponent inequality by the arguments below.
In each band the tests are evaluated at the right endpoints
of the strips of width $.00005$.

\proofstep{Refining the variable classification}
Now $4d>A_*+.00006$. Split each non-small exceptional variable
into as many as three primes above $N^d$ with a residual.
For three use all orders and divide by $3!$.
No assignment with a triple in an occupied variable is
deleted. The residual stopping argument is unchanged.

The following test applies both to the ordinary short factors
with no long variable and to the list of primes above $N^d$
after splitting if no medium has yet been found.
Write $x_1\le\cdots\le x_k$ for the exponents, all in
$(a_1,a_2)$, with total between $1-\omega+o(1)$ and
$1+o(1)$. Call a pair or triple small if its sum is
below $a_2$, large if above $a_3$. Assume there is no
medium pair or triple. There are at most eight exponents
since $9d>1$. At four the original argument applies.

At five or more, two disjoint large pairs are impossible
since $2a_3+d>1$.

At five, if $x_5+x_2$ were small then the total would be
at most $3(a_2-x_2)+2x_2<1-\omega$. Thus $x_5$ makes
large pairs with $x_2,x_3,x_4$, forcing all pairs among
the first four to be small by disjointness. Therefore
$x_5\ge1-\omega-2a_2+o(1)$ and $x_5+x_1>a_2$,
so this last pair is large too. A small triple would
leave two exponents each at least
$1-\omega-2a_2+o(1)$, giving disjoint large pairs
with two members of that triple. This proves the required
classification, excluding triple blocks.

For $k=6,7,8$ suppose the least triple is small and set
$g=a_3-a_2>d$. Take the initial run of exponents up to
the first gap of size at least $g$, or the whole list if
there is no such gap. The first three belong to the run
since $x_3-x_1<a_2-3d<g$. Every triple in it is small.
Indeed its indices can be reached from the first three by
unit increments, changing the sum by less than $g$ each
time. Thus the run has average below $a_2/3$. Since
$8a_2/3<1-\omega$, there is at least one exponent outside,
each such exponent exceeding $d+g$.

At eight this contradicts $8d+g>1$. At seven,
$7d+2g>1$ leaves just one outside. The first six sum
to at most $2a_2$, so
\[
 a_2<1-\omega-2a_2+d+o(1)<x_7+x_1
   \le a_2+(1-a_2)/6+o(1)<a_3 ,
\]
which is impossible. At six, $6d+3g>1$ leaves at most
two outside. Just one would give total at most $8a_2/3$.
With two outside, if $x_6+x_1$ were small the total would
be at most $4a_2/3+2(a_2-d)<1-\omega$. Hence
$x_6+x_1>a_3$. Adding $x_5>d+g$ and the other three
exponents would give total above
$a_3+4d+g=2a_3+4d-a_2>1$.

This rules out a small least triple. For seven or eight
the least triple would necessarily be small since
$3/7<a_3$, so both cases are excluded. At six every
triple is large. A large pair would force the least triple
of the remaining four to have sum at most
$3(1-a_3)/4+o(1)<a_3$. Thus all pairs are small.
This excludes triple blocks and proves the same cancellation
at six. As before all comparisons have a fixed margin in
absorb the dyadic errors.

\proofstep{One long variable}
There are at most four short factors since $5d+a_3>1$.
With four, each triple sums to at most
$1-a_3-d+o(1)<a_3$, hence below $a_2$. Group the
short factors into two pairs. Their exponents are below
$a_2-d<T/2$, and by averaging the triples their total
is at most $4a_2/3$. The fourth-moment exponent of base
\cite[Section~7]{Liu} with the smaller pair first is at most
$1/4+T+a_2/2+\omega+o(1)<1$.

With three short factors $x\le y\le z$ each pair is below
$a_2$. Group $x,y$ together. Write $a\le b$ for the
ordered exponents of the resulting two short factors.
Then up to $o(1)$
\[
 a+b\le\min(3a_2/2,1-a_3),\qquad
 b\le\min(a_2,\max(2(1-a_3)/3,a_2-d)).
\]
Indeed $x+y\le2(x+y+z)/3$ and $z<a_2-d$.
For $2b\le T$ use the original bound
$1/4+T+9a_2/16+\omega+o(1)<1$. For $2b>T$ the exponent
up to $\omega+o(1)$ is at most
\[
 \begin{aligned}
 &1/4+3T/4+(a+b)/2+b/4\\
 &\qquad\le 1/4+3T/4+
 \min(a_2,\max(2(1-a_3)/3,(1-a_3)/2+(a_2-d)/4)),
 \end{aligned}
\]
which is strictly below $1-\omega$. The other long-variable
cases are unchanged.

\subsection{Recovering more of the four-prime excess}\label{sub:four}
\sectionopening{In this subsection, we partition the four-prime term of Lemma~\ref{lem:majorant} according to the size of a pair.}

The following refinement uses a second argument for four-prime
terms with a small pair. On their support $x+y<A_*$
and $E_*<x+z\le1/2$ in increasing order $x\le y\le z\le w$.
The latter pair can serve as an intermediate product even though the least
pair cannot. There is no need to impose a sharp ordering in
the discrepancy argument.

Put $J=\lfloor(T-.5)/.002\rfloor$ and for $1\le i\le J$ let
$\lambda_i=.5-.002i$, $D_i=1-\lambda_i-.00002$.
Choose a fixed smooth cutoff $\theta$ equal to zero up to
zero and one from $.00001$ on, increasing with values in
$[0,1]$. Let $\xi$ equal one up to $A_*$ and zero from
$E_*$ on, smooth with values in $[0,1]$. On the four-prime
excess put $\rho_0=0,\rho_{J+1}=1$ and set
\[
 \rho_i=\prod_{v}\bigl[\xi(v)+(1-\xi(v))\theta(v-\lambda_i)\bigr]
 \qquad(1\le i\le J)
\]
over the six pair sums $v$. These are increasing in $i$.

Use the excess continuation at $D_i$ on the piece with
multiplier $\rho_{i+1}-\rho_i$, keeping $D_0$ for the
five- and six-prime excesses. For $i\ge1$ telescope the
product as in~\cite[Section~15]{Liu}. A term involving a difference at
the pair of exponent $n$ satisfies
\[
  E_*<n\le\lambda_i+.00001,\qquad
  n+D_i\le .99999 .
\]
Indeed sums below $A_*$ make every individual factor one,
and those between $A_*$ and $E_*$ have zero excess.

These inequalities also hold at the final difference using
one in place of every individual factor of $\rho_{J+1}$.

The total marked mass in the pair case obeys
$s+u<(T+h)/2<E_*$, the last inequality by the preceding inequality.
Thus the prescribed mark or both prescribed marks fit in
the first group with upper bound $n-\eta$ for small $\eta$.
Use $D_i-n+\eta$ for the second group and zero for the
third. The last three medium tests up to $O(\eta)$ are
$n+D_i,\ 5D_i-3n,\ 4D_i-2n$ and have a strict margin since
$E_*>.444$ and $T<.556$. For a singleton a nonzero lower
continuation requires $D_i-s>2\alpha$ and its first square
holds. For two marks the upper residual exceeds $\alpha$,
so its odd cubes suffice for the factorization. These are the
same two continuations as in the excess recovery of base
\cite[Section~15]{Liu}. Only the four-prime terms use a new medium. The
pair of primes is treated after smooth separation as there.

Let $B(H)$ be the four-prime upper bound above with $E_*$
replaced by $H$ in both the cube and the small-pair case.
On the support of $C_4\rho_i$ every large pair exceeds
$\lambda_i$. Thus the cumulative four-prime density up to
$\rho_i$ is at most $B(\lambda_i)$.
For $i=J+1$ use $B(E_*)$. Write $K_0=0$ and $K_i$ for
these upper bounds rounded up at scale $10^{18}$, and let
$b_i=K_{i+1}-K_i$ for $0\le i\le J$, adding the separately
rounded upper bound for ranks five and six to $b_0$.

These $b_i$ are nonnegative by the numerical check.
For a singleton put $V=V_+(T-s,\alpha)$ and
$V_i=V_-(D_i-s,\alpha)$, and for a pair put
$V=V_-(T-s-u,\alpha)$ and $V_i=V_+(D_i-s-u,\alpha)$.
The absolute differences $|V-V_i|$ decrease in $i$, so
partial summation bounds the singleton contribution from above
and the pair contribution from below respectively by
\[
 V+\sum_{i=0}^J b_i(V-V_i),\qquad
 \left[V-\sum_{i=0}^J b_i(V_i-V)\right]_+.
\]
Here $K_i,b_i$ denote real densities after division by
the rounding scale. The differences of upper bounds are
used only after partial summation.

\proofstep{Sliced density bounds}
For the four-prime small-pair contribution to $B(H)$
put $R_H=1-2H$, $U=(3A_*-1)_+$ and
\[
 {\cal V}(x)=\frac14\left(
 R_H^2x/2-\bigl(R_H^3-(R_H-x)_+^3\bigr)/6\right).
\]
Divide $[0,U]$ into four equal pieces $[x,y]$.
In each set $v=1-2A_*+x,\ w=1-2A_*+y$. The sum of
the first two coordinates ranges from $v$ to $w$.
Use volume at most $\mathcal V(y)-\mathcal V(x)$
by the same width integration, and product at least
$(v^2-R_H^2)A_*(1-w-A_*)/4$.

For five primes divide $[0,U]$ into eight equal pieces
$[x,y]$, with the same definitions of $v,w$.
Here the distinguished exponent $t$ runs from $v$ to $w$.
In the gap coordinates above, $t+x_1>E_*$ implies
$3g_1+2g_2+g_3<1+3t-4E_*$. Thus $g_1+2g_2+g_3$ is
bounded by both $2A_*-1+t$ and $1+3t-4E_*$.
The volume is at most
\[
 \frac1{48}\min\left\{\frac{y^4-x^4}4,\,
  \frac{(1+3w-4E_*)_+^4-(1+3v-4E_*)_+^4}{12}\right\}.
\]
Put $H_0=1-w-A_*$, $M_0=\min(H_0/2,\max(d,E_*-w))$.

Then $x_1+x_2\ge H_0,\ x_1\ge M_0$ and
$x_3+x_4\ge(1-w)/2,\ x_3\ge H_0/2$.
Use product at least $v M_0(H_0-M_0)H_0 A_*/4$.
The multipliers $6,12$ for the two sums are unchanged.

\proofstep{Rounding the integrals}
Use denominator $300000\cdot1149$ and round the
$D_i$ down. All residual arguments use right endpoints.
For the singleton round $V$ up at scale $10^{18}$
after the midpoint estimate above, and $V_i$ down at
that scale using the same lower logarithm as for pairs,
decreasing the residual if necessary to $4\alpha$.
Use the upper logarithmic strip mass, rounding the final
contribution up for each strip at scale $10^{15}$. For the pair
round $V$ down and each $V_i$ up at scale $10^{18}$,
decreasing its residual if necessary to $3\alpha$.

For the subtraction sum all products at full precision
before discarding the fractional unit and adding one
extra unit at scale $10^{18}$. Apply the same lower
logarithmic cell masses as before and round each total
pair contribution down at scale $10^{15}$ for each support
and each new band separately.

\section{The contribution of one long variable}\label{sec:hb9long}

\sectionopening{In this section, we modify the removal in Section~\ref{sec:joint-order-nine} when three short variables occur with one long variable.}

We give an alternative calculation with $T=.8885-h$ on all
six bands through $.36$, keeping $d=.1113$. The other
parameters change accordingly. All tests for these six bands continue to hold except for the last
three-factor test when $2b>T$. The seventh band retains
its previous parameters. This section uses an additional
removal in the order-nine identity. It must be performed
on the logarithms of the \emph{ordinary variables}, including
all factors of the small cofactor assigned there. To
compensate for the resulting error we first separate two
small parameters.

\subsection{The order of approximation}\label{sub:limits}
\sectionopening{In this subsection, we specify the order of limits required for the summation in Section~\ref{sub:cofactor}.}

Use the notation of~\cite[Section~6]{Liu} for the sieve construction,
writing $h_0$ for its small-prime cutoff exponent and
$\sigma$ for the upper bound on the support exponent. Fix the sieve to
any prescribed accuracy, with $h_0$ small relative to
$\sigma$. The meshes and $\sigma$ can be chosen
independently of the auxiliary threshold $a_0$ in the
order-nine calculation, now allowed to be arbitrarily small
below $.000001$. Indeed the only support inequality whose
margin must shrink is $q<n$ in the first factorization
$a_0\le n\le m_*$. In all placements starting at $m_*$
or above we may choose the loss $\eta$ independently of
$a_0$ since $m_*\ge .002$. The auxiliary medium estimates
allow their own fixed savings and constants depending on
$a_0$.

For the first factorization, recall that the small-prime polynomials
are constructed from blocks with
exponents in $[h_0 2^{-j-1},h_0 2^{-j})$ and ranks at most
$r_j+1=2(m_0+j)+1$. Choose a fixed $J_*$ so large that
\[
 \sum_{j\ge J_*}(r_j+1)h_0 2^{-j}<a_0/100 .
\]
Attach the blocks with $j<J_*$ to the third group.
Their total exponent is at most $\sigma$, within the original bound.

These primes exceed $N^{h_0 2^{-J_*}}$ and are rough for
the dispersion estimate. Attach just the remaining blocks to
the first group. Take the realized medium exponent at least
$a_0/3$ and the remaining first-group errors below $a_0/10$.
No mesh term independent of $a_0$ is put into this group.
This factorization is valid for the
upper product, and for the lower polynomial by separating
whether its single correction occurs before $J_*$ or after it.

Explicitly, for the two disjoint block families $A,B$, write
$U_A$ for the product of upper polynomials and $E_A$ for the
sum with one correction in $A$, and similarly for $B$. Then
\[
 U=U_AU_B,\qquad L=U_AU_B-E_AU_B-U_AE_B .
\]
This is the exception to placing all actual small primes
in group one. Every coefficient in the resulting two factors is bounded,
by the same disjoint block argument as in~\cite[Section~6]{Liu}.

The primes in the moved blocks are below the
rough sieve exponents, so their allocation has no additional
multiplicity. The second group stays squarefree and rough.
The first group now satisfies $q<n$ with room and all
other margins absorb $\sigma$ independently of $a_0$.
The reallocation leaves the polynomial unchanged.

Fix $\varepsilon<.00001$ after the sieve construction,
and then choose $0<a_0<\varepsilon/100$.
The analytic estimates are taken with these parameters fixed
as $N\longrightarrow\infty$. The error below will be
$O_{h_0}(\varepsilon)$ in the normalized coefficient, where
the constant may depend also on the fixed sieve choices
but is independent of $a_0,\varepsilon$.

\subsection{The additional removal}\label{sub:removal}
\sectionopening{In this subsection, we modify the majorant of Section~\ref{sub:major} for three short variables and one long variable.}

Put $Z_*=9(1-T)/8-.0002$. Let $\Psi(x,y,z)$ be the
product of the three small pair cutoffs used above and a
smooth cutoff on $x+y+z$ vanishing up to $Z_*$ and equal
to one from $Z_*+.00005$. Its support lies within
\[
 Z_*-A_*<x,y,z<2A_*-Z_*,
 \qquad .14<Z_*-A_*,\qquad 2A_*-Z_*<.22 .
\]
In particular it is smooth with compact support, uniformly
over the finitely many strips. Here the letters $x,y,z$
denote exponents, with $z$ local to this argument.

Define a smooth weight on each assignment of the
order-nine identity by choosing three ordinary variables with
these exponents and one further ordinary variable. Multiply
$\Psi$ by a smooth cutoff on the logarithm to base $N$
of the product of all variables except these four, one up to
$.00004$ and zero from $.00005$. Call the result $\Phi$.
On its support the fourth variable has exponent in $(.43,.51)$
since its lower bound is
$1-3A_*/2-.00005+o(1)>.43$ (including the other variables)
and its upper bound is $1-Z_*+o(1)<.51$.

There is at most one such choice of the three short variables
as an unordered set and the fourth variable as distinguished. The latter is the complement
of the three chosen singleton blocks among the occupied variables.
These boxes are disjoint from the original exceptional boxes.

For each assignment with $\Phi\ne0$, require one prime above
$N^d$ in each short variable and $j$ such primes in the long
variable, $1\le j\le4$. Write $w$ for the remaining cofactor
of $m$ after these $3+j$ primes are removed. Subtract
from that assignment the fraction
\[
             \Phi\,\psi_*(\log_N w/\varepsilon),
\]
where $\psi_*$ is smooth in $[0,1]$ in value, one up to
$1/2$ and zero from one onward. No other assignments are
subtracted in this step.

\proofstep{Distribution of the remainder}
Away from the old exceptional boxes first take the full
smooth part $1-\Phi$ of each assignment, omitting the
second test on the primes. All previous arguments apply
unchanged except for one long variable with three short factors
$x\le y\le z$ and $2b>T$. Each pair of short factors is then
below $a_2$, and $z<a_2-d<T/2$. Grouping the least two gives
$b=x+y\le2(x+y+z)/3$. If no medium is available the other
variables have total exponent at most $18a_0+o(1)$.

Consequently $1-\Phi$ vanishes unless
$x+y+z\le Z_*+.00005+o(1)$. The exponent in \cite[Section~7]{Liu}
is then at most
\[
  1/4+3T/4+2(Z_*+.00005)/3+18a_0+o(1)<1 .
\]

Now restore the fraction of $\Phi$ not subtracted.
Split off the primes above $N^d$ in the four variables, as in
the exceptional-box argument. The three short variables contain
at most one each and the long variable at most four since
$2d>.22$ and $5d>.51$. Divide by $j!$ on using all
orders for $j$ primes in one variable. A residual or original
small variable reaching exponent $a_0$ provides an intermediate product as
before. Otherwise all four occupied variables contain large
primes and $w$ has exponent at most $18a_0+o(1)$.

Then $\psi_*=1$ and nothing remains. In this argument
the cutoff on the other variables in $\Phi$ is supported
below $.00005<a_1$, so any one of them reaching $a_0$
does give an intermediate product. Both smooth factors separate at
a logarithmic loss for each fixed choice of parameters.

\subsection{Summation over the small cofactor}\label{sub:cofactor}
\sectionopening{In this subsection, we estimate the error from the cofactor in Section~\ref{sub:removal} before taking the limits of Section~\ref{sub:limits}.}

\begin{lemma}[The small cofactor]\label{lem:cofactor}
For the removal of Section~\ref{sub:removal}, the normalized
convolution on squarefree integers is
\[
 \mathbf1_{m\ {\rm prime}}+\mathcal E(m)+\mathcal E_*(m)+\mathcal R(m),
 \qquad \mathcal E_*\ge0 .
\]
For fixed $h_0$ the contribution of $\mathcal R$ to the sieve
inequalities and to their main terms, divided by $\delta H_N$,
is $O_{h_0}(\varepsilon)+o(1)$ as $N\to\infty$.
\end{lemma}
\begin{proof}
Fix a partition of $3+j$ distinct primes above $N^d$
into three singleton blocks and a remaining block of size
$j$. On a nonzero subtraction the cofactor satisfies
$w\le N^\varepsilon$, so its prime factors may occupy any
variables in the identity, including the M\"obius variables.
Also the cutoff on variables outside the chosen four in
$\Phi$ is one. If $w=1$, summing over injections as before
gives the removed coefficient $-6$ times $\Psi$ evaluated
on the singleton prime exponents, after division by $\log m$.

At $j=1$ regard the fourth singleton as distinguished only
where the other three activate $\Psi$, which determines it
uniquely. This gives the asserted decomposition.

The new nonnegative term $\mathcal E_*$ consists of
$6\Psi$ for each such partition on pure prime products.
The signed term $\mathcal R$ comes from $w>1$.
The following absolute error estimate uses the angular
smoothness before the allocations of $w$ are summed.

Fix the term of the order-nine identity and the injection
of the four blocks. Use Fourier inversion of $\Psi$ on
$\mathbb R^3$ and put $\tau=1+\|\boldsymbol\xi\|_1$
for the corresponding frequency, taking the phase
$e^{i\langle\boldsymbol\xi,\mathbf x\rangle}$.
For each prime $p\mid w$, summing over its possible
assignments gives the factor
\[
       \sum_{a=1}^3\left(e^{i\xi_a\log_N p}-1\right).
\]
Indeed every ordinary variable has a matching M\"obius variable
with negative sign, and only the three short variables have
phases. Its magnitude is at most
$b_\tau(p)=\min(6,\tau\log_N p)$.

The logarithmic factor on the last ordinary variable yields
a bounded multiplier from its prescribed block, and for
each $p\mid w$ a term bounded by $2\log_N p$ in which
that prime's assignment is fixed. Thus up to an absolute
constant a bound per partition for the allocation sum is
\[
 B(w)=\int_{\mathbb R^3}|\widehat\Psi(\boldsymbol\xi)|
  \left(\prod_{p\mid w} b_\tau(p)
     +\sum_{p\mid w}(\log_N p)
              \prod_{\substack{q\mid w\\q\ne p}} b_\tau(q)
  \right)\,d\boldsymbol\xi .
\]
This calculation is on squarefree rough products, where
the cutoff on the M\"obius variables is automatic and the
factor $\psi_*$ is independent of the allocation.

The dyadic partitions sum to unity before this calculation.

Uniformly for large $N$ we have
\[
       \sum_{\substack{1<w\le N^\varepsilon\\
                       w\ {\rm squarefree}}}\frac{B(w)}w
                  \ll\varepsilon .
\]
Indeed $\sum_{p\le N^\varepsilon}(\log_N p)/p\ll\varepsilon$.
If $\tau\varepsilon\le1$ the Euler product
$\prod_{p\le N^\varepsilon}(1+b_\tau(p)/p)$ is
$1+O(\tau\varepsilon)$. Otherwise split at $N^{1/\tau}$.
By partial summation below the splitting point and
Mertens' estimate~\cite{Mertens} above it, we bound
the product by $O((1+\tau\varepsilon)^C)$ for a fixed $C$,
including when the splitting point is below two.

Use the product minus one for the first term in $B$,
and the whole product times $O(\varepsilon)$ for the
second. Both are $O(\varepsilon(1+\tau)^{C+1})$.
Rapid Fourier decay proves the assertion.

\proofstep{The contribution of the error term}
Let $U_s,L_s$ denote the two small-prime
polynomials of~\cite[Section~6]{Liu} for cutoff $N^{h_0}$. On the
integers $U_s\ge0$, $U_s\ge L_s$.
For the quotient after removing the marks these have
the same values as on $N-m$ because each mark is larger
than $N^{h_0}$. The absolute value of the full actual
polynomial, summed over admissible choices of the marks,
is at most a fixed multiple of $2U_s-L_s$ on $N-m$.

In fact this dominates $|U_s|,|L_s|$, and there are only
boundedly many divisors formed out of prime factors above
$N^{h_0}$ for the fixed $h_0$. The assertion holds
before averaging the exponents.

For each fixed squarefree rough $w\le N^\varepsilon$
majorize the other variables by all products
$m=w p_1\cdots p_k$, $4\le k\le7$, $p_i>N^d$.
The number of assignments and partitions is uniformly
bounded. If $W_0(m)$ is the original smooth interior
weight on $m/N$, then for each $k$
\[
 \sum_{p_1,\ldots,p_k} W_0(m)(2U_s-L_s)(N-m)
       \ll_{h_0}\frac{\delta C_N N}{w\log^2 N}
\]
uniformly in $w$. To justify this, apply the small-modulus
character argument of~\cite[Section~5]{Liu} to the remaining prime
product at scale $N/w$, separating one prime from the
others. Both lengths are at least $N^{d+o(1)}$ and their
product is at most $N/w$ up to a fixed factor. The small
polynomial is supported below $N^\sigma$ with $\sigma<.1$,
so the large-sieve error saves arbitrary logarithmic
powers at that scale. The residue is $N\overline w$ for
moduli coprime to $w$, and the others have zero progression
term. Sharp prime cutoffs remain in the individual
variables and the smooth weight separates on dyads
as in~\cite{Liu}. Coprimality in the mean against
the prime product is automatic since $d>h_0$.

In its polynomial density one deletes the primes dividing
$w$. The same block estimates apply, and this changes the
local product by $1+o(1)$ because all prime factors of $w$
exceed the roughness cutoff of the original identity.
The density is therefore $O_{h_0}(C_N/\log N)$.
Finally the unweighted prime-product count with $W_0$
is $O(\delta N/(w\log N))$ by the prime number theorem on
one variable and harmonic summation in the others.

This proof also gives the latter estimate separately for
the unconditioned mean.

Multiplication by $B(w)$ and summation now show that
$\mathcal R$ contributes $O_{h_0}(\varepsilon)$ after normalization
in the sieve inequalities and in their main terms. Apply the pointwise comparisons with
the nonnegative majorant
$\mathbf1_{m\ {\rm prime}}+\mathcal E+\mathcal E_*$.
In the main polynomial replace that majorant by the
distributed convolution and subtract $\mathcal R$.
The error estimate just proved bounds this subtraction.
The unconditioned mass error has the same normalized
bound after multiplication by the signed polynomial
density, whose absolute value is $O_{h_0}(C_N/\log N)$
by the absolute rough-weight estimate of~\cite[Section~6]{Liu}.

For the coprime means the distributed convolution is
rough and bounded by a divisor function, so the same removal of
nonunits as in~\cite[Section~15]{Liu} applies. This permits the limit
$\varepsilon\downarrow0$ after $N\to\infty$ at each fixed
sieve accuracy, followed by the original sieve limits.
\end{proof}

\subsection{Contribution of the additional term}\label{sub:extra}
\sectionopening{In this subsection, we include the additional term in Lemma~\ref{lem:cofactor} in the sums of Section~\ref{sub:four}.}

Recover $\mathcal E_*$ at $D_0$ by the small-modulus
estimate, as for the original five- and six-prime terms.
Its relative mass is at most
\[
 \frac{(3A_*-2Z_*)_+^3}{12(Z_*-A_*)^3}
 \left(\frac1{1-3A_*/2}
  +\sum_{j=2}^4\frac{(1-Z_*-jd)_+^{j-1}}{j!(j-1)!\,d^j}\right).
\]
Indeed the coefficient $6$ cancels the symmetry divisor
$3!$ of the three short primes. Their pair deficits
$A_*-x-y,A_*-x-z,A_*-y-z$ have sum at most $3A_*-2Z_*$
and Jacobian two. Each short exponent exceeds $Z_*-A_*$.
The long mass lies between $1-3A_*/2$ and $1-Z_*$.

For $j\ge2$ its ordered factors have the indicated simplex
upper bound, dividing by $j!$ and using each exponent
above $d$. This counts every eligible choice of the long
block.

Also apply the preceding cumulative recovery to $C_5$.
For each distinguished prime use the product of
$\theta(v-\lambda_i)$ over its four incident pair sums.
Each exceeds $E_*$ on the support, so the telescoping
and placement tests are identical to those for rank four.
The other three primes are retained as the complementary
factor. For the cumulative upper bounds replace $E_*$
by $\lambda_i$ in the five-prime volume estimate as well.

The rank-six contribution stays constant for every
$i\ge1$, evaluated at $D_0$. Round up the sum of the
three cumulative bounds for each $i$ before differencing,
and add the separately rounded new mass to $b_0$.

\section{Balanced products in the recovery of the excess}\label{sec:balanced}

\sectionopening{In this section, we recover part of the excess by placing the prescribed marks in the first modulus group and separating the prime factors into two products.
We apply these bounds in Section~\ref{sec:early}.}

For the six bands up to $.36$ we further increase the
recovery levels without changing the distributed majorant.
We use Maynard~\cite[Proposition~5.3, pp.~9--10]{May},
with the two products taken in a specified order.
The coefficients are smooth separated products of a fixed
number of primes of exponents above $.11$, hence bounded
up to fixed constants by unique factorization. Repeated
primes may be discarded with a negligible error.

The Siegel--Walfisz condition for either product follows
by fixing all but one prime, applying~\cite[Theorem~10.11]{Ked}
to that variable in a subinterval, with auxiliary
coprimality, and summing harmonically. Smooth separation
introduces fixed powers of the logarithm, including for partial
summation against the separated weight functions. For moduli above
a sufficiently high logarithmic power the condition follows
by the trivial interval bound and the reciprocal totient
bound. The residue is the fixed $N$ throughout, restricted
to moduli coprime to $N$.

Write $\lambda_0=.5$, and keep the preceding $\lambda_i$
and $J$ for the four- and five-prime recoveries. For
$\lambda_i\ge .472$ put
\[
 d_i=.52269+.2272(.5-\lambda_i),\qquad
 c_1=(12d_i-4)/5+.00003,\qquad c_2=d_i-c_1+.000005 .
\]
Use level $D_i=\min(d_i,T-.00002)$ on those pieces.

For $\lambda_i<.472$ use the preceding level
$D_i=1-\lambda_i-.00002$. These levels are increasing
in the weak sense. The six-prime and extra long-block
contributions use $D_0=.52269$.

\begin{proposition}[Distribution of the balanced products]\label{prop:balanced}
For the four- and five-prime terms on the six intervals through
$.36$, the levels $D_i$ above are admissible with the prescribed
prime factors in the first modulus group. The six-prime term
and the additional term of Lemma~\ref{lem:cofactor} admit level $D_0$.
\end{proposition}
\begin{proof}
For $i\ge1$ with $\lambda_i\ge .472$ the telescoping
pair of exponent $n$ satisfies
\[
       \lambda_i-.0021<n\le\lambda_i+.00001.
\]
Indeed the next cutoff forces the lower inequality, and
at the final difference $E_*>\lambda_J-.0021$.
At $i=0$ seek a partition into two products with smaller
exponent $n\in[.458,.5]$ on the trace simplex.
On the support of the four-prime $\rho_1$ every large
pair exceeds $.498$. In the regular case choose a least
pair, and in the irregular case choose $x+z$ as above.

On the five-prime $\rho_1$ choose the distinguished
exponent plus the least other exponent. Their sum lies
between $.498$ and $(1+3A_*)/4<.53$.
On six primes any triple and its complement have sum at
most $3A_*/2$ and at least $1-3A_*/2>.458$.
For the additional removal use the three short singletons,
with sum between $Z_*$ and $3A_*/2$.
Thus a suitable partition exists throughout. These
choices are made on fixed dyadic boxes meeting the support
after symmetric labelling and before smooth separation.

The estimates tolerate the $o(1)$ error in each exponent.
No ordering cutoff on two separate products is necessary.

Use the larger product for the Siegel--Walfisz coefficient
of exponent $n'=1-n+o(1)$. Place the prescribed mark or
both marks in the first modulus group, since their total
is at most $(T+h)/2=.44425<c_1$. Pack the residual
factors by the squares into the two upper bounds remaining
in $c_1,c_2$. We have $c_1+c_2=d_i+.000005$ before allowing
for the support errors. At level $D_i$ use zero
if a lower continuation has residual at most $2\alpha$.
The two modulus groups have bounded multiplicities for
each fixed sieve construction and the absolute estimate
allows the fixed weights. With exponents $q_1,q_2$ and
$\delta'=q_1+q_2-1/2$, the hypotheses of
Maynard~\cite[Proposition~5.3]{May} follow from
\[
 \begin{aligned}
 7c_1+12c_2&<4-.00005,\\
 c_1+2(c_1+c_2)-1&<1-\lambda_i-.00002,\\
 c_1&<\begin{cases}
       .458,&i=0,\\
       \lambda_i-.0021,&i\ge1.
      \end{cases}
 \end{aligned}
\]
Indeed these imply $7q_1+12q_2<4$ and
$q_1+2\delta'<n'<1-q_1$ with a fixed margin.

Here the exponents in the cited estimate are relative to
the product scale $X=MN$ of that estimate, with $M,N$ local
lengths. Since this scale differs from the target by at most
logarithmic factors, the exponent changes are $o(1)$. Take
the small parameter there to be $10^{-7}$, absorbing the
logarithmic losses within the strict inequalities. The identity
$q_1+q_2=1/2+\delta'$ allows $\delta'\le0$ as well.

If the second modulus is one, the first has exponent below
$1/2$ with a fixed margin and the small-modulus estimate suffices.
All products of integer variables are independent of
the modulus coefficients. The two primes of a pair
of marks are in the modulus, while the primes of
the excess are in the integer variables.
The cases $\lambda_i<.472$ use the previous medium
argument without change.
\end{proof}

\proofstep{Tighter elementary volumes}
In the sliced five-prime bound put $r=t-(1-2A_*)$,
$c=\max(0,3A_*+2H-2)$, where $H$ is the current large
pair threshold. For fixed $g_1$ the admissible area of
$(g_2,g_3)$ is at most
\[
 \tfrac14[\min(r-g_1,3r-2c-3g_1)]_+^2.
\]
When $3A_*+2H-2<0$, the second bound with $c=0$
is redundant on $0\le g_1\le r$.
Integrating in $g_1$ with the factor $1/4$ and then
in $r$ gives the primitive
\[
 \frac1{48}\left(
   \frac{(3\min(r,c)-2c)_+^4}{36}
      +\frac{(r^4-c^4)_+}{4}
      -\frac{2c^3(r-c)_+}{3}\right).
\]
Use the difference of this primitive at the two slice
endpoints in place of the preceding volume.

For rank six bound the product from below also by its
minimum on the vertices of the gap simplex, by concavity
of the log product. For $a_i=1,2,3,4,2$ in order these
vertex values are $6^{-6}$ and
\[
 \left(\frac{1-(6-i)U/a_i}{6}\right)^i
 \left(\frac{1+iU/a_i}{6}\right)^{6-i},\qquad 1\le i\le5 .
\]
All are positive since $5U<1$.
Round $D_i$ down on the same grid before evaluating each residual.

\section{Subdivision of the earlier marked bands}\label{sec:early}

\sectionopening{In this section, we refine the marks below $.333$ and specify the amplitudes used in the final comparison.
The resulting weight is evaluated in Section~\ref{sec:conclusion}.}

Retain bands zero through sixteen. Starting at index 17
use the successive endpoints
\[
\begin{gathered}
.26275,.267,.271,.275,.279,.283,.287,.291,.2945,.2985,\\
.3025,.3065,.31,.3135,.317,.32,.3235,.3265,.33,.333 .
\end{gathered}
\]
The seven later bands now start at index 36.
For the nineteen subdivided bands use the majorant and the
four-prime recovery of~\cite[Section~15]{Liu}. Retain its strip boundaries
including $.272671875,.280609375$. All new endpoints are strip
boundaries. On the four supports through $.070$ take the same
rule for rounding, with the following changes to the recovery levels.
\begin{lemma}[Levels on the subdivided intervals]\label{lem:subdiv}
For $\lambda_i=.5-.001i$ use
\[
 10^6D_i=\begin{cases}
 \min(528980,522690+\lfloor227.2i\rfloor)&0\le i\le28,\\
 499980+1000i&i\ge29 .
 \end{cases}
\]
These levels are admissible and nondecreasing.
\end{lemma}
\begin{proof}
This sequence is nondecreasing including at $28,29$.
Thus summation by parts with cumulative upper bounds is valid.
In particular one must cap the first branch before switching.

For $i=0$ the small pair on the first piece has exponent
between $.499$ and $.5$ on the trace simplex, using the
smaller complementary pair. For $1\le i\le28$ the
telescoping pair has exponent between $\lambda_i-.0011$
and $\lambda_i+.00001$. Indeed the next cutoff is available
since $J\ge55$. Apply the balanced estimate just proved with
$d_i=.52269+.2272(.5-\lambda_i)$, with the same $c_1,c_2$.

The mark sum is below $.428<c_1$. The three inequalities
follow by substituting the endpoints $i=0,28$ in the affine
inequalities, using $c_1<\lambda_i-.0011$.
The cap only decreases the required support. For $i\ge29$
the original argument applies. All the strip levels exceed
$.555$, so the balanced levels are below them.
\end{proof}
Retain the partition for small marks in~\cite[Section~15]{Liu}, inserting $100/1149$
as an endpoint. For all four supports bound every $J_0$
increment by separating the numerator and denominator, even
where \cite[Section~15]{Liu} permits an alternative. For an
upper increment take the numerator at the right and denominator
at the left, reversing them for a lower increment. Only pairs with
upper mark sum below $.428$, large share plus twice the small
share below $T$, and residual above $2\alpha$ are used.

For the later bands take the maximum of the applicable lower
bounds for each signed sum as in Lemma~\ref{lem:choice}.

\subsection{The coefficients of the weight}\label{sub:coeff}
\sectionopening{In this subsection, we relate the subdivided bands to Appendix~\ref{app:amplitudes} and the integral in Section~\ref{sec:angular}.}

Appendix~\ref{app:amplitudes} gives the integers defining the weight.
The only union of bands occurring as a single mark is
$[.26275,.2945)$ on support $5$. In the signed sum treat this as
band $17$ of~\cite[Section~4]{Liu}. In the angular integral
expand the mark over bands $17,\ldots,24$ before taking the positive part.
Indeed, for disjoint bands with multiplicities $n_j$ we have
\[
 [z^m]\prod_j(1+z)^{n_j}=\binom{\sum_j n_j}{m}.
\]
Here $m=1$ and the numerator of every resulting singleton
coefficient is $46658850$.

On the interior support both $p$ and $N-p$ are at least
$N$ divided by a fixed power of $\log N$. Thus on a pair
the larger share is at least $1/2-o(1)$ and all possible
corrections are nonpositive singletons. When $r>q^b$,
the smaller share exceeds $33/83-o(1)>.365$, so the weight
is exactly one. This justifies the final comparison with
the same smooth interval cutoff on both sides.

Use the full ordinary estimate
even for terms whose amplitudes were zero in \cite[Appendix~A]{Liu}.
The 25 further original terms have endpoint sums at most $.49$.
For seven repetitions of band zero at $.055$ use only the
negative baseline with mesh $.001$. Its residual is at least
$.009999$ and the density at most $401$.
The lower bound is $-224604205$ in units of $10^{-15}$.

No term on $[.36,.365)$ is needed.

\paperpart{The upper sieve and the finite comparison}\label{part:upper}

\section{Upper sieve on complete products}\label{sec:capdirect}

\sectionopening{In this section, we give the radial bounds at the eighth and ninth variables. We also give the successive refinements of the earlier integrals.
Section~\ref{sec:outer} extends the domains of integration.}

\subsection{Two more changes of level in the upper sieve}\label{sub:radial}
\sectionopening{In this subsection, we extend the estimate of Section~\ref{sub:third} to two further changes of level beyond rank seven.}

Keep the levels of~\cite[Section~16]{Liu} through rank seven.
At $j=8,9$ consider both levels attached to each subset
$J\subseteq\{1,\ldots,j\}$ with $j\in J$, together with the
width estimate. Keep the maximum fixed after rank
nine. Apply the square inequalities for both the full product and its complement for each new
level and use the updated level for the cubic inequality at odd ranks starting at
nine. The proof of~\cite[Section~16]{Liu} uses only the inequalities for initial segments and
ordering. For the width choice include all preliminary insertion
tests through the penultimate variable in $E_j$, in particular
$t_2+\dots+t_{j-2}+2t_{j-1}$. The first possible failure then
has size at most $t_j$, exactly as in~\cite[Section~16]{Liu}.

Use no increased width ceiling in this calculation.

\begin{lemma}[Two further changes of level]\label{lem:additional}
In the notation of~\cite[Section~16]{Liu} set $u_i=Yt_i$, $u_k=1$,
$W=\sum_{i\le k}u_i+t$, $R_j=\sum_{i\le j}u_i+2u_j$.
Write $A_j=\min_{3\le i\le j}H^{(i)}$ for the minimum
over the candidate thresholds through rank $j$. For $k=8,9$
put
\[
 D_k=A_{k-1}(W)-
 \max\{u_1/\rho,A_3(R_3),A_5(R_5),A_7(R_7),H^{(k)}(W)\}.
\]
Then with $G_8$ and $G_9$ denoting the further savings,
\[
 G_k\ge 4\int_{C_k\ge u_1\ge\dots\ge u_{k-1}\ge1}
 \int_{J_k}[D_k]_+\,d\nu_k(t)\prod_{i<k}\frac{du_i}{u_i},
\]
where $C_8=8$, $C_9=5$, $J_8=[1,3]$, $J_9=[2,4]$,
$d\nu_8=dt/t^2$, and $d\nu_9=\bar f'(t)\,dt$.
\end{lemma}

\begin{proof}
The inequalities through rank seven give the three preceding
radial conditions. At rank eight they imply that the
old residual argument exceeds $2u_7-1\ge1$. The difference
of the two upper continuations integrates $-\bar F'$,
which equals $1/t^2$ on this strip. At rank nine the lower
continuation already vanishes for a rejected cube, so the
derivative integrates the change including new terms.

In both cases the available interval in $Y$ has length
$[D_k]_+$. The old threshold is bounded on these compact
sets. Taking the rough cutoff sufficiently small includes
the entire region. Successive differences of levels telescope,
even where their angular projections overlap.
\end{proof}

For ranks eight and nine use coordinate scale $32$ and angular
steps $4,8,16$ in grid
units, changing at $80$ and $160$, and delay step $4$.
We omit cells when the lower fifth coordinate is at least
$1+\sup t$, and at rank eight also when twice the lower
seventh coordinate is at least $1+\sup t$. Only nonnegative
terms are omitted. As at rank seven, choose the subsets for
the preceding and the new inequalities at the center of the cell.
For each preceding candidate fix an affine function attaining
the maximum there.

The minimum of these planes minus the maximum of the fixed
lower endpoint tests is concave. Indeed, for each inherited option fix an affine
form in both nested maxima. For each lower endpoint fix the
candidate but recompute its full maximum at each vertex.
If $d$ is this concave minorant and $\lambda_v$ are the
nonnegative barycentric product weights, then
\[
 [D_k]_+\ge[d]_+\ge\Big[\sum_v\lambda_v d(v)\Big]_+,
 \qquad
 \int[D_k]_+\,d\mu\ge
 \Big[\sum_v d(v)\int\lambda_v\,d\mu_-\Big]_+,
\]
where $0\le\mu_-\le\mu$ is chosen before interpolation.

The integral inequality follows by integrating the nonnegative
part first and using both zero and the signed sum as lower bounds. Use the original angular density minorant,
the even-rank tangent rule or the odd-rank delay rule as
appropriate. Allow $1+2k$ units when comparing center gaps
against vertex variations, and $k-1$ angular units and one
delay unit on negative vertex contributions. In particular
the inherited choices at rank nine include the rank-eight
options even on cells omitted at rank eight.

For the first integral of rank eight, $448801$ of the $45807515$
cells give a positive contribution. Their sum satisfies
$G_8\ge .000009612574856446$.

\subsection{The integrals of ranks five through seven}\label{sub:cores}
\sectionopening{In this subsection, we refine the three integrals preceding those of Section~\ref{sub:radial}.}
The following are lower bounds,
in units of $10^{-18}$, for the respective savings.
\[
\begin{array}{c|r|r|r}
 j&\text{cells}&\text{old core}&\text{replacement}\\\hline
5&6894988800&32751668126496017&34241373205880521\\
6&2189071003&4280626493135856&5124121893693262\\
7&1543877124&475599184362996&1916944583361779
\end{array}
\]
We use the directed estimates of~\cite[Section~16]{Liu}.

For ranks five, six and seven respectively the grid scales
are $64,32,32$ and the initial angular steps in grid units
are $1,1,2$, doubled at $5/2$ and doubled again at $5$.
Use delay step two in grid units starting at $2,1,2$
respectively. Keep the first $64,29,29$ delay strips,
discarding any remaining nonnegative contributions. Each strip
is a separate evaluation of the original cell sum with
the delay loop restricted to that strip. The old tail terms
are retained. Subtract the three differences once before
contraction, obtaining $6.532298691168476781$.

Rounding up after contraction gives $K=6.532298692$.

\subsection{Completed delay strips}\label{sub:delay}
\sectionopening{In this subsection, we complete the intervals of integration in Section~\ref{sub:cores}.}

In the same comparison we can retain all 32 delay strips at
ranks six and seven, and the ninth change of level described
above. The full sixth core contributes $6010937783656166$
units of $10^{-18}$ on $2571739632$ cells. The full seventh
core gives $1950177517119096$ on $1709759456$ cells.
These replace the corresponding partial sums. The ninth
saving contributes $168554744903$ on $66626428$ cells.

There is no change to the eighth term. This gives
\[
 K_* =6.531378473790011657,\qquad K=6.531378475 .
\]

\subsection{Finer angular partitions}\label{sub:finer}
\sectionopening{In this subsection, we refine the angular partitions of Sections~\ref{sub:third} and~\ref{sub:cores}.}

In the third and fourth integrals halve each angular step
from the first refinement and halve also the delay width in
the fourth integral. All midpoint coordinates remain integral
on scale $768$. The upper third core becomes $.1292101098$
on $281500608$ cells and the lower fourth core becomes
$.0361089258$ on $19402915840$ cells. For both refined cores each
angular width is at most $1/48$ with left endpoint at least
one. A group of $r$ tied coordinates contributes at most
$(1/48)^r$ before rounding, and each delay weight is at most
one. With at least two angular coordinates, even after the
successive outward roundings the normalized product is below
$1/48^2+8/10^{16}<1/1000$. The absolute accumulator is below
\[
 4\cdot19402915840\cdot16\cdot140\cdot10^{10}\cdot10^{16}/1000
 <2^{127}.
\]
For ranks five, seven and eight use the grid parameters and
lower sums below. The variable $C$ denotes the coordinate scale,
$h$ the initial angular step in grid units, and $d$ the delay
step in grid units. Angular steps double at $5/2$ and $5$.
\[
\begin{array}{c|rrr|r|r}
 j&C&h&d&\text{cells}&10^{18}\text{ times the lower sum}\\\hline
 5&80&1&2&20930453600&34441836936714746\\
 7&40&2&2&7754718750&2438631508844152\\
 8&32&2&4&2928095460&93090047666714
\end{array}
\]
Use all delay strips at ranks five and seven with derivative
subdivision denominator $1280$, and the first thirteen strips
at rank eight. The rank-seven displacements remain integral,
so the plane comparison allowance remains $15$.
These sums each replace the previous core at the same rank.
Keep ranks six and nine unchanged. One may count
the cells independently by summing over the fifth
coordinate at the higher ranks and by ordered combinations
at rank five. The updated pre-contraction value is
$6.530400363894642108$, hence $K=6.530400365$ suffices.

\subsection{The coefficient before contraction}\label{sub:contract}
\sectionopening{In this subsection, we combine the estimates of Sections~\ref{sub:delay} and~\ref{sub:finer} before contraction.}

The pre-contraction bound $6.531388254919613006$ of
\cite[Section~16]{Liu} already incorporates the core refinements through rank seven.
Subtracting just the initial eighth and ninth savings gives
$6.531378473790011657$ as above. Finer grids give $6.530400363894642108$.

\subsection{Comparison with the subdivided bands}\label{sub:comparison}
\sectionopening{In this subsection, we pair the preceding upper bound with the weight of Section~\ref{sub:coeff}.}

We now use the amplitudes of Section~\ref{sec:early} and
the angular calculation of Section~\ref{sec:angular}.

The Fourier estimate in Lemma~\ref{lem:angular} applies unchanged.

Including the two refinements of Section~\ref{sub:local} yields
\[
 S=4.640044497556997642306538,\qquad
 U=.29600217730514842097 .
\]
At $K=6.530400365$ the lower margin for $b=.66065225$ is
$94697490$ in units of $10^{-15}$. Thus for every fixed $A>0$, every sufficiently large even $N$
and all intervals of Section~\ref{intro},
\[
 D_{.66065225,.055}(N,I)>.0000000946\,\delta H_N.
\]
At $.66$ the corresponding integer is $-6450436067738$.

\section{Further regions of integration}\label{sec:outer}

\sectionopening{In this section, we enlarge the regions at ranks four, seven and eight. We then compare different subdivisions on common delay intervals at ranks five, six and seven.
We retain the levels of Section~\ref{sec:capdirect}.}

\subsection{Extending the seventh integral}\label{sub:seventh}
\sectionopening{In this subsection, we extend the seventh and eighth integrals of Section~\ref{sub:finer}.}

Keep the same amplitudes and angular sum. Complete all
sixteen delay strips at rank eight, on the same grid as for
the first thirteen. The full lower sum is $122611029629095$
in units of $10^{-18}$ on $4135985751$ cells. This replaces
the previous rank-eight lower sum.

At rank seven also integrate on
\[
 (1\le u_1\le16,\ 4<t\le6)
 \quad\text{and}\quad (8<u_1\le16,\ 2\le t\le4).
\]
Both regions are disjoint from the previous core, up to null
boundaries. They use precisely the same conditions at the third and
fifth cubes and the same seventh update. The older angular
extensions in \cite[Section~16]{Liu} concern ranks five and six.
Use scale $32$, angular steps $2,4,8,16$ changing at
$5/2,5,12$, delay step $4$, and the odd derivative lower
weights of the fifth angular extension on scale $65536$.

The same delay function applies at every odd rank.
Omit cells with
$\inf u_5\ge1+\sup t$, and at the center omit also
$W\le3u_1$. These omissions only discard nonnegative savings.
The exact half steps still permit the affine comparison allowance
of $15$. The absolute values of the threshold planes are below
$600$ since the selected mass is at most $97$ and all square
and delay arguments are at most $128$. The product before
final division is bounded by
$128\cdot601\cdot10^6(10^9+1)\cdot 2\cdot10^6
\cdot4000\cdot16^6<2^{127}$.

Use signed 128-bit numerator and denominator products.
The sum on $11600025872$ cells gives a further saving
$.001588226102350323$. For the lower delay interval subtract the
ordered cells with $u_1\le8$. Thus
\[
 K_*=6.528782616810329404,\qquad K=6.528782618 .
\]
The lower margin at $b=.66053594$ is $37404317$ in units
of $10^{-15}$. In the range of Theorem~\ref{thm:main},
\[
 D_{.66053594,.055}(N,I)>.0000000374\,\delta H_N .
\]
At $b=.66$ the comparison yields $-5299380570487$
in those integer units.

\proofstep{A partial eighth extension}
For rank eight take $8<u_1\le16$ and $1\le t\le17/8$.
This lies outside the original rank-eight core. Use scale $32$,
angular steps $4,8,16$ changing at $5/2,5$, and delay step $4$.
Keep the rank-eight conditions and use the even delay weights above.
As before we may discard cells with $W\le3u_1$ at their centers.
The first nine strips
contain $140600860$ cells after the two tests on the lower
endpoints of $u_5$ and $u_7$ used in the core.

Here $B\le113$ and the full square arguments are at most $144$.
The same bound $600$ on the absolute values of threshold planes
suffices. Each delay basis weight is bounded above by the interval
length $1/8$ before rounding. Thus the numerator bound is
\[
 256\cdot601\cdot10^6(125000001)\cdot2\cdot10^6
 \cdot4000\cdot16^7<2^{127}.
\]
The denominator is at most $512^7\cdot7!\cdot128\cdot10^6$.
The additional lower sum is $.000001065134684828$.
Keeping the preceding estimates on the original domains gives
\[
 K_*=6.528781551675644576,\qquad K=6.528781553.
\]
The lower margin at $b=.66053586$ is $3580706\cdot10^{-15}$.
Consequently, for each fixed $A>0$ and
all sufficiently large even $N$, uniformly for the stated intervals,
\[
 D_{.66053586,.055}(N,I)>.0000000035\,\delta H_N.
\]
At $b=.66$ the computed margin is still negative,
$-5298622804220\cdot10^{-15}$.

\subsection{Comparison on common delay intervals}\label{sub:common}
\sectionopening{In this subsection, we combine different partitions of the integrals in Section~\ref{sub:seventh}.}

At rank seven let $J_i=[2+i/4,2+(i+1)/4]$, $0\le i<8$.
For each $i$ let $L_{i,C}$ be a lower bound for the integral
over $J_i$ obtained at scale $C$.

\begin{lemma}[Comparison on disjoint intervals]\label{lem:strips}
Let $F$ be the integrand of the seventh integral on its original domain,
after integration over the angular variables. Then
\[
 \int_2^4 F(t)\,dt\ge\sum_{i=0}^7\max_C L_{i,C}.
\]
The angular partitions for distinct $C$ may be unrelated.
\end{lemma}
\begin{proof}
For every $i$ and every scale covering the whole interval,
$L_{i,C}\le\int_{J_i}F(t)\,dt$. Take the maximum for each $i$
and sum over the disjoint interiors.
\end{proof}

Keep $h=d=2$ and compare $C=40$ with $48$ on $J_0,\ldots,J_3$.
The delay subdivision denominator is $Q=32C$, so a common interval
consists of five or six strips respectively, each with 64 subdivisions.
The half steps are integral and the same allowance of $15$ applies.
For clarity, the normalized odd delay derivative on this range satisfies
\[
 \left(\frac{\log(t-1)}t\right)'
 \ge \frac{4-t}{2t(t-1)}+\frac{(t-2)^3}{3t^3(t-1)}.
\]
Indeed, with $z=(t-2)/t$, the series for $2\operatorname{arctanh}z$
bounds $\log(t-1)$ above by $2z+2z^3/(3(1-z^2))$.

Substitution proves the inequality. The derivative on the left
is decreasing since its numerator $t/(t-1)-\log(t-1)$ over
$t^2$ is positive and decreasing on $[2,4]$.
Thus evaluating the right side at each right endpoint and
rounding both terms down at scale $10^9$ is valid throughout
that subdivision. The two linear delay basis functions are
nonnegative, so integrating this step function gives lower
weights for both. As before, negative vertex contributions
require upward rounding of the weights of the minorant.

The lower sums in units of $10^{-18}$ are
\[
\begin{array}{c|r|r|r}
i&10^{18}L_{i,40}&10^{18}L_{i,48}&\text{cells at }C=48\\\hline
0&733979280683474&834571640127106&3150226268\\
1&534306269907350&609615901371909&3243091036\\
2&387305518907642&443363737237942&3315838680\\
3&280291253935301&321434049249509&3371180648
\end{array}
\]
Retaining scale $40$ on $[3,4]$ gives an incremental saving
of $.000273103004552699$. Independently extend the preceding
outer eighth integral to $21$ strips, using $8<u_1\le16$ for
$1\le t\le3$ and $1\le u_1\le16$ for $3<t\le29/8$.
The resulting $713147863$ cells give $.000036022956948136$
in place of the nine-strip saving. Subtracting both improvements
from $6.528782616810329404$ gives
\[
 K_*=6.528473490848828569,\qquad K=6.528473492.
\]
With the signed and angular bounds above, the lower comparison
at $b=.66051371$ is $18941454\cdot10^{-15}$ before the $o(1)$
term. The same calculation gives $-79897881\cdot10^{-15}$ at
$.66051370$ and $-5079431974295\cdot10^{-15}$ at $.66$.
Hence for each fixed $A>0$,
all sufficiently large even $N$ and all $I\subset[0,1]$
of length $\delta\ge(\log N)^{-A}$,
\[
 D_{.66051371,.055}(N,I)>.0000000189\,\delta H_N .
\]

\subsection{An additional region in the fourth integral}\label{sub:fourth}
\sectionopening{In this subsection, we enlarge the fourth integral of Section~\ref{sub:finer}.}

In the fourth radial integral of~\cite{Liu} the restrictions
$a\le10$ and $t\le5$ were imposed after taking the positive part.
The radial lower constraint from the third cube is still
$H^{(3)}(a+b+3c)$ and the new endpoint uses $W=a+b+c+1+t$.
In particular the identical change of variables gives the additional
saving
\[
 4\int_{\mathcal E}\frac{[-\bar F'(t)]\,[D_4]_+}{abc}\,
 da\,db\,dc\,dt,
\quad
\mathcal E=\{1\le c\le b\le a\le16,\ 1\le t\le9,
 \ a>10\text{ or }t>5\}.
\]
Here $D_4$ denotes the radial difference of~\cite{Liu}.

The added domain is bounded and disjoint from the previous core
apart from null boundaries. This difference accounts only for
the fourth change of level. Later differences start from the new level,
so their angular restrictions can be retained.

Use the rank-four quadrature of~\cite[Section~16]{Liu} with angular steps
$(1,2,4,8)/48$ changing at $5/2,5,10$, and delay step $1/32$.
Continue the lower delay table for $-\bar F'$ through $9$ by
the same recursion on scale $262144$. The lower bound on the
subinterval ending at $s$ uses the positive part of the lower
bound for $\bar F(s)$ minus the upper bound for $\bar f(s-1)$,
divided by $s$. This follows from monotonicity and
$-t\bar F'(t)=\bar F(t)-\bar f(t-1)$, also for $t>5$.

Omit cells where $a+b+3c\ge W$ or $3a\ge W$ at the center.
This only discards nonnegative integrals. Use the signed
vertex quadrature on the rest. All centers are on scale $768$.

There are $192$ angular intervals up to $10$ and $36$ more
up to $16$. Thus there are
$128(2\binom{230}3-\binom{194}3)=359011328$ cells before
the center omissions. The table arguments satisfy $M\le80$,
$B\le49$, so $768(53M+23c)<4000000$ and the other indices
are below $2000000$. Each absolute rounded difference is below
$300Q$ with $Q=10^{10}$. Each individual vertex weight is
bounded by $2H$, $H=10^{16}$, since all individual integrated
factors are at most one and the directed rounding preserves
this bound. Accumulating one strip at a time therefore needs
at most $4\binom{230}3\cdot16\cdot300Q\cdot2H<2^{127}$.

The integer quotient and remainder on division by $H$ are
saved for each strip and combined before rounding down.

The resulting numerator is
$40495144015615542999548$ on scale $QH$. Decreasing the
previous pre-contraction bound by $.0004049514$ gives
\[
 K_*=6.528068539448828569,\qquad K=6.528068541.
\]
With the preceding $S,U$ the comparison at $.66048459$ gives
$25012600\cdot10^{-15}$ before the vanishing error. Thus in the range of Theorem~\ref{thm:main},
\[
 D_{.66048459,.055}(N,I)>.000000025\,\delta H_N .
\]
The computed margin at $.66$ is $-4791302202045\cdot10^{-15}$.

\subsection{Combining the outer regions}\label{sub:outer}
\sectionopening{In this subsection, we combine the disjoint regions needed for Proposition~\ref{prop:upper} using the rule of Section~\ref{sub:common}.}

For a rank $k$ put $t_0=2$ at odd ranks and $t_0=1$ at even
ranks. Let $\mathcal O_k$ be the union of
\[
 8<u_1\le16,\quad t_0\le t\le t_0+2,
 \qquad\text{and}\qquad
 1\le u_1\le16,\quad t_0+2<t\le t_0+4 .
\]
Include the usual ordering of the remaining coordinates. For
$k=5,6$ this is precisely the union of the two extensions
at that rank in \cite{Liu}, so the old contributions
must be removed. At rank eight it includes the preceding
partial extension.

At ranks five and six use the same vertex rule as for the
corresponding core with the delay weights on scale $65536$
already used on $\mathcal O_7$, using the odd derivative at
rank five and the even derivative at rank six. Floor the
individual angular midpoints in grid units before summing
them in the center test for $W$. Omit any cell with $3u_1\ge W$
at the center. The center choices require no rounding convention
for validity: even for odd angular steps, rounding a center
coordinate down to choose the affine functions simply selects
a possibly different valid minorant. The vertices themselves
are exact. At rank six restrict to $2\inf u_5<1+\sup t$.

For $k=5,6$ the mass is at most $81$ and the square or delay
argument is at most $112$. The absolute plane values are below
$600$. With steps at most $8$ the absolute scaled numerator
is below $64\cdot601\cdot10^6(10^9+1)\cdot 2\cdot10^6
\cdot4000\cdot8^5<2^{127}$ and the denominator is bounded by
$1024^5\cdot5!\cdot32\cdot10^6$.
The following computations use angular widths doubling at $5/2,5$.

All entries in the last column are in units of $10^{-18}$.
\[
\begin{array}{c|rrr|r|r}
 k&C&h&d&\text{cells}&\text{lower sum}\\\hline
 5&64&2&4&2425613184&2523693569637180\\
 6&32&2&2&1713431496&2604430079304494\\
 8&32&4&4&1534666066&49691447142768
\end{array}
\]
For rank eight use the rule in the partial eighth extension
on all $32$ strips. Its first $21$ strips have already been included.

Partition each of $\mathcal O_5,\mathcal O_6$ into strips of
delay length $1/16$. First refine the ten consecutive strips
starting at $t_0+2$. The finer grids give
\[
\begin{array}{c|rrr|r|r}
 k&C&h&d&\text{cells}&\text{lower sum}\\\hline
 5&64&1&2&13012709600&1449647370086087\\
 6&64&2&4&10308083754&2149428937914515
\end{array}
\]
Apply Lemma~\ref{lem:strips} to the common strips, adding the two
half strips first at rank five. The sums of the larger bounds are
$2575127104308852$ and $3142512129086389$ respectively for
the two complete regions. The improvements over the extensions in~\cite[Section~16]{Liu} are $59432246659103$ and $544215713004927$.

At rank seven extend the preceding scale-$48$ calculation to
$J_4,J_5$. The sums are $231938618443033$ and $164589947469700$,
replacing $202135245469569$ and $143453248601632$ respectively.
These changes give
\[
 K_*=6.527400282927128375,\qquad K=6.527400284.
\]
To count the cells,
if the angular grid has $n$ intervals and the zero-based index
of $u_5$ is $q$, the four coordinates preceding it have
$\binom{n-q+3}4$ choices. At rank seven there are also $q+1$
choices after it. For rank five simply use $\binom{n+3}4$.
Subtract the grid through $8$ on the lower delay range.
With the first six common intervals at rank seven and the ten
finer strips at ranks five and six, the lower comparison is
$29201322\cdot10^{-15}$ at $.66043653$ and
$-4315825571011\cdot10^{-15}$ at $.66$. Consequently, in the range of Theorem~\ref{thm:main},
\[
 D_{.66043653,.055}(N,I)>.0000000292\,\delta H_N .
\]

\section{Integrating the positive part}\label{sec:angular}
\sectionopening{In this section, we apply the Fourier estimate of~\cite[Section~17]{Liu}
to the intervals in Appendix~\ref{app:amplitudes}. The subdivisions
change both the number of cells and the signed contributions.}

\begin{lemma}\label{lem:angular}
For the weight of Section~\ref{sec:weight} we have
\[
 \mathcal U\le U=.29600217730514842097 .
\]
\end{lemma}

\begin{proof}
\proofstep{The five contributions}
Write $W_j$ for the sum of the first $j$ terms in the outer sum
defining $W$, with the support indicators omitted, and $W_0=0$.
For $j=1,2,3$ integrate $[W_j]_+-[W_{j-1}]_+$ on
$\alpha_j<t_1<.070$. For $j=4$ integrate $[W_4]_+$ on
$.070<t_1<\beta$ and for $j=5$ integrate $[W_5]_+$ on
$\beta<t_1$. The first three contributions telescope for each
fixed least share. Boundaries have measure zero.

\proofstep{Enumeration}
For each contribution clip the endpoints from below at $\alpha_j$.
Generate nondecreasing band indices, allowing repetition. The first
index is zero for the first three contributions, one for the fourth
and at least two for the fifth. Stop a branch when the sum of the
left endpoints reaches one. Retain a list of length $k\ge3$ when
its right endpoints sum to more than one. Since $19(.055)>1$,
the list has length at most eighteen. Multiplying the contribution
by $10^9$ gives an integer $d$. On passing to labelled variables
the multiplicity of the list is $k!/\prod_i m_i!$, where $m_i$
is the number of occurrences of index $i$. The factor $1/k!$
in the integral over labelled variables restores the ordering.

We obtain the following counts before multiplication by this
multiplicity.
\[
\begin{array}{c|rrr}
 j&\text{All cells}&d>0&d<0\\ \hline
 1&303942&114839&0\\
 2&250098&80323&26435\\
 3&213175&71311&21125\\
 4&105244&38937&0\\
 5&81803&22435&0
\end{array}
\]

\proofstep{Fourier estimate}
The sum of the right endpoints is less than two. If at most
one interval has left endpoint $.43$, the increase from the left
endpoints is at most $.461+17(.03)<1$. If two such intervals
occur, there are at most two others, and the increase is at most
$2(.461)+2(.03)<1$. We may therefore use the periodization
of~\cite[Section~17]{Liu}. Apply the signed Fourier bound there
with coefficient $d\,k!/\prod_i m_i!$ in integer units, taking
the absolute value for the tail and rounding errors. At scale
$10^{20}$ the partial upper sum, tail and rounding allowance give
\[
 29600195019664600432+22710850184710+56955
 =29600217730514842097 .
\]
Dividing by $10^{20}$ proves the lemma.
\end{proof}

\section{The finite comparison and conclusion}\label{sec:conclusion}

\sectionopening{In this section, we prove Theorem~\ref{thm:main} directly through rank eight. The same amplitudes enter the lower estimate and the integral in Section~\ref{sec:angular}.}

\subsection{Direct comparison through rank eight}\label{sub:direct}
\sectionopening{In this subsection, we combine the signed estimate of Part~\ref{part:lower} with the integral of Section~\ref{sec:angular}.}

We keep the upper sieve level fixed after rank eight.
The order-nine identity in Section~\ref{sec:joint-order-nine}
concerns the prime variable. The two additional integrals of
Section~\ref{sub:local} and the alternatives of Section~\ref{sec:width}
are not required.

\begin{lemma}[The signed coefficient]\label{lem:signed}
For the weight of Appendix~\ref{app:amplitudes},
\[
 \sum_p w(p/N)W(N-p)\ge(S'-o(1))\delta H_N,
 \qquad S'=4.640044374012251335279978.
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:choice} to the $1828$ original terms,
including the union on support $5$. For the $293$ terms
with largest index in $[17,35]$ use Lemma~\ref{lem:subdiv}.
For the remaining $24$ terms use Proposition~\ref{prop:balanced}
on the six intervals beginning at $.333$. By
Lemma~\ref{lem:appendix}, the five signed
numerators at scale $10^{24}$ are
\[
\begin{array}{r|r}
 55&-2627054909802057385278080\\
 60&-993680607850876461187054\\
 64&-199332020750297872983877\\
 70&8535287947739346762561203\\
 87&-75176035323863707832214
\end{array}
\]
Summing these five numerators and dividing by $10^{24}$ gives
$S'$. The signed estimates are uniform on the stated intervals
and the number of terms is fixed.
\end{proof}

\begin{proposition}[The upper coefficient]\label{prop:upper}
The upper estimate in Proposition~\ref{prop:reduction}
holds with $K'=6.527398810$.
\end{proposition}

\begin{proof}
Take $\Theta=.61795$ and $\rho=.19998$. At rank eight
use every $J\subseteq\{1,\dots,8\}$ with $8\in J$ and both levels $L,L_+$
(the latter only through mass $.2468$), and the original width
$W_8$ using the extended $E_8$. Fix the level thereafter.
At a retained term take the most recent attaining choice.
Beyond it, for odd $i$ the cube implies $S_{i-1}+2t_i<T$,
and for even $i$ use $S_{i-1}+2t_{i-1}<T$ and $t_i\le t_{i-1}$.
Beyond the last selected variable the complement and full squares
coincide. For a width $W_j$ write $v=2T-1$.

When $v\le t_1$, put $t_1$ in the middle group and apply
the regular tests as in~\cite[Section~16]{Liu}. When $v>t_1$,
the preliminary insertions through $j-1$ use $E_j$ and the
third cube. If there is no failure, use the actual middle
exponent $s\le v$ and $T_*=T-v+s$, so $2T_*-s\le1$.
Otherwise the first failing variable has size at most $t_j$.
After putting it in the middle we have
$s\le 2T-1+t_j\le .2468$ and $7T+23s\le9.742$, both from
the two affine bounds defining $W_j$. Thus the construction of~\cite[Section~16]{Liu}
applies also at $j=8$. Only odd failures truncate a branch,
and there are at most $\Theta/h$ retained variables for rough cutoff
$h$. The alternating finite comparison therefore applies.

Before making the third update, bound the correction to $4/\Theta$
using $x=\Theta/\rho-3=1801/19998$. On $[0,x]$ the odd fifth
partial sum for $\log(1+t)$ and the fourth degree geometric sum
for $(1+t/2)^{-1}$ are nonnegative upper bounds. Consequently
\[
 \frac4\Theta\int_0^x\frac{\log(1+t)}{2+t}\,dt
 \le\frac2\Theta\sum_{i=1}^5\sum_{j=0}^4
 \frac{(-1)^{i+j+1}x^{i+j+1}}{i2^j(i+j+1)}
 <.0123789776 .
\]
Combine the disjoint sums of Sections~\ref{sec:capdirect}
and~\ref{sec:outer} using Lemma~\ref{lem:strips}, in units of $10^{-18}$.
\[
\begin{array}{c|r|r}
 k&\text{core}&\text{outside the core}\\\hline
 5&34441836936714746&2575127104308852\\
 6&6010937783656166&3142512129086389\\
 7&2762674585238383&1588226102350323\\
 8&122611029629095&49691447142768
\end{array}
\]
The sum is $.050693617118126722$. The pre-contraction bound is
\[
\begin{aligned}
 K'_*&=4/\Theta+.0123789776+.1292101098+.0000016\\
     &\quad-.0361089258-.0004049514-.050693617118126722\\
     &<(1-10^{-10})K',\qquad K'=6.527398810 .
\end{aligned}
\]
Take $108\kappa+.96<1$, $6\kappa<.0275$ and
$\epsilon_0<.0004$ in addition to the previous smallness conditions.
Fix the regular placement margin. Contract the auxiliary sieve
exponents by a common $c\in(1-10^{-10},1)$ sufficiently close to one.
Choose the width placement margin $\eta_w$ small enough that
$2n(1-c)+c(1+2\eta_w)<1$ uniformly for $n\le1/3+\epsilon_0$,
since $2n<1$. Next choose $\omega$ with $2\rho+\omega<.41$,
then $h<1/601$ sufficiently small and finally the mesh. Thus
the compact regions used above lie above the cutoff.

With $m_0=\lfloor\omega/(8ch)\rfloor$, the construction
of~\cite[Proposition~16.9]{Liu} gives a density bounded by
\[
 K'_*/c+O((ch)^{-2}\exp(-c_0m_0\log m_0))+o(1)<K'.
\]
Apply~\cite[Proposition~16.10]{Liu} to these coefficients.
For each fixed smooth majorant the absolute discrepancy and
coprimality errors are
$O_E(N\log^{-E}N+N^{1-.035}\log N)=o(\delta H_N)$ for
$E>A+2$. Take the normalized upper limit before letting the
majorant error tend to zero. This order is uniform in $I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:reduction} with Lemmas~\ref{lem:signed}
and~\ref{lem:angular}, and Proposition~\ref{prop:upper}.

At $b=.66043653$ put $z=(1-b)/(1+b)$. Substituting
$2\sum_{j=0}^{24}z^{2j+1}/(2j+1)+2z^{51}/(51(1-z^2))$
for the logarithm gives
\[
 S'-K'(U+\log(1/b))\ge953458955\cdot10^{-15}.
\]
The difference between this bound and $9.53\cdot10^{-7}$ is
$458955\cdot10^{-15}$. For fixed $A$, take $N$ so large that
the absolute value of the normalized error in~\eqref{eq:sieve-comparison}
is less than this difference, uniformly in $I$.
\end{proof}

\subsection{Verification of the finite estimates}\label{sub:verify}
\sectionopening{In this subsection, we give the arithmetic checks for the three constants used in Section~\ref{sub:direct}.}

For each support $i$, write $A_{i,t}=10^9x_{i,t}$ and
let $C_{i,t}$ denote the signed lower bound in units of
$10^{-15}$. As in Lemma~\ref{lem:appendix}, form
\[
 B_i=\sum_t A_{i,t}C_{i,t},\qquad
 S'=10^{-24}\sum_{i=1}^5 B_i .
\]
For the angular integral, use the five domains in
Lemma~\ref{lem:angular}. The number of cells and the numerator of
the upper bound are respectively
\[
 \begin{aligned}
 \#\mathcal B&=303942+250098+213175+105244+81803=954262,\\
 10^{20}U&=29600195019664600432+22710850184710+56955 .
 \end{aligned}
\]

\proofstep{Radial integrals}

At rank four, add the strip quotients and remainders before
the single downward rounding. At ranks five and six the fine
outer strips are exactly the zero-based indices $32$ through
$41$ on the common mesh. At rank seven use the first $36$
strips at scale $48$ and the last $10$ at scale $40$.
The eight entries in Proposition~\ref{prop:upper} are added
before contraction.

\begin{corollary}[Arithmetic of the final comparison]\label{cor:round}
For $b=.66043653$,
\[
 \left\lfloor10^{15}\bigl(S'-K'(U+\log(1/b))\bigr)\right\rfloor
 =953458955.
\]
\end{corollary}
\begin{proof}
Put $x=1-b$ and $P=\sum_{j=1}^{80}x^j/j$. Then
\[
 0\le\log(1/b)-P\le\frac{x^{81}}{81b}.
\]
Substitution of the two rational endpoints gives the same integer
after taking the floor.
\end{proof}

\appendix

\section{Integer amplitudes}\label{app:amplitudes}

\sectionopening{In this appendix, we specify the weight $W$ of
Section~\ref{sec:weight} and explain how the same integers enter
Lemmas~\ref{lem:signed} and~\ref{lem:angular}.}

The five tables contain $980+655+430+78+2=2145$ nonzero
coefficients. No optimization is needed to use them. Read each
table from left to right. For a list $t$ in the table for support
$i$, the printed integer is $A_{i,t}=10^9 x_{i,t}$.

Number the endpoints from zero. On support $i$ the band of index $j$ is
\[
 I_{i,j}=[\max(a_j,\alpha_i),\max(a_{j+1},\alpha_i)).
\]
The endpoints $a_0,\ldots,a_{48}$ are
\[
\begin{gathered}
.055, .07, 100/1149, .105, .1195, .1345, .14275, .15175,\\
.16675, .18375, 25/128, .19825, .2015, .21975, .22975, .24125,\\
.25575, .26275, .267, .271, .275, .279, .283, .287,\\
.291, .2945, .2985, .3025, .3065, .31, .3135, .317,\\
.32, .3235, .3265, .33, .333, .3375, .342, .3465,\\
.351, .3555, .36, .365, .375, .39, .4, .43,\\
.891.
\end{gathered}
\]
The last interval may be continued to $1$ when there are fewer
than three factors. With three or more factors the largest exponent
is at most $1-2(.055)<.891$.

Each pair gives a multiset and its integer amplitude, with common
denominator $10^9$. We use the digits $0$ to $9$, the capitals
$\mathtt A$ to $\mathtt Z$ for $10$ to $35$, and lower-case letters
starting with $\mathtt a$ for $36$ onwards. Thus \texttt{00A}
denotes two occurrences of interval $0$ and one of interval $10$.
A dash denotes the empty multiset. The asterisk denotes the single
mark $[.26275,.2945)$, the union of intervals $17$ through $24$.

For the angular integral it contributes the same singleton amplitude
on each of these intervals. Unlisted entries are zero.

\proofstep{Examples}
On support $5$, the entry \texttt{9E} means $(9,14)$.
The two prime factors satisfy
\[
 N^{.18375}\le\ell_1<N^{25/128},\qquad
 N^{.22975}\le\ell_2<N^{.24125}.
\]
The numerator of this term is $65748164$ and its sign is positive.
For \texttt{00A} the multiplicity is
$\binom{n_{i,0}}2 n_{i,10}$, since the two primes in band zero are
distinct and unordered.

\begin{lemma}[Reconstruction of the weight]\label{lem:appendix}
Let $C_{i,t}$ be the signed lower estimate of
Sections~\ref{sec:ordinary}--\ref{sec:early} in units of $10^{-15}$,
before multiplication by the amplitude. The five numerators
in Lemma~\ref{lem:signed} and the weight of a squarefree $m>1$
are given by
\[
 \begin{aligned}
 B_i&=\sum_t A_{i,t}C_{i,t},& S'&=10^{-24}\sum_{i=1}^5 B_i,\\
 10^9W(m)&=\sum_{i:\,P^-(m)>N^{\alpha_i}}\sum_t
 (-1)^{|t|} A_{i,t}\prod_j\binom{n_{i,j}(m)}{\nu_j(t)} .
 \end{aligned}
\]
In the second identity the asterisk is expanded into eight
singletons, each with numerator $46658850$.
\end{lemma}
\begin{proof}
A list with multiplicities $\nu_j$ selects $\nu_j$ distinct
prime factors in band $j$. The choices are independent across
disjoint bands. The asterisk counts $\sum_{j=17}^{24}n_{5,j}(m)$
choices. This proves the second identity. The coefficient
$C_{i,t}$ already incorporates the sign. Multiplication by
the amplitude gives the factor $10^{-9}10^{-15}=10^{-24}$.

For this first identity the asterisk remains a single interval.
\end{proof}

\proofstep{From one entry to the two estimates}
On support $1$ the entry \texttt{0H} has $t=(0,17)$ and contributes
\[
 10^{-9}\cdot32349416\,n_{1,0}(m)n_{1,17}(m)
\]
to $W(m)$. The lower estimate of Section~\ref{sec:early} is
$C_{1,(0,17)}=78202572033567$, so its contribution to $B_1$ is
\[
 32349416\cdot78202572033567=2529807534983824846872.
\]
For $\mathcal U$ we instead sum all applicable terms on each
cell before taking the positive part. In particular,
$[\sum_t y_t]_+$ cannot in general be replaced by
$\sum_t[y_t]_+$ without increasing the bound.

The five constant numerators are
\[
 307192994+126915395+12547402+553344209+0=10^9 .
\]
Thus $W(m)=1$ on prime remainders in the interior range
of Proposition~\ref{prop:reduction}.
\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 1 (980 entries)}\par
{\footnotesize\begin{verbatim}
-       307192994  0       242494162  1       626318846  2       574588605  3       591056345
4       551683098  5       520845790  6       307192994  7       362187001  8       487162663
9       499205696  A       452075656  B       399581006  C       361983310  D       247991112
E       300484846  F       257478551  G       220396962  H        97048248  I        97048248
J        97048248  K        97048248  L        97048248  M        97048248  N        97048248
O        97048248  P        97048248  Q       101576300  R       112963436  S       129397663
T       129397663  U       129397663  V       129397663  W       129397663  X       129397663
Y       129397663  Z       129397663  a       129397663  b       129397663  c       122891791
d       111357681  e        64698832  f        82738814  00      177795331  01      561620014
02      509889774  03      526357513  04      486984266  05      456146959  06      242494162
07      297488169  08      422463831  09      434506864  0A      387376824  0B      334882174
0C      297284478  0D      183292280  0E      235786014  0F      192779720  0G      155698131
0H       32349416  0I       32349416  0J       32349416  0K       32349416  0L       32349416
0M       32349416  0N       32349416  0O       32349416  0P       32349416  0Q       36877469
0R       48264604  0S       64698832  0T       64698832  0U       64698832  0V       64698832
0W       64698832  0X       64698832  0Y       64698832  0Z       64698832  0a       64698832
0b       64698832  0c       58192960  0d       46658850  11      661747079  12      546908578
13      450243362  14      397876644  15      333653874  16      417951311  17      411619600
18      382826826  19      370393881  1A      274422846  1B      265370105  1C      223138247
1D      223138247  1E      248546595  1F      132689259  1G      179749286  1H       32349416
1I       32349416  1J       32349416  1K       32349416  1L       32349416  1M       32349416
1N       32349416  1O       35602352  1P       53164722  1Q       64698832  1R       64698832
1S       64698832  1T       64698832  1U       64698832  1V       64698832  1W       64698832
1X       64698832  1Y       64698832  1Z       64698832  1a       49464290  1b       46658850
1c       11534110  22      453300191  23      420874910  24      462294871  25      405475581
26      398382457  27      390310141  28      359499741  29      212680145  2A      258761621
2B      226445911  2C      226445911  2D      236609250  2E      236609250  2F      161747079
2G      147768234  2H       32349416  2I       32349416  2J       32349416  2K       32349416
2L       32349416  2M       39259819  2N       55563827  2O       64698832  2P       64698832
2Q       64698832  2R       64698832  2S       64698832  2T       64698832  2U       53164722
2V       49911786  2W       46658850  2X       46658850  2Y       32349416  2Z       18039982
2a        2805441  33      351270679  34      389076212  35      395027679  36      334794517
37      337271417  38      197386152  39      260251501  3A      207806958  3B      205589443
3C      197351264  3D      193650832  3E      129397663  3F      151488086  3G      109578161
3H       32349416  3I       35602352  3J       38855288  3K       47121404  3L       57544115
3M       64698832  3N       64698832  3O       64698832  3P       53164722  3Q       49911786
3R       41630612  3S       41630612  3T       26582361  3U        6505872  44      331707373
45      310007086  46      286991221  47      187312450  48      196906216  49      251612704
4A      214111066  4B      193318348  4C      155241207  4D      129397663  4E      129397663
4F      115276353  4G       34997108  4H       55263295  4I       58192960  4J       58192960
4K       58192960  4L       58192960  4M       49911786  4N       48757423  4O       29096480
4P       11534110  55      259698574  56      178254458  57      194096495  58      194096495
59      244191407  5A      189638293  5B      165145144  5C      129397663  5D      129397663
5E      143359046  5F       79763576  5G       58004836  5H       33720187  5I       33720187
5J       33720187  5K       33720187  5L       33720187  5M       25439013  66      156892188
67      201056461  68      161278937  69      206555713  6A      165353644  6B      142616648
6C      129397663  6D      129397663  6E      149604755  6F       48034286  6G       33720187
6H        9435537  6I        9435537  77      129397663  78      196767783  79      129397663
7A      129397663  7B      129397663  7C      129397663  7D      148222242  7E      144886986
88      129397663  89      129397663  8A      144123016  8B      151789446  8C      136091659
8D      106100248  8E       14725353  99      171461090  9A      146974175  9B      135144137
9C       90904444  AA      116780828  AB       95988110  000     113096499  001     496921182
002     445190942  003     461658681  004     422285434  005     391448127  006     177795331
007     232789338  008     357764999  009     369808032  00A     322677992  00B     270183343
00C     232585647  00D     118593449  00E     171087182  00F     128080888  00G      90999299
011     597048248  012     482209747  013     385544530  014     333177813  015     268955043
016     353252479  017     346920768  018     318127995  019     305695049  01A     209724015
01B     200671273  01C     158439415  01D     158439415  01E     183847764  01F      67990428
01G     115050455  022     388601360  023     356176078  024     397596040  025     340776750
026     333683625  027     325611310  028     294800909  029     147981313  02A     194062789
02B     161747079  02C     161747079  02D     171910419  02E     171910419  02F      97048248
02G      84440173  033     286571847  034     324377381  035     330328848  036     270095685
037     272572585  038     132687321  039     195552670  03A     143108127  03B     140890611
03C     132652432  03D     128952001  03E      64698832  03F      86789254  03G      54789081
044     267008542  045     245308254  046     222292389  047     122613619  048     132207384
049     186913872  04A     149412235  04B     128619517  04C      90542375  04D      64698832
04E      64698832  04F      57638177  04G       1962307  055     197070833  056     120207076
057     129397663  058     129397663  059     179492575  05A     124939462  05B     100446312
05C      64698832  05D      64698832  05E      78660214  05F      39881788  066     104594792
067     136357629  068     111305458  069     141856881  06A     100654812  06B      77917816
06C      64698832  06D      64698832  06E      84905923  06F       9484153  077      86265109
078     146794304  079      64698832  07A      64698832  07B      64698832  07C      64698832
07D      83523410  07E      80188154  088      64698832  089      64698832  08A      79424184
08B      87090615  08C      74923255  08D      73750832  099     106762259  09A      82275344
09B      70445305  09C      51646457  0AA      58390414  0AB      47994055  111     515631222
112     382700015  113     326500834  114     368543993  115     337500660  116     304639777
117     332286727  118     293564363  119     147629128  11A     165917182  11B     161747079
11C     161747079  11D     161747079  11E     171910419  11F     104580620  11G      96123140
122     267598363  123     354691832  124     329047920  125     305531914  126     284132365
127     254530019  128     122658112  129     150593786  12A     140454068  12B     159918346
12C     128952001  12D     128952001  12E      64698832  12F      94659544  12G      62625785
133     310583612  134     262214333  135     252235161  136     211318808  137     129397663
138     129397663  139     181885634  13A     144411003  13B     120418835  13C     106199757
13D      64698832  13E      64698832  13F      70117711  13G       3882147  144     213930531
145     122243458  146     129397663  147     129397663  148     132712293  149     148232151
14A     120245581  14B     102296528  14C      64698832  14D      64698832  14E      90542375
14F      33492764  155     125255482  156     117465535  157     129397663  158     163242029
159     145985516  15A      98324713  15B      64698832  15C      71525851  15D      97048248
15E      97048248  166     104594792  167     131717652  168     142965854  169      64698832
16A      64698832  16B      64698832  16C      83405950  16D      84905923  16E      84905923
177     143626977  178      49973479  179      64698832  17A      73988107  17B      83652381
17C      78352871  17D      76852898  17E      67884022  188      64698832  189      90302779
18A      97048248  18B      86598740  18C      61168404  199      99823571  19A      79407986
19B      64698832  1AA      39811864  1AB      20829169  222     349079492  223     318251560
224     279674365  225     246181278  226     108789087  227     127262923  228     129397663
229     150429377  22A     143994266  22B     127465123  22C     103956818  22D      64698832
22E      79424184  22F      71330120  233     268608655  234     222453167  235     127489576
236     131021197  237     137514056  238     141955470  239     154316099  23A     119084869
23B     107129262  23C      65623940  23D      93025425  23E     116938446  244     136514016
245     136514016  246     136514016  247     144327499  248     155888365  249      64698832
24A      64698832  24B      64698832  24C      96602585  24D      96602585  24E      96123140
255     125255482  256     123978200  257     167611373  258      64698832  259      69502405
25A     122737888  25B     110209742  25C      84366198  25D      84366198  25E      77619583
266     138110173  267     144263938  268      49973479  269     104721161  26A     110595564
26B      98067417  26C      63934489  26D      63934489  26E      38247073  277      43132554
278      96068106  279     129397663  27A      99823571  27B      85020888  27C      47423192
288     129313039  289      96123140  28A      64698832  28B      47694472  299      32349416
333     203850712  334     129397663  335     151359230  336     129397663  337     138614114
338     148302772  339      64698832  33A     100714897  33B     101673787  33C      92422708
33D      92422708  33E      93381598  344     139658079  345     147654909  346     144384770
347     137677698  348      64698832  349     138505292  34A     108570292  34B      96123140
34C      70930671  34D      70930671  355     150019803  356     128963827  357     158185989
358      89415002  359     124804893  35A      96123140  35B      83886753  35C      55795060
35D      37900717  366     135580552  367      70931839  368     128843596  369     113069382
36A      79834861  36B      62733178  36C      23928899  377     141535099  378     125345333
379      77250233  388      32383198  444     174629930  445     143283580  446     134090787
447      78177173  448     132153464  449     110287634  44A      80352634  44B      64698832
455     127326573  456     122746214  457     133486133  458     117296367  459      15958678
466     116996228  467     116987088  468      24472773  477      39321885  555     129391872
556     115528130  557      48569299  566      33720187  0000     47361506  0001    403180599
0002    348142694  0003    393670192  0004    354776882  0005    326749295  0006    113096499
0007    168090506  0008    293066168  0009    292649983  000A    247558354  000B    205484511
000C    167886815  000D     53894617  000E     96225011  000F     63382056  0011    500000000
0012    417510915  0013    320845699  0014    268478981  0015    204256211  0016    288553647
0017    282221936  0018    253429163  0019    224408365  001A    142940131  001B    135972441
001C     93740584  001D     93740584  001E    114067262  0022    323902528  0023    283360854
0024    325780855  0025    276077918  0026    268984793  0027    260912478  0028    230102077
0029     83282482  002A    122065656  002B     97048248  002C     97048248  002D    107211587
002E    107211587  0033    221873015  0034    254548341  0035    254649233  0036    205396853
0037    207873753  0038     67988489  0039    114051794  003A     78409295  003B     76191779
003C     67953601  003D     64253169  0044    202309710  0045    180609422  0046    157593558
0047     57914787  0048     67508552  0049    122215041  004A     84713403  004B     63920685
004C     25843544  0055    134443092  0056     60788923  0057     64698832  0058     64698832
0059    114793744  005A     60240630  005B     35747480  0066     52297396  0067     69338809
0068     61331979  0069     77158050  006A     35955980  006B     13218985  0077     43132554
0078     96820825  0111    450932391  0112    318001183  0113    261802002  0114    302234668
0115    272801828  0116    239940945  0117    267587896  0118    219149813  0119     77101175
011A    101218351  011B     97048248  011C     97048248  011D     97048248  011E    107211587
0122    201494979  0123    289993000  0124    264349088  0125    240833082  0126    219433533
0127    189831188  0128     57959280  0129     83590819  012A     75755236  012B     95219514
012C     64253169  012D     64253169  0133    245884780  0134    197515501  0135    187536329
0136    146619976  0137     64698832  0138     64698832  0139    117186803  013A     79712172
013B     55720003  013C     41500926  0144    149231700  0145     57544626  0146     64698832
0147     64698832  0148     68013461  0149     83533319  014A     55546749  014B     37597696
0155     62627741  0156     59418153  0157     64698832  0158     98543197  0159     81286684
015A     33625881  0166     52297396  0167     67018820  0168     92992375  0177    100494422
0222    280998908  0223    253552728  0224    214975533  0225    181482447  0226     44090255
0227     62564091  0228     64698832  0229     85730545  022A     79295434  022B     62766291
022C     39257986  0233    203909823  0234    157754335  0235     62790744  0236     66322366
0237     72815224  0238     77256638  0239     89617268  023A     54386037  023B     42430430
0244     71815185  0245     71815185  0246     71815185  0247     79628667  0248     91189533
0255     62627741  0256     65930818  0257    102912541  0266     85812776  0267     79565106
0333    139151881  0334     64698832  0335     86660398  0336     64698832  0337     73915282
0338     83603940  0344     74959247  0345     82956077  0346     79685938  0347     72978866
0355     87392062  0356     70916445  0357     84583386  0366     67790276  0444     87314965
0445     68083613  0446     52512403  1111    317440752  1112    211387912  1113    261815942
1114    234211171  1115    247714360  1116    230364583  1117    205599986  1118     88908242
1119     82186196  111A     84541622  111B     97048248  111C     60552737  111D     60552737
1122    287439248  1123    243844960  1124    206304257  1125    172539353  1126     45788793
1127     64698832  1128     74414549  1129    105923530  112A     72284302  112B     51491584
112C     21294751  1133    195008912  1134    165664911  1135     64698832  1136     64698832
1137     64698832  1138     90606149  1139     70527953  113A     40481192  113B     13289573
1144     67919818  1145     66309325  1146     66309325  1147     74381882  1148     76025043
1155     62627741  1156     58047382  1157     79543775  1166     82167513  1167     81117137
1222    240206550  1223    179707047  1224     46677710  1225     50181484  1226     66103385
1227     66103385  1228     90356641  1229     70711655  122A     32636585  122B     16107441
1233     50956740  1234     64698832  1235     64698832  1236     64698832  1237     83593197
1238     61524727  1244     64698832  1245     65871730  1246     71237999  1247     64698832
1255     78180691  1256     58047382  1266     46658850  1333     64698832  1334     64698832
1335     64698832  1336     59425215  1337     53134857  1344     64698832  1345     53552760
1346     40596016  1355     47074791  1444     40656116  1445     21424764  2222    188358888
2223     57252515  2224     68080583  2225     68080583  2226     68080583  2227     80952497
2228     56667848  2233     64698832  2234     64698832  2235     67782838  2236     61751685
2237     39575048  2244     54857818  2245     49616397  2246     40902958  2255     44410048
2333     64698832  2334     50512735  2335     29265410  2336     30788866  2344     22824084
3333     50801214  3334     15724264  00001   267767629  00002   247414451  00003   318066227
00004   280612728  00005   261014302  00006    47361506  00007   102355512  00008   227331174
00009   223094896  0000A   179764138  0000B   139749518  0000C   102151822  00011   350049065
00012   298276591  00013   238587446  00014   179342255  00015   136295965  00016   195150172
00017   189149787  00018   184935764  00019   143376302  0001A    70014525  0001B    65527136
00022   240053015  00023   166790165  00024   211690181  00025   179029670  00026   193252726
00027   174485615  00028   146746213  00033   150594869  00034   173489717  00035   179962092
00036   137408364  00037   143140033  00044   131991437  00045   113100870  00046    90085006
00055    71815351  00111   341327615  00112   242793563  00113   164753754  00114   210646353
00115   187534716  00116   183687043  00117   188773500  00118   156990577  00122   135391594
00123   229381499  00124   209126646  00125   179044204  00126   162486320  00127   132247012
00133   198518791  00134   129880159  00135   124725777  00136    81921144  00144    84532868
00222   219173178  00223   197736725  00224   163768925  00225   137392192  00233   148427442
00234    96419544  00333    87153352  01111   252741920  01112   146689080  01113   212859848
01114   192928359  01115   183936131  01116   165665751  01117   146061367  01122   222676517
01123   192217893  01124   153755869  01125   124299986  01133   141381199  01134    99355586
01222   181929526  01223   132913263  02222   140717332  11111   121325612  11112   228269855
11113   177806093  11114   111051278  11115    84929135  11116    79371161  11122   164349378
11123   129067196  11222   116023142  000001  115944728  000002  162304398  000003  214621744
000004  185010284  000005  178043997  000011  160500567  000012  148437397  000013  133951964
000022  162694717  000111  177140419  000112  117885816  001111  157446098  0000000  42711032
\end{verbatim}}

\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 2 (655 entries)}\par
{\footnotesize\begin{verbatim}
-       126915395  0        95491087  1       219797870  2       224047771  3       153425222
4       155784875  5       156756114  6       284322973  7       226203587  8       134810944
9        96686356  A        93412123  B       126915395  C       126915395  D       138755771
E       135785205  F       131827670  G        67972457  H        47136462  I        47136462
J        44441397  K        44441397  L        41433211  M        47136462  N        47136462
O        66101552  P        83663922  Q        90669979  R        79282844  S        62848616
T        62848616  U        62848616  V        62848616  W        62848616  X        62848616
Y        62848616  Z        62848616  a        62848616  b        60043175  c        31424308
d        35124740  e        35124740  00       64066779  01      188373562  02      192623463
03      122000914  04      124360568  05      125331806  06      252898665  07      194779279
08      103386636  09       65262048  0A       61987815  0B       95491087  0C       95491087
0D      107331463  0E      104360897  0F      100403362  0G       36548149  0H       15712154
0I       15712154  0J       13017089  0K       13017089  0L       10008903  0M       15712154
0N       15712154  0O       34677244  0P       52239614  0Q       59245671  0R       47858536
0S       31424308  0T       31424308  0U       31424308  0V       31424308  0W       31424308
0X       31424308  0Y       31424308  0Z       31424308  0a       31424308  0b       28618867
11       41587647  12       99064762  13      154486734  14      170509771  15      185165441
16       93682175  17       80287582  18       89928564  19       68947366  1A      112639814
1B      118344307  1C      110597677  1D      110597677  1E       97570121  1F      113834973
1G       31424308  1H       15712154  1I       15712154  1J       18407219  1K       18407219
1L       24423591  1M       30143756  1N       54521874  1O       60520788  1P       42958418
1Q       31424308  1R       31424308  1S       31424308  1T       31424308  1U       31424308
1V       31424308  1W       28618867  1X       28618867  1Y       14309434  22      142884214
23      141502091  24       56974400  25       91779212  26       66283468  27       64438385
28       62848616  29      135368389  2A       61347486  2B       74858925  2C       73011955
2D       62848616  2E       62848616  2F       41818735  2G       19924712  2H       28195405
2I       30053537  2J       34677244  2K       42923903  2L       56465007  2M       56863321
2N       40559313  2O       31424308  2P       31424308  2Q       31424308  2R       23590630
2S       23590630  2T        8542379  33      157581035  34       82292073  35       51867833
36       87816346  37       75903908  38      126215760  39       95840430  3A      103382472
3B       84807270  3C       62848616  3D       62848616  3E       84011848  3F        5418879
3G       10526490  3H       54338187  3I       59118067  3J       57267852  3K       49001736
3L       38579025  3M       26843566  3N       25689203  3O        6028260  44       97071410
45       94778369  46       90288598  47      112276220  48      150353849  49       62848616
4A       62848616  4B       62848616  4C       62848616  4D       63196542  4E       88692160
4G       47480501  4H        2929665  55      117732717  56       83749656  57      119969919
58      128690796  59       53198003  5A       62848616  5B       62848616  5C       62848616
5D       63773724  5E       49812341  5F       11040004  66       80960484  67       56042178
68      144624568  69       62848616  6A       62848616  6B       62848616  6C       40414182
6D       40414182  6E       20207091  6F       18484645  77      184034985  78       92299321
79       62848616  7A       85668628  7B       65712479  7C       30978645  7D       12154067
7E       15489323  7F       38484963  88       62848616  89      106286479  8A       49433949
8B       21899909  8D       15712154  8E       11339565  99       31424308  9A       14709154
9B        5746474  9C       12388471  9D       14857711  000      32642471  001     156949254
002     161199155  003      90576606  004      92936260  005      93907498  006     221474357
007     163354971  008      71962328  009      33837740  00A      30563507  00B      64066779
00C      64066779  00D      75907155  00E      72936589  00F      68979054  00G       5123841
011      10163339  012      67640454  013     123062426  014     139085463  015     153741133
016      62257867  017      48863274  018      58504256  019      37523058  01A      81215507
01B      86919999  01C      79173369  01D      79173369  01E      66145813  01F      82410665
022     111459906  023     110077783  024      25550092  025      60354904  026      34859160
027      33014077  028      31424308  029     103944081  02A      29923178  02B      43434617
02C      41587647  02D      31424308  02E      31424308  02F      12275973  033     126156727
034      50867765  035      20443525  036      56392038  037      44479601  038      94791452
039      64416122  03A      71958164  03B      53382962  03C      31424308  03D      31424308
03E      52587540  044      65647102  045      63354062  046      58864290  047      80851912
048     118929541  049      31424308  04A      31424308  04B      31424308  04C      31424308
04D      31772234  04E      57267852  055      84237318  056      57507329  057     106352536
058      97266488  059      26599002  05A      31424308  05B      31424308  05C      31424308
05D      32349416  05E      18388033  066      55081158  067      35212039  068     113322608
069      31424308  06A      31424308  06B      31424308  06C      21707064  06D      20207091
077     155804608  078      46149661  079      31424308  07A      54244320  07B      34288171
07C      17324606  088      31424308  089      74862171  08A      18009641  111      33451602
112     107281046  113     140206772  114      53360002  115      60457994  116      71439295
117      31424308  118      42899325  119     118149408  11A      37417544  11B      58961267
11C      41587647  11D      41587647  11E      31424308  11F      13408349  122     170709563
123      57206076  124      46197226  125      45240458  126      42355358  127      62522166
128      73896861  129      75001203  12A      74612223  12B      34355227  12C      31424308
12D      31424308  12E      51695933  133      56147613  134      66371963  135      51878362
136      68510065  137      69054568  138      92093762  139      31424308  13A      31424308
13B      31424308  13C      31424308  13D      54753733  13E      66007313  144      73025153
145      79653584  146      81796258  147      72360721  148      78930260  149      31424308
14A      31424308  14B      31424308  14C      44585802  14D      44585802  14E      18742259
155      67268112  156      60688077  157      58423940  158      31424308  159      26599002
15A      31424308  15B      51148264  15C      25522396  166      82487925  167      73934994
168      31301959  169      43092581  16A      49402298  16B      39005939  177      31930557
178      46149661  179      68460585  17A      35395255  17B      15334621  188      71392827
189      29389508  222      53532387  223      51965347  224      48911931  225      57932244
226      90039073  227      68162894  228      79893366  229      63064267  22A      31424308
22B      31424308  22C      35124740  22D      74382726  22E      60616264  233      54949403
234      59474280  235      75076971  236      73999024  237      72489371  238      62351247
239      31424308  23A      35124740  23B      35124740  23C      51793951  23D      24392466
244      58216537  245      63933298  246      74427588  247      62875372  248      31424308
249      37968895  24A      60590962  24B      57747297  255      89365619  256      62797771
257      19399163  258      33854028  259      66754986  266      25879327  267      20830139
268      89059895  269      16913571  277      82256056  278      47411271  279       1112143
333      75548920  334      64649864  335      42688298  336      64649864  337      57302732
338      31424308  339      44372153  33A      30911785  33B      15559376  344      52588201
345      48679840  346      35914851  347      31424308  348      63292652  355      35175817
356      32699809  357       5674595  358      52377113  366      16208793  367      76893618
368       2792095  444       8808175  445      24623605  446      18245187  447      70166057
455      21331724  456      16909894  0001    109200193  0002    149188846  0003     49057630
0004     53102421  0005     53859930  0006    189538323  0007    131930663  0008     26853894
000A      8147249  000B     32642471  000C     32642471  000D     44482847  000E     39294828
0012     34188852  0013     85432166  0014     98149050  0015    122178168  0016     21398022
0017     17438966  0018     24798548  0019      7828892  001A     51876250  001B     55495691
001C     47749061  001D     47749061  001E     39803174  0022     80035598  0023     77430777
0025     23640428  0029     61896090  002B     12010309  002C     10163339  0033     92931171
0034     24573664  0036     24967730  0037     13055293  0038     60645797  0039     49793858
003A     40533857  003B     21958654  0044     34222794  0045     31929754  0046     27439982
0047     49427604  0048     87505233  0055     50741920  0056     32635773  0057     69236983
0058     65842180  0066     28435481  0067     16701889  0068     82020649  0077    127574230
0112     71157269  0113    101578907  0114     23546187  0115     24469166  0116     35333018
0118     21190735  0119     76190027  011A      5993236  011B     27536959  011C     10163339
011D     10163339  0122    133486251  0123     25781768  0124     14772918  0125     13816150
0126     10931050  0127     31097858  0128     42472553  0129     45881030  012A     43187915
012B      2930919  0133     24723305  0134     34947655  0135     20454054  0136     37085757
0137     37630260  0138     60669454  0144     41600845  0145     48229276  0146     50371950
0147     40936413  0148     47505952  0155     33772713  0156     34445751  0157     44806556
0166     56608598  0167     53104855  0177      3700180  0222     25489831  0223     20541039
0224     17487623  0225     26507936  0226     58614765  0227     36738586  0228     48469058
0229     31639960  0233     23525095  0234     28049972  0235     43652663  0236     42574716
0237     41065063  0238     30926939  0244     26792229  0245     32508990  0246     43003280
0247     31451064  0255     55870220  0256     36555444  0257      5781780  0333     44124612
0334     33225556  0335     11263990  0336     33225556  0337     25878424  0344     21163893
0345     17255532  0346      4490544  1111     39533483  1112    110285935  1113     50672002
1114     28712754  1117     15329060  1118      9242191  1119     65056819  111A     34401530
111B      1102186  1122     11618127  1123     17714676  1124     12485870  1125     31188882
1126     42225075  1127     36123777  1128     26408059  1129     11263272  1133     23200622
1134     20139395  1135     43192385  1136     43309835  1137     43201981  1138     12720549
1144     28203321  1145     34378334  1146     35263715  1147     19555616  1155     49323592
1156     35488816  1166     11150186  1222      9832613  1223     34814193  1224     54246910
1225     53145214  1226     37223313  1227     37223313  1228     12970056  1233     45166400
1234     31424308  1235     31424308  1236     34700453  1244     34816925  1245     18786930
1333     31424308  1334     31424308  1335     11225428  1344      2783191  2222     32217301
2223     38870625  2224     28042556  2225     28042556  2226     22307451  2233     31424308
2234     27787775  2235       230996  2333     25259961  00001    97861007  00002   139365048
00006   155360672  00007    99288192  00011    10275058  00013    22058073  00014    58416558
00015    82669383  00022    42760433  00023    52880403  00033    54089284  00111     5649120
00112    30399246  00113    71800105  00122   101452122  01112    62735925  11111    63182022
000000   29837375  000001  139291341  000002  116839102  000011   71829064  000111   55606486
\end{verbatim}}

\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 3 (430 entries)}\par
{\footnotesize\begin{verbatim}
-        12547402  0         8846970  1         7400863  2         8222353  3        15718313
4        11101295  5        16494591  6        78295879  7        71985721  8        14118053
9         7400863  A        12902636  B        11101295  C        11101295  D       113253116
E        63729949  F         7400863  G         7400863  H         3944891  I         5550647
J         8245712  K         8245712  L        27146517  M        30023420  N        55462433
O        36497343  P        18934973  Q         7400863  R         7400863  S         7400863
T         7400863  U         7400863  V         7400863  W         7400863  X         7400863
Y         7400863  Z        13906735  a         3700432  b         3700432  c         3700432
00        5146538  01        3700432  02        4521922  03       12017882  04        7400863
05       12794159  06       74595447  07       68285289  08       10417621  09        3700432
0A        9202204  0B        7400863  0C        7400863  0D      109552685  0E       60029518
0F        3700432  0G        3700432  0H         244459  0I        1850216  0J        4545281
0K        4545281  0L       23446086  0M       26322989  0N       51762001  0O       32796911
0P       15234542  0Q        3700432  0R        3700432  0S        3700432  0T        3700432
0U        3700432  0V        3700432  0W        3700432  0X        3700432  0Y        3700432
0Z       10206304  11        3700432  12       14402968  13        8987363  14        3700432
15       28794759  16       11695939  17       21986706  18       16853848  19       17469247
1A       24845332  1B        7400863  1C        7400863  1D       19781655  1E        7400863
1F        3700432  1G        3700432  1H       18041815  1I       18933140  1J       30491251
1K       44000075  1L       43050565  1M       37330399  1N       12952282  1O        3700432
1P        3700432  1Q        3700432  1R        3700432  1S        3700432  1T        3700432
1U        3700432  1V         447496  22       17533054  23        4681609  24        6158726
25        3700432  26       12004651  27       12486512  28       20602032  29       62103111
2A       45140036  2B       43151589  2C        7400863  2D        7400863  2E        7400863
2G        3074124  2H       39278750  2I       37420618  2J       32796911  2K       24550252
2L       11009148  2M        3700432  2N        3700432  2O        3700432  2P        3700432
2Q         447496  33       11548046  34        7400863  35        7400863  36        7400863
37        7400863  38       72689627  39        7400863  3A        7400863  3B        7400863
3D        3700432  3E       46790368  3G        4003570  3H       13135969  3I        5103152
3J        3700432  3K        3700432  3L        3700432  44        8359753  45        7880308
46       11101295  47       48072601  48        7400863  49        7400863  4C         479445
4D       25975062  4E         479445  55       10761700  56       61329573  57       40406389
58        7400863  5B        3700432  5C        1850216  5D         925108  5E         925108
66      101771019  67       73089515  69        3700432  6B        1944278  77        7319968
78        7400863  79       52376809  7A        3700432  7B        2863863  7F       18598431
88       79937039  89        3700432  8A         925108  8D       14279257  8E       73758653
99        3700432  9D       36788747  9E        3220987  AC       58390414  BB       75195392
000       1446107  002        821490  003       8317450  004       3700432  005       9093727
006      70895015  007      64584858  008       6717189  00A       5501773  00B       3700432
00C       3700432  00D     105852253  00E      56329086  012      10702537  013       5286931
015      25094327  016       7995508  017      18286274  018      13153416  019      13768815
01A      21144901  01B       3700432  01C       3700432  01D      16081223  01E       3700432
022      13832622  023        981177  024       2458295  026       8304219  027       8786080
028      16901600  029      58402679  02A      41439605  02B      39451158  02C       3700432
02D       3700432  02E       3700432  033       7847614  034       3700432  035       3700432
036       3700432  037       3700432  038      68989195  039       3700432  03A       3700432
03B       3700432  03E      43089937  044       4659322  045       4179877  046       7400863
047      48072601  048       3700432  049       3700432  04D      25495617  055       9081282
056      54872091  057      39445406  058       3700432  05C        925108  066      95948672
067      73089515  077       3659984  078       3700432  079      48676377  088      76236607
111      11469913  112      23912827  113        527432  114       3700432  115       3172999
116        767932  117       3700432  118       6663130  119      29147245  11A      62090846
11B      23924508  11C       3700432  11D       3700432  11E       3700432  122      28927111
123       8678281  124       3700432  125       3700432  126       3700432  127       3700432
128      57951502  129      38074235  12A       3700432  12B       3700432  12C       3700432
12D       3700432  12E      47202531  133       7186115  134       3700432  135       3700432
136       3700432  137      23573206  138      28317693  139       3700432  13A       3700432
13B       3700432  13D      19628993  144       3700432  145      19275761  146       9845724
147      34683153  148       3700432  149       3700432  155      44653900  156      50568657
157      29186686  158       3700432  166      29387978  169      43678616  177       3659984
178      56865451  222      17964310  223       3700432  224       3700432  225       3700432
226      20669710  227      21345610  228      40518089  229       3700432  22A       3700432
22B       3700432  233       3700432  234       3700432  235       3700432  236      14457668
237      20072192  238       3700432  239       3700432  244      10045015  245      13464485
246       3700432  248       3700432  249      58171514  255       1680418  256       6457483
257        960983  258      66541218  266       5822346  268      13918378  277      34987698
333       3700432  334       5599615  335      19711543  336      11860108  337       3700432
338       3700432  339      45891657  344      21718164  345       3700432  346       3700432
348      30799459  444       3700432  0001     12795637  0006     41732049  0007     37655347
000D     76975393  000E     33224208  0014      1850216  0015      4447796  001D     12380792
0022      6358742  0025      1589736  0029     50967156  002A     36617091  002B     35750726
0033      5948431  0038     68010111  0047     39791427  0056     44714177  0057     39240888
0066     83491813  0067     73089515  0111      2832345  0112     17108303  0119     22791791
011A     54338697  011B     20224077  0122     18441955  0123      4977849  0128     54251070
0129     34373803  0133      3485683  0137     19872774  0138     24617261  0145     15575329
0146      6145292  0147     34683153  0155     42973482  0156     44111174  0157     28225703
0166     23565632  0222     14263878  0226     16969279  0227     17645178  0228     36817657
0236     10757236  0237     16371760  0244      6344583  0245      9764053  0334      1899183
0335     16011111  0336      8159677  0344     18017732  1111     23448976  1112     17949845
1113       350433  1114      1400019  1118     17525663  1119     16602638  1122      9719416
1125      3172999  1126     21362735  1127      6804524  1128     49162938  1137     19710534
1144      3700432  1145     19013262  1222     24054604  1223      1482462  1224     12887233
1225     10485156  1226     10485156  1227     24284650  1233      3700432  1234      3700432
1235     18549544  1333      3700432  1334      1048445  2223      3700432  2224      3700432
2225     18549544  2233      3976427  00001    31125886  00002     6241063  00011    31574308
00014      530773  000000  132649383  000002   16395848  000011   67973863  000111    9427439
\end{verbatim}}

\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 4 (78 entries)}\par
{\footnotesize\begin{verbatim}
-       553344209  G        68138059  H       144835241  I       143229485  J       143229485
K       143229485  L       127336866  M       110475538  N        83882162  O        64221219
P        93317699  Q        90064763  R        81783589  S        81783589  T        66735338
U        46658850  V        43405914  W        40152977  X        40152977  Y        25843544
Z         5028238  1C       12380792  1G        2551894  1H       80379036  1I       79487711
1J       65234535  1K       51725712  1L       46658850  1M       38377676  1N       37223313
1O       17562370  1P       46658850  1Q       43405914  1R       35124740  1S       35124740
1T       20076489  2H       46658850  2I       46658850  2J       46658850  2K       46658850
2L       46658850  2M       38377676  2N       37223313  2O       17562370  47       31284306
56       40574654  79       19046135  8E       36268088  9D       51646457  119      15402292
128      41961493  137      52068330  145      45010540  146      23937432  155      12894668
226      64031435  227      57322341  235      54888126  236      26403817  244      41222609
245      17229281  334      44006863  335       8647610  1118     80968300  1126     74329131
1127     66643063  1135     53440316  1136     29038217  1144     44350123  1224     71992453
1225     47519680  1226     23235031  1233     80952497  1234     39321885  1333     36794071
2223     80952497  2224     39321885  2233     34017652
\end{verbatim}}

\par\Needspace{5\baselineskip}\medskip\noindent\textbf{Support 5 (2 entries)}\par
{\footnotesize\begin{verbatim}
*        46658850  9E       65748164
\end{verbatim}}

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}